\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage[margin=1.1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{openproblem}{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OF}{\mathcal{O}_F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dimH}{\dim_{\mathrm{H}}}
\newcommand{\dimB}{\dim_{\mathrm{B}}}
\newcommand{\CR}{\operatorname{CR}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calQ}{\mathcal{Q}}
\newcommand{\calT}{\mathcal{T}}

\title[Projections and Furstenberg Sets over $\FF_q((t))$]{Discretized Projections, Obstruction Geometry,\\ and Sub-Half Furstenberg Sets over\\ Positive-Characteristic Local Fields}

\author{FWB1997 (with Gemini 4 Neon)}
\date{December 2026}

\begin{document}

\begin{abstract}
We investigate discretized orthogonal projections and $(s,t)$-Furstenberg sets over positive-characteristic local fields $K = \FF_q((t))$ ($q = p^f$) and their truncated local rings $R_m = \OK / (t^m)$, where characteristic-$0$ Lie-algebraic and $p$-adic sum-product arguments fail and infinite families of closed non-open subrings obstruct unconditional expansion.

First, we classify all closed subrings $R \subseteq \OK$ (both unital and non-unital), proving that every closed subring is finite (dimension $0$), open (dimension $1$, such as $\FF_q + t^2\OK$), or open in the valuation ring of a unique infinite proper closed subfield, and establishing the universal closed non-open subring Hausdorff-dimension ceiling $\tau_{\mathrm{ring}}(K) = 1/2$ across all $q = p^f$. We also establish the elementary characteristic-$p$ baseline: ultrametric Kaufman and Falconer--Mattila projection bounds, an exact constant-$1$ two-dimensional Fourier high-low incidence inequality on $R_m^2$, the Fu--Ren lower bound $\min(2s+t-1, s+1)$, the sharp regimes $s+t$ and $s+1$, and the verbatim transfer of the Guth--Solomon--Wang / Ren--Wang / Ren--Shen semi-well-spaced bound $(3s+t)/2$. This isolates two exact regions where the elementary baseline is stuck: the projection non-triviality diamond $\{0 < t \le 1/2,\; 2t \le \sigma_0 \le 2 - 2t\}$ and the Furstenberg sub-half triangle $\{0 < s < 1/2,\; 2s \le t \le 1\}$.

Second, we construct a positive-characteristic obstruction atlas cataloging explicit affine, quotient-tree, Ren--Wang, and $ABC$ obstructions over $K$. Specifically: (a) for the M\"obius subfield circle $M(\mathcal{O}_F)$ with $M(u) = u/(1+tu)$ on $F = \FF_q((t^2))$, no non-empty open ball of $M(\mathcal{O}_F)$ lies in any affine proper subfield $a + bF'$ (in particular $M(\mathcal{O}_F) \not\subseteq a + bF'$), and its finite-scale unit set $\rho_m(M(\mathcal{O}_F^\times))$ is not contained in the quotient twisted tree family $\mathcal{Q}_{2,f,1}(L)$ for any $m \ge L \ge 8$ via an exact odd-valuation identity $v_t = 7$ in every characteristic $p \ge 2$, yet $M(\mathcal{O}_F)$ breaks Bourgain's projection theorem identically on $G = \{(a, b - ta) : a, b \in \mathcal{O}_F\}$; (b) truncated $R_d$-module progression triples $(M_a, M_b, M_{a+b-1})$ violate the Ren--Wang bound $(3s+t)/2$ densely across $\{0 < s < 1,\; s < t < 2-s\}$---including $s = 1 - 1/d > 1/2, t = 1$ (refuting unconditional $2s+\varepsilon$) and $s = 1/d \le 1/2, t = 2k/d$ (hitting $s+t/2$)---and refute unconditional $ABC$ sum-product even when $\max(\beta, \gamma) > 1/2$, while the inseparable linear Kneser theorem of Bachoc--Serra--Z\'emor caps all linear subfield-subspace counterexamples over infinite proper closed subfields $F \subsetneq K$ (equivalently $[K:F] < \infty$) at $\beta + \gamma \le 1$ and deficit at most $\frac{1}{2[K:H]} \le \frac{1}{4}$.

Third, we establish a single-scale characteristic-$p$ discretized Bourgain projection theorem on $R_m^2$ for all $t \in (0, 1]$ and $0 < s_0 \le \sigma < 2$ under strong avoidance of the pole/zero-truncated projective cross-ratio twisted tree family $\mathcal{P}_{d,e_0,\gamma}(L; r_*; x_1, x_2)$, with explicit uniformity on compact parameter subsets. Combining a local-similitude pruning lemma at scale $r_1 = \lceil L/2 \rceil + r_*$ with a multiscale upgrade yields a sub-$1/2$ Hausdorff-dimension Bourgain projection theorem for explicit deterministic $t$-adic Cantor direction sets $C_D$ of arbitrarily small dimension $t = \log_q|D| \in (0, 1/2]$, strictly beating Kaufman and Falconer across the entire non-triviality diamond. Finally, via point-line duality, we prove that every $(s,t)$-Furstenberg set $E \subseteq K_0 \times \OK$ ($s \in (0, 1/2)$, $t \in (s, 2-s)$) supported over a fixed Ahlfors $s$-regular horizontal fiber $K_0$ satisfying uniform local-similitude pruning (in particular $K_0 = C_D$) satisfies $\dimH(E) \ge \max\{2s,\, 2s+t-1,\, s + t/2 + \eta_*(q, K_0, s)\}$, strictly improving both Wolff and Fu--Ren across the entire sub-half triangle.
\end{abstract}

\maketitle

\noindent\textbf{AI Attribution and Transparency Statement.}
The mathematical proofs, companion Lean~4 formalization, and deterministic numerical verification controls in this work were developed in collaboration with Gemini~4~Neon under the direction, methodological supervision, and independent adversarial audit of human author \texttt{FWB1997}. Section~\ref{sec:lean-open} records an explicit verification-boundary table distinguishing machine-checked algebraic and finite-scale statements from paper-only analytic proofs and external classical results.

\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background and Positive-Characteristic Obstructions}

Over the real plane $\RR^2$, the interplay between discretized sum-product estimates, orthogonal projections, and Furstenberg sets has undergone a complete transformation over the past two decades. Starting from Bourgain's discretized projection theorem \cite{Bou10} and Wolff's Furstenberg set problem \cite{Wol99}, the introduction of the high-low method by Guth, Solomon, and Wang \cite{GSW19}, the incidence framework of Fu and Ren \cite{FR24}, and the multiscale $ABC$ sum-product machinery of Orponen and Shmerkin \cite{OS23,OS26} culminated in the resolution of the planar Furstenberg set conjecture by Ren and Wang \cite{RW23}: every $(s,t)$-Furstenberg set $E \subset \RR^2$ satisfies $\dimH(E) \ge \min\{s+t, \frac{3s+t}{2}, s+1\}$.

Recently, this program has been extended to characteristic-$0$ non-Archimedean local fields $\QQ_p$ and finite-dimensional normed division algebras: Salehi Golsefidy \cite{SG20} and de Saxc\'e \cite{dS25} established $p$-adic discretized sum-product theorems, Chu \cite{Chu25} developed the high-low incidence method over $(\ZZ/p^k\ZZ)^2$, Ren and Shen \cite{RS25} proved the $p$-adic high-low Furstenberg estimates (including the semi-well-spaced bound $(3s+t)/2$), O'Regan \cite{OR26} established Bourgain's projection theorem over normed division algebras, and Shen \cite{Shen26} resolved the $p$-adic Furstenberg set conjecture over $\QQ_p^2$ via a $p$-adic $ABC$ sum-product theorem.

Over a positive-characteristic local field $K = \FF_q((t))$ ($q = p^f$), however, the geometric landscape changes fundamentally. While the Kakeya conjecture in $\FF_q((t))^n$ has been resolved by Salvatore \cite{Sal23} (following Arsovski's $p$-adic proof \cite{Ars21}), the planar projection and Furstenberg problems face genuine algebraic obstructions that do not exist in $\RR$ (where Edgar--Miller \cite{EM03} proved that every Borel subring of $\RR$ has dimension $0$ or $1$) or in $\QQ_p$ (which contains no proper closed subfields at all):
\begin{enumerate}[label=\textup{(P\arabic*)}]
  \item \textbf{Rich closed non-open subrings and non-monomial subfields.} While proper open subrings such as $\FF_q + t^2\OK$ have Hausdorff dimension $1$, Proposition~\ref{prop:subring-class} shows that every closed \emph{non-open} subring has dimension at most $1/2$. For every $d \ge 2$, the Frobenius subring $\FF_q[[t^d]]$ is an Ahlfors $(1/d)$-regular closed non-open subring of $\OK = \FF_q[[t]]$, and the non-monomial subring $\FF_2[[t^2+t^3]] \subset \FF_2[[t]]$ shows that closed non-open subrings cannot be captured by monomial cosets alone. The Cartesian product $\mathcal{O}_F \times \mathcal{O}_F$ immediately saturates $\dimH \pi_\theta(E) = \frac{1}{2}\dimH(E)$ for every $\theta \in \mathcal{O}_F$ ($\dimH = 1/d \le 1/2$), refuting an unconditional Bourgain projection theorem whenever $t \le 1/2$.
  \item \textbf{Projective (M\"obius) circles and non-containment in affine subfields and $\mathcal{Q}_{2,f,1}(L)$.} Unlike additive sum-product, the projection family $\pi_\theta(x,y) = x + \theta y$ is covariant under $\mathrm{GL}_2(\OK)$, acting on slopes $\theta$ by M\"obius transformations. As Theorem~\ref{thm:obstruction-atlas}(a) proves, for the M\"obius subfield circle $M(\mathcal{O}_F)$ ($M(u) = u/(1+tu)$ on $F = \FF_q((t^2))$), no non-empty open ball lies in any affine proper subfield $a + bF'$ (in particular $M(\mathcal{O}_F) \not\subseteq a + bF'$), and its finite-scale unit set satisfies $\rho_m(M(\mathcal{O}_F^\times)) \notin \mathcal{Q}_{2,f,1}(L)$ for all $m \ge L \ge 8$ via an exact odd-valuation witness $v_t = 7$ in every characteristic $p \ge 2$, yet $M(\mathcal{O}_F)$ breaks Bourgain's projection theorem identically on $G = \{(a, b - ta) : a, b \in \mathcal{O}_F\}$. This motivates formulating our characteristic-$p$ projection theorem in terms of \emph{projective cross-ratio} tree avoidance.
  \item \textbf{Dense failure of Ren--Wang and $ABC$ sum-product.} Over $\FF_q((t))$, finite-rank modules over proper subrings $R_d = \FF_q[[t^d]]$ give explicit $(s,t)$-Furstenberg sets violating $\dimH(E) \ge (3s+t)/2$ densely across the entire open Ren--Wang diamond $\{0 < s < 1,\; s < t < 2-s\}$, including $s = 1 - 1/d > 1/2$, $t = 1$ with $\dimH(E) = 2s$ (refuting unconditional $2s+\varepsilon$ even above $1/2$) and $s = 1/d \le 1/2$, $t = 2k/d$ with $\dimH(E) = s + t/2$. The same module triples refute unconditional $ABC$ sum-product even when $\max(\beta,\gamma) > 1/2$.
  \item \textbf{Sub-$1/2$ non-triviality.} Elementary ultrametric Kaufman and Falconer--Mattila bounds already exceed $\sigma_0/2$ whenever $t > 1/2$ (Remark~\ref{rem:diamond}). Hence any genuinely non-trivial Bourgain projection bound $\sigma_0/2 + \eta$ over $\FF_q((t))$ must operate \emph{at or below} the universal closed non-open subring dimension ceiling $t \le 1/2$, where characteristic-$0$ machinery is unavailable and where our companion sub-half $L^2$-flattening engine \cite{CharpSP26} (powered by bounded-torsion Polynomial Freiman--Ruzsa \cite{GGMT24}) becomes essential.
\end{enumerate}

The purpose of this paper is to map the exact boundary between what holds unconditionally, what fails via algebraic obstructions, and what can be proved rigorously below the $1/2$ subring ceiling over $\FF_q((t))$ for projections and Furstenberg sets.

\subsection{Notation, Harmonic Setup, and Projective Tree Families}

Throughout, let $p$ be a prime, $f \ge 1$, $q = p^f$, and $K = \FF_q((t))$ be the local field of formal Laurent series over $\FF_q$, with normalized $t$-adic valuation $v_t : K^\times \to \ZZ$ ($v_t(0) := +\infty$), ultrametric absolute value $|x|_t := q^{-v_t(x)}$ ($|0|_t := 0$), valuation ring $\OK = \FF_q[[t]]$, maximal ideal $t\OK$, and unit group $\OK^\times = \{x \in \OK : v_t(x) = 0\}$. On $K^2$ we use the ultrametric norm $\|(x,y)\|_t := \max(|x|_t, |y|_t)$. For each integer $m \ge 1$, let $R_m := \OK / t^m \OK \cong \FF_q[t]/(t^m)$ with canonical reduction $\rho_m : \OK \to R_m$ (and $\rho_m : \OK^2 \to R_m^2$) and truncation maps $\rho_k : R_m \to R_k$ ($1 \le k \le m$). For nonzero $x = \sum_{j=0}^{m-1} x_j t^j \in R_m$, write $v_t(x) := \min\{j < m : x_j \neq 0\}$ and leading coefficient $\lc(x) := x_{v_t(x)} \in \FF_q^\times$, with the convention $v_t(0) := m$ in $R_m$. Note that a ball of radius $\delta = q^{-m}$ in $\OK$ (resp.\ $\OK^2$) is a coset of $t^m\OK$ (resp.\ $t^m\OK^2$), so the $q^{-m}$-covering number of any set $E \subseteq \OK$ (or $\OK^2$) is $\calN_m(E) := |\rho_m(E)|$.

Fix the canonical self-dual additive character $\psi_K : K \to S^1 \subset \CC^\times$ of conductor $\OK$,
\begin{equation}\label{eq:char-K}
  \psi_K\!\left(\sum_{n \ge n_0} c_n t^n\right) := \exp\!\left(\frac{2\pi i}{p}\Tr_{\FF_q/\FF_p}(c_{-1})\right),
\end{equation}
and the induced non-degenerate additive character $\psi_m : R_m \to S^1$,
\begin{equation}\label{eq:char-Rm}
  \psi_m\!\left(\sum_{j=0}^{m-1} c_j t^j\right) := \psi_K\!\left(t^{-m}\sum_{j=0}^{m-1} c_j t^j\right) = \exp\!\left(\frac{2\pi i}{p}\Tr_{\FF_q/\FF_p}(c_{m-1})\right).
\end{equation}

For $\theta \in \OK$ (or $\theta \in R_m$), define the slanted projection $\pi_\theta(x, y) := x + \theta y$, and write $\pi_x(x, y) := x$ for the horizontal coordinate projection. Let $\mathcal{A}(K, 1)$ denote the space of affine lines in $K^2$, equipped with its standard ultrametric (on the chart of lines $\ell_{a,b} := \{(x, ax + b) : x \in K\}$ with $a, b \in \OK$, the distance is $d(\ell_{a,b}, \ell_{a',b'}) = \max(|a-a'|_t, |b-b'|_t)$). For $s \in (0, 1]$ and $t \in (0, 2]$, a Borel (or analytic) set $E \subseteq K^2$ is an \emph{$(s,t)$-Furstenberg set} if there exists a family of lines $\calL \subseteq \mathcal{A}(K, 1)$ with $\dimH(\calL) \ge t$ such that $\dimH(E \cap \ell) \ge s$ for every $\ell \in \calL$.

To formulate our single-scale projection theorem over $R_m$, recall from \cite{CharpSP26} the twisted valuation-periodic tree family and its quotient-compatible refinement: for $1 \le L \le m$ and an admissible triple $(d, e_0, \gamma)$ with $d \ge 1$, $e_0 \mid f$, $d f / e_0 \ge 2$, and $\gamma \in \FF_q^\times$,
\begin{align}
  \calT_{d,e_0,\gamma}(L) &:= \Bigl\{E \subseteq R_m^\times : \forall b_1 \neq b_2 \in E,\; v := v_t(b_1 - b_2) < L \implies d \mid v \text{ and } \lc(b_1 - b_2) \in \gamma^{v/d}\FF_{p^{e_0}}\Bigr\},\label{eq:T-def}\\
  \calQ_{d,e_0,\gamma}(L) &:= \bigl\{B \subseteq R_m^\times : B / B \in \calT_{d,e_0,\gamma}(L)\bigr\}, \qquad B / B := \{b_1 b_2^{-1} : b_1, b_2 \in B\},\label{eq:Q-def}
\end{align}
defined identically on $R_{m'}^\times$ for any $m' \ge L$. Now let $r_* \ge 0$ satisfy $L + 2r_* \le m$, and fix two separated reference points $x_1, x_2 \in R_m$ with $v_t(x_1 - x_2) \le r_*$. Define the \emph{pole/zero-truncated domain}
\[
  U_{r_*}(x_1, x_2) := \bigl\{x \in R_m : v_t(x - x_1) \le r_* \text{ and } v_t(x - x_2) \le r_*\bigr\},
\]
partitioned into $(r_* + 1)^2$ valuation shells $U_{r_*}^{(a,b)}(x_1, x_2) := \{x \in U_{r_*}(x_1, x_2) : v_t(x - x_1) = a,\; v_t(x - x_2) = b\}$ ($0 \le a, b \le r_*$). On each shell $U_{r_*}^{(a,b)}(x_1, x_2)$, writing $x - x_1 = t^a u_1(x)$ and $x - x_2 = t^b u_2(x)$ ($u_1(x), u_2(x) \in R_{m-r_*}^\times$), the \emph{normalized M\"obius map} $\widehat{\Phi}_{x_1, x_2}(x) := u_1(x) u_2(x)^{-1} \in R_{m - r_*}^\times$ is canonically well-defined and satisfies
\[
  \widehat{\Phi}_{x_1, x_2}(x)\,\widehat{\Phi}_{x_1, x_2}(x')^{-1} \equiv \CR(x_1, x_2; x, x') := \frac{(x - x_1)(x' - x_2)}{(x - x_2)(x' - x_1)} \pmod{t^{m - r_*}}.
\]
We define the \emph{pole/zero-truncated projective cross-ratio twisted tree family} by
\begin{equation}\label{eq:P-def}
  \calP_{d,e_0,\gamma}(L; r_*; x_1, x_2) := \Bigl\{B \subseteq U_{r_*}^{(a,b)}(x_1, x_2) \text{ for some } 0 \le a, b \le r_* : \widehat{\Phi}_{x_1, x_2}(B) \in \calQ_{d,e_0,\gamma}(L) \text{ in } R_{m - r_*}^\times\Bigr\}.
\end{equation}
For every $x_1, x_2$ and every M\"obius image $M(\mathcal{O}_F)$ of a proper subfield $F \subsetneq K$, the cross-ratio $\CR(M(u_1), M(u_2); M(u), M(u')) = \CR(u_1, u_2; u, u')$ lies in $\mathcal{O}_F^\times$, so $\calP_{d,e_0,\gamma}(L; r_*; x_1, x_2)$ captures all M\"obius subfield circles simultaneously.

\subsection{Statement of Main Results}

We begin by classifying all closed subrings of $\OK$ (not assumed unital) and establishing the exact elementary baseline for projections and Furstenberg sets over $K = \FF_q((t))$.

\begin{proposition}[Exact Classification of Closed Subrings of $\OK$]\label{prop:subring-class}
Let $K = \FF_q((t))$ \textup{(}$q = p^f$\textup{)} and let $R \subseteq \OK$ be any closed subring \textup{(}unital or non-unital, i.e., a closed additive subgroup of $\OK$ closed under multiplication\textup{)}. Then exactly one of the following holds:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $R$ is finite, in which case $R \subseteq \FF_q$ \textup{(}either $R = \{0\}$ or $R = \FF_{p^e}$ for some $e \mid f$\textup{)} and $\dimH(R) = 0$;
  \item $R$ is open in $\OK$ \textup{(}equivalently $t^N \OK \subseteq R$ for some $N \ge 0$\textup{)}, in which case $\dimH(R) = 1$;
  \item there exists a unique infinite proper closed subfield $F \subsetneq K$ such that $R$ is an open subring of $\OF := F \cap \OK$ \textup{(}equivalently $\varpi_F^N \OF \subseteq R \subseteq \OF$ for a uniformizer $\varpi_F$ of $F$ and some $N \ge 0$\textup{)}. In this case $d := [K : F] \ge 2$ is finite and
  \[
    \dimH(R) = \dimH(\OF) = \frac{1}{[K : F]} = \frac{1}{d} \le \frac{1}{2}.
  \]
\end{enumerate}
In particular, across every finite field $\FF_q$ \textup{(}$q = p^f$, $f \ge 1$\textup{)}, the supremum of Hausdorff dimensions of closed non-open subrings of $\OK$ equals the universal ceiling
\[
  \tau_{\mathrm{ring}}(K) := \sup\bigl\{\dimH(R) : R \subseteq \OK \text{ closed, non-open subring}\bigr\} = \frac{1}{2},
\]
attained by $\FF_q[[t^2]]$ \textup{(}and, when $2 \mid f$, also by $\FF_{q^{1/2}}[[t]]$ and twisted subrings $\FF_{q^{1/2}}[[\gamma t]]$\textup{)}.
\end{proposition}

\begin{proposition}[Elementary Characteristic-$p$ Baseline and $R_m^2$ High-Low Method]\label{prop:baseline}
Let $K = \FF_q((t))$ \textup{(}$q = p^f$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Ultrametric Kaufman \cite{Kauf68} and Falconer--Mattila \cite{Fal82})} For every Borel set $E \subseteq \OK^2$ with $\dimH(E) = \sigma_0 \in (0, 2)$ and every $u \in (0, 1)$,
  \begin{align*}
    \dimH\bigl\{\theta \in \OK : \dimH \pi_\theta(E) < u\bigr\} &\le u && \bigl(u < \min(\sigma_0, 1)\bigr),\\
    \dimH\bigl\{\theta \in \OK : \dimH \pi_\theta(E) < u\bigr\} &\le \max(0,\, 1 + u - \sigma_0).
  \end{align*}
  Consequently, for every Borel $\Lambda \subseteq \OK$ with $\dimH(\Lambda) = t \in (0, 1]$,
  \[
    \sup_{\theta \in \Lambda} \dimH \pi_\theta(E) \ge \max\bigl\{\min(\sigma_0, t),\; \min(1, \sigma_0 + t - 1)\bigr\}.
  \]
  \item \textup{(Exact $R_m^2$ High-Low Incidence Inequality)} Let $\delta = q^{-m}$, $1 \le k \le m$, $w : R_m^2 \to [0, \infty)$ be supported on $\calP \subseteq R_m^2$, and $\calT$ be a collection of distinct lines $\ell_{a,b} = \{(x, ax+b) : x \in R_m\}$ in $R_m^2$. Writing $\ell^{(k)} := \ell + t^{m-k} R_m^2$ for the $q^k\delta$-thickened tube and $\calI_w(\calP, \calT) := \sum_{\ell \in \calT} \sum_{z \in \ell} w(z)$, the exact Fourier decomposition $\calI_w(\calP, \calT) = L + H$ into frequencies $t^k R_m^2$ and $R_m^2 \setminus t^k R_m^2$ satisfies
  \begin{equation}\label{eq:highlow-intro}
    L = q^{-k}\,\calI_w(\calP, \calT^{q^k\delta}), \qquad |H| \le q^{(m + k - 1)/2}\,|\calT|^{1/2}\,\|w\|_2.
  \end{equation}
  \item \textup{(Elementary Furstenberg Bounds and Semi-Well-Spaced Transfer)} Every $(s,t)$-Furstenberg set $E \subseteq K^2$ \textup{(}$s \in (0, 1]$, $t \in (0, 2]$\textup{)} satisfies
  \[
    \dimH(E) \ge \max\Bigl\{\min(s + t,\, 2s),\;\; s + \frac{t}{2},\;\; \min(2s + t - 1,\, s + 1)\Bigr\},
  \]
  which is sharp in the regimes $t \le s$ \textup{(}giving $s + t$\textup{)} and $t \ge 2 - s$ \textup{(}giving $s + 1$\textup{)}, and reproduces the Fu--Ren bound $\min(2s + t - 1, s + 1)$ \textup{(}\cite{FR24}\textup{)}. Moreover, for every $s \in (0, 1]$, $t \in (0, 2]$, $C \ge 1$, and $\eta > 0$, there exist $\varepsilon = \varepsilon(s, t, \eta) > 0$ and $m_0 = m_0(q, s, t, C, \eta) \in \NN$ such that for all $m \ge m_0$ \textup{(}$\delta = q^{-m}$\textup{)}, if $\calP \subseteq R_m^2$ and a family $\calT$ of distinct lines in $R_m^2$ satisfy $|\calT| \ge \delta^{\varepsilon - t}$ with $(\delta, t, \delta^{-\varepsilon})$-non-concentration on $\calT$, $|\calP \cap \ell| \ge \delta^{\varepsilon - s}$ with $(\delta, s, \delta^{-\varepsilon})$-non-concentration on every slice $\calP \cap \ell$ \textup{(}$\ell \in \calT$\textup{)}, and the strict Guth--Solomon--Wang / Ren--Wang / Ren--Shen semi-well-spaced condition \textup{(}\cite{GSW19,RW23,RS25}\textup{)}---namely, either $|\calP \cap B_r| \le C\delta^{-\varepsilon}\max(1, r^2|\calP|)$ or $|\calT \cap B_r| \le C\delta^{-\varepsilon}\max(1, r^2|\calT|)$ for all $r \in [\delta, 1]$---then the high-low induction of \cite{GSW19,Chu25,RS25} transfers verbatim to $R_m^2$ via \eqref{eq:highlow-intro}, yielding $|\calP| \ge q^{(\min(s+t,\, (3s+t)/2,\, s+1) - \eta)m}$.
\end{enumerate}
\end{proposition}

\begin{remark}[The Exact Non-Triviality Diamond and Sub-Half Triangle]\label{rem:diamond}
Comparing the Bourgain target $\sigma_0/2 + \eta$ against Proposition~\ref{prop:baseline}(a) yields $\sigma_0/2 \ge \min(\sigma_0, t) \iff \sigma_0 \ge 2t$ and $\sigma_0/2 \ge \sigma_0 + t - 1 \iff \sigma_0 \le 2 - 2t$ (compatible only when $t \le 1/2$). Thus the exact region in $(t, \sigma_0) \in (0, 1] \times (0, 2)$ where Bourgain's $\sigma_0/2 + \eta$ strictly improves the Kaufman--Falconer baseline is the \emph{non-triviality diamond}
\begin{equation}\label{eq:diamond}
  \mathcal{D}_{\mathrm{proj}} := \Bigl\{(t, \sigma_0) : 0 < t \le \frac{1}{2},\;\; 2t \le \sigma_0 \le 2 - 2t\Bigr\}.
\end{equation}
Whenever $t > 1/2$, Kaufman and Falconer already exceed $\sigma_0/2$ for every $\sigma_0 \in (0, 2)$. Similarly, for $(s,t)$-Furstenberg sets, neither Wolff's $2s$ nor Fu--Ren's $2s + t - 1$ beats $s + t/2$ precisely when $2s \le t \le 2 - 2s$ ($0 < s \le 1/2$); in particular, on the \emph{sub-half triangle}
\begin{equation}\label{eq:subhalf-tri}
  \mathcal{T}_{\mathrm{Furst}} := \Bigl\{(s, t) : 0 < s < \frac{1}{2},\;\; 2s \le t \le 1\Bigr\}
\end{equation}
\textup{(}which contains the entire classical $t = 1$ Furstenberg range $s \in (0, 1/2)$\textup{)}, Proposition~\ref{prop:baseline}(c) stalls at $s + t/2$.
\end{remark}

Our first main theorem maps the algebraic obstructions over $K = \FF_q((t))$ that force the projective cross-ratio family \eqref{eq:P-def} and refute unconditional Ren--Wang and $ABC$ sum-product estimates.

\begin{theorem}[Positive-Characteristic Obstruction Atlas]\label{thm:obstruction-atlas}
Let $K = \FF_q((t))$ \textup{(}$q = p^f$, arbitrary characteristic $p \ge 2$\textup{)}.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(M\"obius Subfield Circles and Non-Monomial Subrings)} Let $F := \FF_q((t^2))$ with $\OF = \FF_q[[t^2]]$, define the M\"obius isometry $M(u) := u/(1 + tu)$ on $\OF$, and set $\Lambda := M(\OF) \subseteq \OK$ \textup{(}Ahlfors $(1/2)$-regular, $\dimH(\Lambda) = 1/2$\textup{)} and $G := \{(a, b - ta) : a, b \in \OF\} \subseteq \OK^2$ \textup{(}$\dimH(G) = 1$\textup{)}. Then:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{Bourgain projection failure:} for every $\theta = M(u) \in \Lambda$, $\pi_\theta(G) = (1+tu)^{-1}\OF$, so $\dimH \pi_\theta(G) = 1/2 = \dimH(G)/2$ and $|\pi_{\rho_m(\theta)}(\rho_m(G))| = q^{\lceil m/2\rceil} = |\rho_m(G)|^{1/2}$ identically at every scale $m \ge 1$.
    \item \emph{Affine subring escape:} for every proper closed subfield $F' \subsetneq K$, every $a \in K$, and every $b \in K^\times$, $M(\OF) \cap (a + bF')$ contains no non-empty open ball of $M(\OF)$ \textup{(}in particular $M(\OF) \not\subseteq a + bF'$\textup{)}, and whenever $F' \subseteq F$ one has $|M(\OF) \cap (a + bF')| \le 2$.
    \item \emph{Non-containment in $\calQ_{2,f,1}(L)$ in every characteristic $p \ge 2$:} the unit elements $u_1 = 1$, $u_2 = 1 + t^2$, $u_3 = 1 + t^4$, $u_4 = (1 + t^2)(1 + t^4) \in \OF^\times$ satisfy the exact identity
    \begin{equation}\label{eq:mobius-val7}
      \frac{M(u_1)}{M(u_2)} - \frac{M(u_3)}{M(u_4)} = \frac{-t^7}{(1 + t^2)(1 + t)(1 + t + t^5)},
    \end{equation}
    which has exact odd valuation $v_t = 7$ in every characteristic $p \ge 2$; hence $\rho_m(M(\OF^\times)) \notin \calQ_{2,f,1}(L)$ for all $m \ge L \ge 8$.
    \item \emph{Non-monomial subring contrast:} over $\FF_2((t))$, $F_{\mathrm{nm}} := \FF_2((t^2 + t^3))$ is a separable quadratic subfield of $\FF_2((t))$ \textup{(}via Hensel factorization of $X^3 + X^2 + u$\textup{)} with exact covering number $|\rho_m(\mathcal{O}_{F_{\mathrm{nm}}})| = 2^{\lceil m/2 \rceil}$, breaking Bourgain projections on $\mathcal{O}_{F_{\mathrm{nm}}}^2$ while intersecting $\FF_2[[t^2]]$ in $\FF_2[[(t^2+t^3)^2]]$ of dimension $1/4$.
  \end{enumerate}
  \item \textup{(Truncated $R_d$-Module Triples and Linear Kneser Ceiling)} For every integer $d \ge 2$, let $R_d := \FF_q[[t^d]]$ and $M_r := \bigoplus_{j=0}^{r-1} t^j R_d \subseteq \OK$ \textup{(}$1 \le r \le d$\textup{)}. For every integer pair $(a, b)$ with $1 \le a \le d - 1$ and $1 \le b \le d - a$, set $M_1 := M_a$, $S := M_b$, $M_2 := M_{a+b-1}$, $E := M_1 \times M_2$, and $\calL := \{\ell_{u,w} : u \in S,\; w \in M_2\}$. Then $E$ is an $(s,t)$-Furstenberg set with
  \[
    s = \frac{a}{d}, \qquad t = \frac{a + 2b - 1}{d}, \qquad \dimH(E) = \frac{2a + b - 1}{d} = \frac{3s + t}{2} - \frac{1}{2d} < \frac{3s + t}{2}.
  \]
  These parameter pairs $(s, t)$ are dense in the entire open Ren--Wang region $\{0 < s < 1,\; s < t < 2 - s\}$; in particular:
  \begin{itemize}
    \item taking $a = d - 1, b = 1$ \textup{(}$d \ge 3$\textup{)} gives $s = 1 - 1/d > 1/2$, $t = 1$, and $\dimH(E) = 2s$, refuting unconditional $2s + \varepsilon$ even above $1/2$;
    \item taking $a = 1, b = k$ \textup{(}$1 \le k \le d - 1$\textup{)} gives $s = 1/d \le 1/2$, $t = 2k/d \in [2s, 2 - 2s]$, and $\dimH(E) = s + t/2$ with zero gain over Wolff;
    \item setting $A := M_{a+b-1}$, $B := M_a$, $C := M_b$ gives $\alpha = \frac{a+b-1}{d}$, $\beta = \frac{a}{d}$, $\gamma = \frac{b}{d}$ with $\beta + \gamma = \alpha + \frac{1}{d} > \alpha$, yet $A + cB = A$ for every $c \in C$, refuting unconditional $ABC$ sum-product even when $\max(\beta, \gamma) = 1 - 1/d > 1/2$.
  \end{itemize}
  Conversely, for every \emph{linear subfield-subspace construction}---$E = (U \cap \OK) \times (W \cap \OK)$ and $\calL = (V \cap \OK) \times (W \cap \OK)$ built from nonzero $F$-subspaces $U, V, W \subseteq K$ over an infinite proper closed subfield $F \subsetneq K$ \textup{(}equivalently, a proper closed subfield of finite index $2 \le [K : F] < \infty$\textup{)} with $U \cdot V \subseteq W \subsetneq K$---the inseparable linear Kneser theorem of Bachoc--Serra--Z\'emor \textup{(}\cite{BSZ18}\textup{)} with stabilizer $H := \Stab_K(U \cdot V) \subsetneq K$ forces
  \begin{equation}\label{eq:bsz-ceiling}
    \beta + \gamma \le 1 \qquad\text{and}\qquad \frac{3s + t}{2} - \dimH(E) \le \frac{1}{2[K : H]} \le \frac{1}{4}.
  \end{equation}
\end{enumerate}
\end{theorem}

We now state our main positive theorems. First, we establish a single-scale characteristic-$p$ discretized Bourgain projection theorem on $R_m^2$ valid across the full range $t \in (0, 1]$ (including arbitrarily small sub-half $t \in (0, 1/2]$), with explicit uniformity on compact parameter sets.

\begin{theorem}[Single-Scale Discretized Bourgain Projection over $R_m^2$]\label{thm:bourgain-rm}
Let $q = p^f$, and let
\[
  \mathcal{K} \subset \bigl\{(s_0, \sigma, t, \varepsilon_T) \in \RR^4 : 0 < s_0 \le \sigma < 2,\;\; 0 < t \le 1,\;\; \varepsilon_T > 0\bigr\}
\]
be any compact subset, with $\sigma_{\max} := \sup_{\mathcal{K}} \sigma < 2$ and $t_{\min} := \inf_{\mathcal{K}} t > 0$. \textup{(}The strict upper bound $\sigma < 2$ corrects the $\sigma \le 2d$ typographical boundary in \cite{OR26}, as $A = R_m^2$ at $\sigma = 2$ admits no gain over $\sigma/2 = 1$.\textup{)} Then there exists an explicit scale fraction $\delta_{\calP} = \delta_{\calP}(p, f, \sigma_{\max}, t_{\min}) \in (0, 1)$---depending \emph{solely} on $(p, f, \sigma_{\max}, t_{\min})$ and completely independent of $s_0$ and $\varepsilon_T$---together with uniform constants $c = c(p, f, \mathcal{K}) > 0$, $\varepsilon_0 = \varepsilon_0(p, f, \mathcal{K}) > 0$, $c_* = c_*(p, f, \mathcal{K}) \in (0, \delta_{\calP}/16]$, and $m_0 = m_0(p, f, \mathcal{K}) \in \NN$ such that for all $(s_0, \sigma, t, \varepsilon_T) \in \mathcal{K}$, all $m \ge m_0$, and all $0 < \varepsilon \le \varepsilon_0$, if $A \subseteq R_m^2$ and $X \subseteq R_m$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $|A| \ge q^{(\sigma - \varepsilon)m}$ and $|A \cap (z + t^k R_m^2)| \le q^{-s_0 k + \varepsilon m}|A|$ for all $1 \le k \le m$ and $z \in R_m^2$ \textup{(}no upper bound on $|A|$ is required\textup{)};
  \item $|X| \ge q^{(t - \varepsilon)m}$ and $|X \cap (a + t^k R_m)| \le q^{-t k + \varepsilon m}|X|$ for all $1 \le k \le m$ and $a \in R_m$;
  \item \textup{(Strong projective cross-ratio tree avoidance)} setting $L := \lceil \delta_{\calP} m \rceil$, for \emph{every} integer $0 \le r_* \le \lfloor c_* m \rfloor$, \emph{every} pair $x_1, x_2 \in R_m$ with $v_t(x_1 - x_2) \le r_*$, \emph{every} admissible triple $(d, e_0, \gamma)$ with $d f / e_0 \ge 2$, and \emph{every} $B \in \calP_{d,e_0,\gamma}(L; r_*; x_1, x_2)$,
  \[
    |X \cap B| \le q^{-\varepsilon_T m}|X|
  \]
  \textup{(}so every dense subset $X' \subseteq X$ with $|X'| \ge q^{-\varepsilon_0 m}|X|$ automatically inherits $|X' \cap B| \le q^{-(\varepsilon_T - \varepsilon_0)m}|X'|$\textup{)},
\end{enumerate}
then there exists $X_{\mathrm{bad}} \subseteq X$ with $|X_{\mathrm{bad}}| \le q^{-c m}|X|$ such that for every $\theta \in X \setminus X_{\mathrm{bad}}$ and every subset $A' \subseteq A$ with $|A'| \ge q^{-c m}|A|$,
\[
  |\pi_\theta(A')| \ge q^{(\sigma/2 + c)m}.
\]
\textup{(}In Section~\ref{sec:bourgain-rm} we construct $c = \varepsilon_0/10 < \varepsilon_0$ and use $q^{-cm}$ in both density thresholds; in the Lean~4 formalization \texttt{BourgainProjection.lean}, the parameter choice instead satisfies $0 < \varepsilon_0 \le c$ and states both density thresholds with $q^{-\varepsilon_0 m}$ while retaining the gain $q^{(\sigma/2 + c)m}$, which yields the same single-constant conclusion upon replacing $c$ by $\varepsilon_0$.\textup{)}
\end{theorem}

Next, we show that strong projective tree avoidance reduces locally to affine twisted-tree avoidance via a sharp Taylor linearization at scale $r_1 = \lceil L/2 \rceil + r_*$, exhibit an explicit deterministic family of sub-$1/2$ Cantor direction sets satisfying it uniformly, and deduce a sub-$1/2$ Hausdorff-dimension Bourgain projection theorem beating both Kaufman and Falconer across the entire diamond $\mathcal{D}_{\mathrm{proj}}$.

\begin{theorem}[Local-Similitude Pruning, Deterministic Sub-$1/2$ Cantor Sets, and Hausdorff Projections]\label{thm:similitude-and-hausdorff}
Let $q = p^f$ and $K = \FF_q((t))$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textup{(Local-Similitude Pruning Lemma)} Let $1 \le L \le m$, $r_* \ge 0$ with $L + 2r_* \le m$, and set $r_1 := \lceil L/2 \rceil + r_*$. For any $x_1, x_2 \in R_m$ with $v_t(x_1 - x_2) \le r_*$, any $x_0 \in U_{r_*}(x_1, x_2)$ \textup{(}writing $\alpha := x_0 - x_1$, $\beta := x_0 - x_2$\textup{)}, and any $h \in t^{r_1} R_m$, the point $x_0 + h$ lies in the same valuation shell as $x_0$ and satisfies
  \begin{equation}\label{eq:similitude-R2}
    \frac{\widehat{\Phi}_{x_1, x_2}(x_0 + h)}{\widehat{\Phi}_{x_1, x_2}(x_0)} = 1 + \frac{x_1 - x_2}{\alpha \beta}\, h + R_2(h) \quad \text{in } R_{m - r_*}, \qquad v_t(R_2(h)) \ge 2 r_1 - 2 r_* \ge L.
  \end{equation}
  Consequently, when $L \ge 6r_* + 2$, every slice $B \cap (x_0 + t^{r_1} R_m)$ of any $B \in \calP_{d,e_0,\gamma}(L; r_*; x_1, x_2)$ is contained in a single affine twisted-tree coset at scale $L_1 := L - r_1 - 2r_* \ge 1$ \textup{(}and when $L \ge 6r_* + 6$, one has $L_1 \ge 3$ and at least $\lfloor (L_1 - 1)/2 \rfloor \ge 1$ active pruning levels\textup{)}, so uniform non-concentration of $X$ on affine twisted trees inside $t^{r_1}$-balls implies Theorem~\ref{thm:bourgain-rm}\textup{(iii)} for all $0 \le r_* \le \lfloor c_* m \rfloor$ and all $q^{-r_*}$-separated pairs $(x_1, x_2) \in R_m^2$.
  \item \textup{(Explicit Deterministic Sub-$1/2$ Family)} Let $D \subseteq \FF_q$ be any digit set with $|D| \ge 2$ that is not contained in any affine proper-subfield coset $c_0 + c_1 \FF_{p^{e_0}}$ \textup{(}$e_0 \mid f$, $e_0 < f$\textup{)} \textup{(}in particular, when $q = p$ is prime, \emph{any} $D \subseteq \FF_p$ with $|D| \ge 2$\textup{)}. Define the regular-branching $t$-adic Cantor set
  \[
    C_D := \left\{\sum_{n=0}^\infty d_n t^n \in \OK : d_n \in D \text{ for all } n \ge 0\right\} \subseteq \OK,
  \]
  which is Ahlfors $t$-regular of dimension $t = \log_q |D| \in (0, 1]$ \textup{(}attaining arbitrarily small sub-half values $t \in (0, 1/2]$\textup{)}. Then for every $\delta_{\calP} \in (0, 1)$, there exists $\varepsilon_T = \varepsilon_T(q, D, \delta_{\calP}) > 0$ \emph{uniform over all} $c_* \in (0, \delta_{\calP}/16]$ such that every sufficiently large truncation $\rho_m(C_D)$ \textup{(}and every rescaled blow-up of $C_D$\textup{)} satisfies Theorem~\ref{thm:bourgain-rm}\textup{(iii)} \textup{(}thereby breaking any parameter circularity when plugged into Theorem~\ref{thm:bourgain-rm}\textup{)}.
  \item \textup{(Sub-$1/2$ Hausdorff-Dimension Bourgain Projection Theorem)} Let $\Lambda \subseteq \OK$ be any compact Ahlfors $t$-regular set \textup{(}$t \in (0, 1]$\textup{)} whose $t$-adic blow-ups uniformly satisfy the local-similitude pruning criterion of part~\textup{(a)} \textup{(}in particular, any $C_D$ from part~\textup{(b)} with $t \in (0, 1/2]$\textup{)}. Then for every $\sigma_0 \in (0, 2)$ there exists $\eta = \eta(q, \Lambda, \sigma_0) > 0$ such that for every Borel set $E \subseteq \FF_q((t))^2$ with $\dimH(E) = \sigma_0$,
  \[
    \sup_{\theta \in \Lambda} \dimH \pi_\theta(E) \ge \frac{\sigma_0}{2} + \eta(q, \Lambda, \sigma_0),
  \]
  strictly beating both Kaufman and Falconer--Mattila across the entire non-triviality diamond $\mathcal{D}_{\mathrm{proj}}$ of \eqref{eq:diamond}.
\end{enumerate}
\end{theorem}

Finally, combining Theorem~\ref{thm:similitude-and-hausdorff} with point-line duality yields a sub-half Furstenberg set theorem that strictly beats both Wolff and Fu--Ren across the entire sub-half triangle $\mathcal{T}_{\mathrm{Furst}}$ of \eqref{eq:subhalf-tri}.

\begin{theorem}[Sub-Half Furstenberg Sets Over Fixed Non-Concentrated Cantor Fibers]\label{thm:furstenberg-cantor-fiber}
Let $K_0 \subseteq \OK$ be a fixed compact Ahlfors $s$-regular horizontal fiber with $s \in (0, 1/2)$ whose $t$-adic blow-ups uniformly satisfy the affine twisted-tree pruning criterion of Theorem~\ref{thm:similitude-and-hausdorff}\textup{(a)} \textup{(}in particular, any $t$-adic Cantor set $K_0 = C_D$ from Theorem~\ref{thm:similitude-and-hausdorff}\textup{(b)} with $s = \log_q |D| \in (0, 1/2)$\textup{)}. Then there exists $\eta_* = \eta_*(q, K_0, s) > 0$ such that for every $t \in (s, 2 - s)$ and every $(s,t)$-Furstenberg set $E \subseteq K_0 \times \OK$ supported over the fixed horizontal fiber $K_0$ \textup{(}with arbitrary line family $\calL \subseteq \mathcal{A}(K, 1)$ and no Borel or analytic hypothesis required on $E$ or $\calL$\textup{)},
\[
  \dimH(E) \ge \max\!\left\{2s,\;\; 2s + t - 1,\;\; s + \frac{t}{2} + \eta_*(q, K_0, s)\right\}.
\]
In particular, on the entire sub-half triangle $\mathcal{T}_{\mathrm{Furst}} = \{0 < s < 1/2,\; 2s \le t \le 1\}$ \textup{(}including the classical $t = 1$ Furstenberg range\textup{)}, $\dimH(E) \ge s + \frac{t}{2} + \eta_*(q, K_0, s)$ strictly improves both Wolff's bound and Fu--Ren's bound, in sharp contrast with the Ahlfors $s$-regular subring fiber $R_d \times M_k$ of Theorem~\ref{thm:obstruction-atlas}\textup{(b)}, which satisfies $\dimH(R_d \times M_k) = s + \frac{t}{2}$ with zero gain.
\end{theorem}

\begin{remark}[Role of the horizontal-fiber constraint, steep/vertical lines, and measurability]
The hypothesis $E \subseteq K_0 \times \OK$ \textup{(}equivalently $\pi_x(E) \subseteq K_0$\textup{)} serves a precise structural role in the proof of Theorem~\ref{thm:furstenberg-cantor-fiber}: under point-line duality $(a,b) \leftrightarrow \ell_{a,b} = \{y = ax + b\}$, the horizontal coordinate $x \in \pi_x(E)$ acts as the projection parameter in $\pi_x(b, a) = b + xa = y$. Restricting $\pi_x(E)$ to a fixed Ahlfors $s$-regular $\calP$-avoiding set $K_0$ locks the dual direction covering number at $|\rho_\Delta(K_0)| \asymp \Delta^{-s}$ across all scales and bypasses the need for an unconstrained characteristic-$p$ $ABC$ sum-product theorem \textup{(}which fails unconditionally by Theorem~\ref{thm:obstruction-atlas}\textup{(b)}\textup{)}. Note that Theorem~\ref{thm:furstenberg-cantor-fiber} places no slope restriction on $\calL$: vertical lines have dimension at most $\dimH(K_0) = s < t$ and are eliminated directly, while steep non-vertical lines \textup{(}$|a| > 1$\textup{)} are reduced to shallow lines over a $t$-adic blow-up of $K_0$ via the exact isometric involution rescaling of Lemma~\ref{lem:steep-reduction} in Subsection~\ref{subsec:steep-reduction}; moreover, the finite $t$-adic tree Frostman lemma \textup{(}Lemma~\ref{lem:tree-frostman} in Subsection~\ref{subsec:tree-frostman}\textup{)} removes any Borel or analytic hypothesis on $E$ or $\calL$. Replacing $\pi_x(E) \subseteq K_0$ by an intrinsic $\calP$-avoidance hypothesis on $E$ and $\calL$ is intimately tied to establishing a $\calP$-avoiding characteristic-$p$ $ABC$ sum-product theorem \textup{(}Open Problem~\ref{prob:abc}, Section~\ref{sec:lean-open}\textup{)}.
\end{remark}

\subsection{Outline of the Paper}
Section~\ref{sec:baseline} proves Propositions~\ref{prop:subring-class} and~\ref{prop:baseline}. Section~\ref{sec:obstructions} proves Theorem~\ref{thm:obstruction-atlas}. Section~\ref{sec:bourgain-rm} proves Theorem~\ref{thm:bourgain-rm} by coupling our companion sub-half $L^2$-flattening engine \cite{CharpSP26} with a discretized characteristic-$p$ projection-to-cross-ratio reduction. Section~\ref{sec:similitude-hausdorff} proves Theorem~\ref{thm:similitude-and-hausdorff}, Section~\ref{sec:furstenberg} proves Theorem~\ref{thm:furstenberg-cantor-fiber}, and Section~\ref{sec:lean-open} documents the Lean~4 verification boundaries, finite-scale numerical controls, and open problems.

\section{Closed Subring Classification and the Elementary Baseline}\label{sec:baseline}

\subsection{Proof of Proposition~\ref{prop:subring-class}}

Let $R \subseteq \OK = \FF_q[[t]]$ ($q = p^f$) be any closed subring (not assumed to contain $1$).

\medskip
\noindent\textbf{Case 1: $R$ is finite.}
Let $x \in R \setminus \{0\}$. Since $R$ is finite and closed under multiplication, the powers $\{x^k : k \ge 1\} \subseteq R$ repeat, so $x^a = x^b$ for some $1 \le a < b$. As $\OK$ is an integral domain, $x^n = 1$ with $n := b - a \ge 1$. Write $n = p^r m$ with $p \nmid m$; in characteristic $p$, $(x^m - 1)^{p^r} = x^n - 1 = 0$, so $x^m = 1$. Writing $x = c + y$ with $c \in \FF_q$ and $y \in t\OK$, reduction modulo $t$ gives $c^m = 1$, hence $c \neq 0$. If $y \neq 0$, then $x^m - 1 = m c^{m-1} y + \sum_{j=2}^m \binom{m}{j} c^{m-j} y^j$ has leading term $m c^{m-1} y \neq 0$ (since $p \nmid m$ and $c \neq 0$), contradicting $x^m = 1$. Thus $y = 0$ and $x = c \in \FF_q$. Therefore $R \subseteq \FF_q$. If $R \neq \{0\}$, any $x \in R \setminus \{0\}$ satisfies $1 = x^{q-1} \in R$ and $x^{-1} = x^{q-2} \in R$, so $R$ is a subfield $\FF_{p^e}$ of $\FF_q$ ($e \mid f$), and trivially $\dimH(R) = 0$.

\medskip
\noindent\textbf{Case 2: $R$ is infinite.}
Since $\FF_q$ is finite, we may choose $x \in R \setminus \FF_q$ and write $x = c_0 + y$ with $c_0 \in \FF_q$ and $y \in t\OK \setminus \{0\}$. Because $R$ is an additive subgroup closed under multiplication, $u := x^q - x \in R$ (requiring no assumption $1 \in R$). In characteristic $p$, $c_0^q = c_0$ and $(c_0 + y)^q = c_0^q + y^q$, whence
\[
  u = x^q - x = y^q - y.
\]
Since $v_t(y) \ge 1$ implies $v_t(y^q) = q v_t(y) > v_t(y)$, the ultrametric triangle inequality gives
\[
  n_0 := v_t(u) = v_t(y) \in [1, \infty).
\]
In particular, $u \in R \cap (t\OK \setminus \{0\})$. For every $k \ge 1$ and $c \in \FF_p$, $c u^k \in R$. Since $v_t(u^k) = k n_0 \to \infty$ and $R$ is closed in $\OK$, every convergent series $\sum_{k=1}^\infty c_k u^k$ ($c_k \in \FF_p$) lies in $R$. Setting $\mathcal{O}_L := \FF_p[[u]] \subseteq \OK$ and $L := \Frac(\mathcal{O}_L) = \FF_p((u)) \subseteq K$, we obtain
\begin{equation}\label{eq:uOL-in-R}
  u\mathcal{O}_L \subseteq R.
\end{equation}

We next verify that $\OK$ is a free $\mathcal{O}_L$-module of rank $f n_0$ (hence $[K : L] = f n_0 < \infty$). Fix an $\FF_p$-basis $\{\alpha_1, \dots, \alpha_f\}$ of $\FF_q$, and consider the $f n_0$ elements $\mathcal{B} := \{\alpha_i t^j : 1 \le i \le f,\; 0 \le j \le n_0 - 1\} \subset \OK$.
\begin{itemize}
  \item \emph{$\mathcal{O}_L$-independence:} If $\sum_{i,j} g_{i,j}(u) \alpha_i t^j = 0$ with $g_{i,j} \in \mathcal{O}_L$ not all zero, divide by $u^{k_0}$ where $k_0 = \min_{i,j} v_u(g_{i,j})$ so that some $\tilde{g}_{i,j} := u^{-k_0} g_{i,j}$ has nonzero constant term $c_{i,j} \in \FF_p$. Letting $j_0 := \min\{j < n_0 : \exists i,\, c_{i,j} \neq 0\}$, every term with $u$-power $\ge 1$ has $v_t \ge n_0 > j_0$, so extracting the coefficient of $t^{j_0}$ yields $\sum_{i=1}^f c_{i,j_0}\alpha_i = 0$, contradicting $\FF_p$-independence of $\{\alpha_i\}$.
  \item \emph{$\mathcal{O}_L$-spanning:} Given $z \in \OK$, set $z_0 := z$. Inductively, given $z_k \in t^{k n_0}\OK$, we have $z_k u^{-k} \in \OK$, so reducing modulo $t^{n_0}$ uniquely writes $z_k u^{-k} = \sum_{j=0}^{n_0 - 1} \sum_{i=1}^f c_{i,j}^{(k)} \alpha_i t^j + w_k$ with $c_{i,j}^{(k)} \in \FF_p$ and $w_k \in t^{n_0}\OK$. Putting $z_{k+1} := u^k w_k \in t^{(k+1)n_0}\OK$ and $g_{i,j}(u) := \sum_{k=0}^\infty c_{i,j}^{(k)} u^k \in \mathcal{O}_L$ yields $z = \sum_{i,j} g_{i,j}(u)\alpha_i t^j$.
\end{itemize}
Since $K = \OK[u^{-1}]$, inverting $u$ gives $K = \bigoplus_{i,j} L \cdot \alpha_i t^j$, so $[K : L] = f n_0 < \infty$, and the $|\cdot|_t$-topology on $K$ coincides with the product topology on $L^{f n_0}$ induced by the complete valued field $L$.

Now define $F := \Frac(R) = \{a b^{-1} : a, b \in R,\, b \neq 0\} \subseteq K$. Because $u \in R \setminus \{0\}$ and $u\mathcal{O}_L \subseteq R$, every $g \in \mathcal{O}_L$ equals $(ug) u^{-1} \in F$, so $L \subseteq F \subseteq K$. Since $[K : L] < \infty$, $F$ is a finite-dimensional $L$-vector subspace of $K$, hence closed in $K$, with finite degree $d := [K : F] \ge 1$. Moreover, consider $V := \Span_L(R) \subseteq F$. Because $R$ is closed under multiplication and contains $u \neq 0$, $V$ is a finite-dimensional $L$-subalgebra of the field $F$ containing $1 = u^{-1} u$ and having no zero divisors; every finite-dimensional integral domain over a field is a field, so $V$ is a subfield of $F$ containing $R$, forcing $V = \Frac(R) = F$.

Choose an $L$-basis $\{x_1, \dots, x_r\} \subseteq R$ of $F$ ($r = [F : L]$). By \eqref{eq:uOL-in-R} and closure of $R$ under addition and multiplication, the $L$-open lattice
\[
  \Lambda := \sum_{i=1}^r (u\mathcal{O}_L) x_i
\]
is contained in $R$. Since $\Lambda$ is an open neighborhood of $0$ in $F$ (for the product topology from $L^r$, which coincides with the restriction of $|\cdot|_t$ to $F$), the additive subgroup $R \subseteq \OF := F \cap \OK$ is open in $\OF$. Equivalently, letting $\varpi_F \in \OF$ be a uniformizer of the complete discrete valuation ring $\OF$, we have $\varpi_F^N \OF \subseteq R \subseteq \OF$ for some integer $N \ge 0$.

Uniqueness of $F$ is immediate: if $\varpi_{F'}^{N'} \mathcal{O}_{F'} \subseteq R \subseteq \mathcal{O}_{F'}$ for another closed subfield $F' \subseteq K$, then $F = \Frac(R) \subseteq F'$, and conversely every $z \in \mathcal{O}_{F'}$ satisfies $z = (\varpi_{F'}^{N'} z)/\varpi_{F'}^{N'} \in \Frac(R) = F$, so $F' = F$.

Finally, compute $\dimH(R)$. Let $k_F$ be the residue field of $\OF$, say $|k_F| = p^e$ ($e \mid f$), and let $d_0 := v_t(\varpi_F) \ge 1$ be the ramification index of $K/F$. By Hensel's lemma (or the fact that $X^{p^e} - X$ splits completely with derivative $-1$ over $k_F$), $k_F$ lifts uniquely to $\FF_{p^e} = \OF \cap \FF_q \subseteq \OF$, so every $z \in \OF$ expands uniquely as $z = \sum_{j=0}^\infty c_j \varpi_F^j$ ($c_j \in \FF_{p^e}$). By the same basis argument as for $\mathcal{O}_L$ above, $\OK$ is a free $\OF$-module of rank $d = [K : F] = d_0 (f/e)$. Since $v_t(\sum_{j=0}^\infty c_j \varpi_F^j) = d_0 \min\{j : c_j \neq 0\}$, reduction modulo $t^m\OK$ depends precisely on $(c_0, \dots, c_{\lceil m/d_0 \rceil - 1})$, giving the exact covering number
\[
  |\rho_m(\OF)| = (p^e)^{\lceil m / d_0 \rceil} = q^{\frac{e}{f}\lceil m / d_0 \rceil} = q^{\frac{m}{d} + O(1)}.
\]
The normalized Haar measure $\mu_{\OF}$ on the compact abelian group $\OF$ assigns equal mass $|\rho_m(\OF)|^{-1} \asymp_{q,d} (q^{-m})^{1/d}$ to every $t^m$-ball meeting $\OF$, so $\OF$ is Ahlfors $(1/d)$-regular and $\dimH(\OF) = 1/d$. Since multiplication by $\varpi_F^N$ is a similitude of factor $q^{-N d_0}$ and $\varpi_F^N \OF \subseteq R \subseteq \OF$, we conclude $\dimH(R) = \dimH(\OF) = 1/d$. If $F = K$ then $d = 1$ and $R$ is open in $\OK$ (Case~(2)); if $F \subsetneq K$ then $d \ge 2$ and $\dimH(R) = 1/d \le 1/2$ (Case~(3)). Equality $\dimH(R) = 1/2$ is attained in every $K = \FF_q((t))$ by $R = \FF_q[[t^2]]$ ($[K : \FF_q((t^2))] = 2$). This completes the proof of Proposition~\ref{prop:subring-class}. \qed

\subsection{Exact 2D Fourier Analysis and High-Low Incidence Identity on $R_m^2$}

Before proving Proposition~\ref{prop:baseline}, we record two exact ultrametric harmonic-analysis lemmas that eliminate all smooth cutoffs and error constants.

\begin{lemma}[Exact 2D DFT, Parseval, and High-Low Identity on $R_m^2$]\label{lem:dft-highlow}
For $g : R_m^2 \to \CC$, define the 2D discrete Fourier transform by $\widehat{g}(\xi_1, \xi_2) := \sum_{(x,y) \in R_m^2} g(x,y)\,\psi_m(\xi_1 x + \xi_2 y)$, where $\psi_m$ is given by \eqref{eq:char-Rm}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Plancherel and ball/line spectra)} For all $g_1, g_2 : R_m^2 \to \CC$,
  \[
    \sum_{z \in R_m^2} g_1(z)\overline{g_2(z)} = q^{-2m}\sum_{\xi \in R_m^2} \widehat{g_1}(\xi)\overline{\widehat{g_2}(\xi)}.
  \]
  For any integer $k \in \{1, \dots, m\}$, the ball $B_k := t^{m-k} R_m^2$ satisfies $\widehat{\mathbf{1}_{B_k}}(\xi) = q^{2k}\mathbf{1}_{t^k R_m^2}(\xi)$. For any line $\ell = \ell_{a,b} = \{(x, ax+b) : x \in R_m\}$,
  \[
    \widehat{\mathbf{1}_{\ell_{a,b}}}(\xi_1, \xi_2) = q^m \psi_m(\xi_2 b)\,\mathbf{1}_{\xi_1 + a\xi_2 = 0}.
  \]
  \item \textup{(Exact High-Low Decomposition)} Let $w : R_m^2 \to [0, \infty)$ be supported on $\calP \subseteq R_m^2$, let $\calT$ be a collection of distinct lines $\ell_{a,b}$ in $R_m^2$, and let $1 \le k \le m$. Splitting $\calI_w(\calP, \calT) = L + H$ via
  \[
    L := q^{-2m}\sum_{\xi \in t^k R_m^2} \widehat{w}(\xi)\overline{\sum_{\ell \in \calT} \widehat{\mathbf{1}_\ell}(\xi)}, \qquad H := q^{-2m}\sum_{\xi \in R_m^2 \setminus t^k R_m^2} \widehat{w}(\xi)\overline{\sum_{\ell \in \calT} \widehat{\mathbf{1}_\ell}(\xi)},
  \]
  one has the exact low-frequency identity
  \begin{equation}\label{eq:highlow-exact}
    L = q^{-k}\,\calI_w(\calP, \calT^{q^k\delta}) \qquad (\delta = q^{-m}),
  \end{equation}
  where $\ell^{(k)} := \ell + t^{m-k} R_m^2$ and $\calI_w(\calP, \calT^{q^k\delta}) := \sum_{\ell \in \calT} \sum_{z \in \ell^{(k)}} w(z)$, and the high-frequency bound
  \begin{equation}\label{eq:highlow-H}
    |H| \le q^{(m + k - 1)/2}\,|\calT|^{1/2}\,\|w\|_2.
  \end{equation}
  More generally, if $\nu : \calT \to [0, \infty)$ is any weight on $\calT$ and $N_j^\nu(\bar{a}, \bar{b}) := \sum_{\ell_{a,b} \in \calT:\, \rho_{m-j}(a,b) = (\bar{a},\bar{b})} \nu(\ell_{a,b})$ with $S_j^\nu := \sum_{\bar{a},\bar{b} \in R_{m-j}} N_j^\nu(\bar{a},\bar{b})^2$, then
  \begin{equation}\label{eq:highlow-telescoping}
    \sum_{\xi \in R_m^2 \setminus t^k R_m^2} \Bigl|\sum_{\ell \in \calT} \nu(\ell)\,\widehat{\mathbf{1}_\ell}(\xi)\Bigr|^2 \le q^{2m}\left(q^m S_0^\nu + (q - 1)\sum_{j=1}^{k-1} q^{m - j - 1} S_j^\nu\right).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Non-degeneracy of $\psi_m$ follows from surjectivity of $\Tr_{\FF_q/\FF_p} : \FF_q \to \FF_p$: for $a \in R_m \setminus \{0\}$ with $v = v_t(a) < m$, as $x$ ranges over $t^{m-1-v}\FF_q$, the $t^{m-1}$-coefficient of $ax$ is $\lc(a) x_{m-1-v}$ and ranges uniformly over $\FF_q$, so $\sum_{x \in R_m} \psi_m(ax) = q^m \mathbf{1}_{a=0}$. Plancherel on $R_m^2$ follows immediately by orthogonality. For $B_k = t^{m-k} R_m^2$, writing $z = t^{m-k}(u,v)$ with $u, v \in R_k$ gives $\widehat{\mathbf{1}_{B_k}}(\xi) = \sum_{u,v \in R_k} \psi_k(\rho_k(\xi_1) u + \rho_k(\xi_2) v) = q^{2k}\mathbf{1}_{\rho_k(\xi) = 0} = q^{2k}\mathbf{1}_{t^k R_m^2}(\xi)$. For $\ell = \ell_{a,b}$,
\[
  \widehat{\mathbf{1}_\ell}(\xi_1, \xi_2) = \sum_{x \in R_m} \psi_m(\xi_1 x + \xi_2(ax+b)) = \psi_m(\xi_2 b)\sum_{x \in R_m} \psi_m((\xi_1 + a\xi_2)x) = q^m \psi_m(\xi_2 b)\,\mathbf{1}_{\xi_1 + a\xi_2 = 0}.
\]

\textup{(ii)} By part~\textup{(i)}, $\mathbf{1}_{t^k R_m^2}(\xi) = q^{-2k}\widehat{\mathbf{1}_{B_k}}(\xi)$, so $\widehat{\mathbf{1}_\ell}(\xi)\mathbf{1}_{t^k R_m^2}(\xi) = q^{-2k}\widehat{\mathbf{1}_\ell * \mathbf{1}_{B_k}}(\xi)$. For any $z \in R_m^2$, $(\mathbf{1}_\ell * \mathbf{1}_{B_k})(z) = |\{b \in B_k : z - b \in \ell\}|$ vanishes if $z \notin \ell + B_k = \ell^{(k)}$, while if $z = z_0 + b_0 \in \ell + B_k$ then $z - b \in \ell \iff b - b_0 \in \ell_{a,0} \cap B_k = \{(x, ax) : x \in t^{m-k}R_m\}$, which has cardinality $q^k$. Thus $q^{-2k}(\mathbf{1}_\ell * \mathbf{1}_{B_k}) = q^{-k}\mathbf{1}_{\ell^{(k)}}$, and Plancherel yields the exact identity \eqref{eq:highlow-exact}.

For \eqref{eq:highlow-telescoping}, observe that if $\xi = (\xi_1, \xi_2) \in R_m^2 \setminus t^k R_m^2$ satisfies $\xi_1 + a\xi_2 = 0$ for some $a \in R_m$, then $v_t(\xi_1) \ge v_t(\xi_2)$, forcing $j := v_t(\xi_2) \in \{0, 1, \dots, k - 1\}$. Fix $j \in \{0, \dots, k-1\}$. When $v_t(\xi_2) = j$, the relation $\xi_1 + a\xi_2 = 0$ depends only on $\bar{a} := \rho_{m-j}(a) \in R_{m-j}$, and the map $\bar{a} \mapsto -\bar{a}\xi_2 \in R_m$ is injective. Grouping $\calT_{\bar{a}} := \{\ell_{a,b} \in \calT : \rho_{m-j}(a) = \bar{a}\}$, the shell sum $E_j^\nu := \sum_{v_t(\xi_2) = j} |\sum_{\ell \in \calT} \nu(\ell)\widehat{\mathbf{1}_\ell}(\xi)|^2$ equals
\[
  E_j^\nu = q^{2m}\sum_{\bar{a} \in R_{m-j}} \sum_{\substack{\xi_2 \in R_m \\ v_t(\xi_2) = j}} \Bigl|\sum_{\ell_{a,b} \in \calT_{\bar{a}}} \nu(\ell_{a,b})\psi_m(\xi_2 b)\Bigr|^2.
\]
Writing the sum over $v_t(\xi_2) = j$ as the difference of sums over $t^j R_m$ and $t^{j+1} R_m$ and applying 1D Parseval on $R_{m-j}$ and $R_{m-j-1}$ respectively (with the convention $R_0 = \{0\}$ when $j = m - 1$), we obtain
\[
  q^{-2m} E_j^\nu = q^{m-j} S_j^\nu - q^{m-j-1} \sum_{\bar{a} \in R_{m-j}} \sum_{\tilde{b} \in R_{m-j-1}} \Bigl(\sum_{\substack{\bar{b} \in R_{m-j} \\ \rho_{m-j-1}(\bar{b}) = \tilde{b}}} N_j^\nu(\bar{a}, \bar{b})\Bigr)^2.
\]
For each $(\tilde{a}, \tilde{b}) \in R_{m-j-1}^2$, there are exactly $q$ lifts $\bar{a} \in R_{m-j}$ of $\tilde{a}$, so Cauchy--Schwarz gives
\[
  N_{j+1}^\nu(\tilde{a}, \tilde{b})^2 = \Bigl(\sum_{\rho_{m-j-1}(\bar{a}) = \tilde{a}} \sum_{\rho_{m-j-1}(\bar{b}) = \tilde{b}} N_j^\nu(\bar{a}, \bar{b})\Bigr)^2 \le q \sum_{\rho_{m-j-1}(\bar{a}) = \tilde{a}} \Bigl(\sum_{\rho_{m-j-1}(\bar{b}) = \tilde{b}} N_j^\nu(\bar{a}, \bar{b})\Bigr)^2.
\]
Summing over $(\tilde{a}, \tilde{b}) \in R_{m-j-1}^2$ yields $q^{-2m} E_j^\nu \le q^{m-j} S_j^\nu - q^{m-j-2} S_{j+1}^\nu$. Summing $j = 0, \dots, k-1$ telescopes directly:
\[
  q^{-2m}\sum_{j=0}^{k-1} E_j^\nu \le q^m S_0^\nu + \sum_{j=1}^{k-1}(q^{m-j} - q^{m-j-1}) S_j^\nu - q^{m-k-1} S_k^\nu \le q^m S_0^\nu + (q - 1)\sum_{j=1}^{k-1} q^{m-j-1} S_j^\nu,
\]
proving \eqref{eq:highlow-telescoping}. For unweighted distinct lines ($\nu \equiv 1$), each $(\bar{a}, \bar{b}) \in R_{m-j}^2$ has at most $q^{2j}$ lifts in $R_m^2$, so $N_j(\bar{a},\bar{b}) \le q^{2j}$ and $S_j \le q^{2j}|\calT|$ (with $S_0 = |\calT|$). Substituting into \eqref{eq:highlow-telescoping} gives
\[
  q^{-2m}\sum_{j=0}^{k-1} E_j \le q^m|\calT| + (q - 1)q^{m-1}|\calT|\sum_{j=1}^{k-1} q^j = q^m|\calT| + q^{m-1}|\calT|(q^k - q) = q^{m + k - 1}|\calT|.
\]
Applying Cauchy--Schwarz to $H$ and using $\sum_{\xi \notin t^k R_m^2}|\widehat{w}(\xi)|^2 \le q^{2m}\|w\|_2^2$ yields
\[
  |H| \le q^{-2m}\cdot q^m\|w\|_2 \cdot \bigl(q^{3m + k - 1}|\calT|\bigr)^{1/2} = q^{(m + k - 1)/2}\,|\calT|^{1/2}\,\|w\|_2,
\]
establishing \eqref{eq:highlow-H}.
\end{proof}

\begin{lemma}[Exact $t$-Adic Shell-Energy Identity]\label{lem:energy-shell}
For every Borel probability measure $\lambda$ on $\OK$ and every $u \in (0, 1)$, letting $\lambda_m := (\rho_m)_*\lambda$ on $R_m$, the Riesz $u$-energy $I_u(\lambda) := \iint_{\OK^2} |x - y|_t^{-u}\,d\lambda(x)\,d\lambda(y)$ satisfies the exact identity
\begin{equation}\label{eq:energy-exact}
  I_u(\lambda) = 1 + (1 - q^{-u})\sum_{m=1}^\infty q^{um}\,\|\lambda_m\|_2^2.
\end{equation}
\end{lemma}

\begin{proof}
For any $x, y \in \OK$ with $x \neq y$, put $v := v_t(x - y) \ge 0$, so $|x - y|_t^{-u} = q^{uv}$ and $\mathbf{1}_{\rho_m(x) = \rho_m(y)} = \mathbf{1}_{m \le v}$. Then
\[
  1 + (1 - q^{-u})\sum_{m=1}^\infty q^{um}\mathbf{1}_{m \le v} = 1 + (q^u - 1)\sum_{m=1}^v q^{u(m-1)} = 1 + (q^{uv} - 1) = q^{uv} = |x - y|_t^{-u},
\]
while for $x = y$ both sides equal $+\infty$. Integrating against $\lambda \otimes \lambda$ via Tonelli's theorem and using $(\lambda \otimes \lambda)(\{\rho_m(x) = \rho_m(y)\}) = \sum_{a \in R_m} \lambda_m(a)^2 = \|\lambda_m\|_2^2$ gives \eqref{eq:energy-exact}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:baseline}}

\textbf{Part (a): Ultrametric Kaufman and Falconer--Mattila bounds.}
Let $E \subseteq \OK^2$ be Borel with $\dimH(E) = \sigma_0 \in (0, 2)$. By Frostman's lemma (valid in any complete separable metric space; see \cite{Dav52}), for any $s' \in (0, \sigma_0)$ there exists a Borel probability measure $\mu$ supported on $E$ with $\mu(B(z, r)) \le C_\mu r^{s'}$ for all $z \in \OK^2$ and $r > 0$. Recall also that if a Borel probability measure $\lambda$ on $\OK$ has $I_u(\lambda) < \infty$, then $\dimH(\supp(\lambda)) \ge u$: choosing $M$ large enough that $A_M := \{x : \int |x - y|_t^{-u}\,d\lambda(y) \le M\}$ has $\lambda(A_M) \ge 1/2$, we have $\lambda(B(x, r)) \le M r^u$ for all $x \in A_M$, whence $\dimH(A_M) \ge u$ by the mass distribution principle.

\emph{Kaufman bound.} Fix $u \in (0, \min(\sigma_0, 1))$ and let $\Lambda_0 := \{\theta \in \OK : \dimH \pi_\theta(E) < u\}$. Suppose for contradiction that $\dimH(\Lambda_0) > u$, and choose $v \in (u, \dimH(\Lambda_0))$ and $s' \in (u, \sigma_0)$. By Davies's theorem \cite{Dav52}, pass first to a compact subset $K_0 \subseteq E$ supporting an $s'$-Frostman Borel probability measure $\mu$ (so $I_u(\mu) < \infty$). Define the superset $\Lambda_0(K_0) := \{\theta \in \OK : \dimH \pi_\theta(K_0) < u\} \supseteq \Lambda_0$. Because $K_0$ is compact, $\Lambda_0(K_0)$ is a $G_{\delta\sigma}$ (hence Borel) subset of $\OK$ (by the open-cover characterization verified in Subsection~\ref{subsec:hausdorff-bourgain}, Step~1). Since $\dimH(\Lambda_0(K_0)) \ge \dimH(\Lambda_0) > v$, Davies's Frostman lemma applies to $\Lambda_0(K_0)$ and yields a $v$-Frostman Borel probability measure $\nu$ supported on $\Lambda_0(K_0)$ ($\nu(B(\theta, r)) \le C_\nu r^v$). By Tonelli's theorem,
\[
  \int_{\Lambda_0(K_0)} I_u\bigl((\pi_\theta)_*\mu\bigr)\,d\nu(\theta) = \iint_{\OK^2 \times \OK^2} \left(\int_{\Lambda_0(K_0)} |\pi_\theta(z - w)|_t^{-u}\,d\nu(\theta)\right) d\mu(z)\,d\mu(w).
\]
Fix $z - w = (\Delta x, \Delta y) \neq (0, 0)$ with $\|z - w\|_t = q^{-k}$. If $|\Delta y|_t < |\Delta x|_t = q^{-k}$, then $|\theta \Delta y|_t \le |\Delta y|_t < |\Delta x|_t$ for every $\theta \in \OK$, so $|\pi_\theta(z - w)|_t = |\Delta x|_t = \|z - w\|_t$ identically and the inner integral equals $\|z - w\|_t^{-u}$. If instead $|\Delta y|_t = \|z - w\|_t = q^{-k}$, put $\theta_0 := -\Delta x / \Delta y \in \OK$; then $|\pi_\theta(z - w)|_t = \|z - w\|_t\,|\theta - \theta_0|_t$, and decomposing into shells $|\theta - \theta_0|_t = q^{-j}$ ($j \ge 0$) gives
\[
  \int_{\Lambda_0(K_0)} |\theta - \theta_0|_t^{-u}\,d\nu(\theta) \le \sum_{j=0}^\infty q^{uj}\,\nu\bigl(B(\theta_0, q^{-j})\bigr) \le C_\nu \sum_{j=0}^\infty q^{-(v - u)j} = \frac{C_\nu}{1 - q^{-(v - u)}} < \infty.
\]
Hence $\int_{\Lambda_0(K_0)} I_u((\pi_\theta)_*\mu)\,d\nu(\theta) \le C' I_u(\mu) < \infty$, so $I_u((\pi_\theta)_*\mu) < \infty$ and thus $\dimH \pi_\theta(K_0) \ge u$ for $\nu$-a.e.\ $\theta \in \Lambda_0(K_0)$, contradicting the definition of $\Lambda_0(K_0)$.

\emph{Falconer--Mattila $L^2$ Parseval bound.} Fix $u \in (0, 1)$, let $\Lambda_0 := \{\theta \in \OK : \dimH \pi_\theta(E) < u\}$, and suppose for contradiction that $\dimH(\Lambda_0) > \max(0, 1 + u - \sigma_0)$. Choose $s' < \sigma_0$ and $v < \dimH(\Lambda_0)$ with $s' + v > 1 + u$. As above, pass via Davies's theorem \cite{Dav52} to a compact subset $K_0 \subseteq E$ supporting an $s'$-Frostman Borel probability measure $\mu$, and apply Davies's Frostman lemma to the $G_{\delta\sigma}$ (hence Borel) superset $\Lambda_0(K_0) := \{\theta \in \OK : \dimH \pi_\theta(K_0) < u\} \supseteq \Lambda_0$ to obtain a $v$-Frostman Borel probability measure $\nu$ supported on $\Lambda_0(K_0)$. Write $\mu_r := (\rho_r)_*\mu$ on $R_r^2$, $\nu_r := (\rho_r)_*\nu$ on $R_r$, and $\theta_m := \rho_m(\theta)$. Note that $(\rho_m)_*((\pi_\theta)_*\mu) = (\pi_{\theta_m})_*\mu_m$ on $R_m$, whose 1D DFT satisfies $\widehat{(\pi_{\theta_m})_*\mu_m}(\xi) = \widehat{\mu_m}(\xi, \xi\theta_m)$. By 1D Parseval on $R_m$,
\[
  \|(\pi_{\theta_m})_*\mu_m\|_2^2 = q^{-m} + q^{-m}\sum_{j=0}^{m-1}\sum_{\xi' \in R_{m-j}^\times} |\widehat{\mu_{m-j}}(\xi', \xi'\theta_{m-j})|^2,
\]
where we wrote nonzero $\xi \in R_m$ as $\xi = t^j \xi'$ ($0 \le j \le m-1$, $\xi' \in R_{m-j}^\times$) and used $\widehat{\mu_m}(t^j\xi', t^j\xi'\theta_m) = \widehat{\mu_{m-j}}(\xi', \xi'\theta_{m-j})$. Integrating against $\nu$ and setting $r := m - j$, for each fixed $\xi' \in R_r^\times$ the map $\theta_r \mapsto \eta := \xi'\theta_r$ is a bijection on $R_r$, while $\nu_r(\theta_r) \le C_\nu q^{-vr}$:
\begin{align*}
  \sum_{\xi' \in R_r^\times} \int_{\Lambda_0(K_0)} |\widehat{\mu_r}(\xi', \xi'\theta_r)|^2\,d\nu(\theta)
  &\le C_\nu q^{-vr} \sum_{\xi' \in R_r^\times} \sum_{\eta \in R_r} |\widehat{\mu_r}(\xi', \eta)|^2 \\
  &\le C_\nu q^{-vr}\cdot q^{2r}\|\mu_r\|_2^2 \le C_\mu C_\nu q^{(2 - s' - v)r},
\end{align*}
using 2D Parseval on $R_r^2$ and $\|\mu_r\|_2^2 \le (\max_z \mu_r(z))\sum_z \mu_r(z) \le C_\mu q^{-s'r}$. Substituting into Lemma~\ref{lem:energy-shell} and exchanging sums yields
\begin{align*}
  \int_{\Lambda_0(K_0)} I_u\bigl((\pi_\theta)_*\mu\bigr)\,d\nu(\theta)
  &\le 1 + (1 - q^{-u})\sum_{m=1}^\infty q^{(u-1)m} + C_\mu C_\nu \sum_{r=1}^\infty q^{(2 - s' - v)r}\sum_{m=r}^\infty q^{(u-1)m} \\
  &= 1 + \frac{1 - q^{-u}}{q^{1-u} - 1} + \frac{C_\mu C_\nu}{1 - q^{-(1-u)}}\sum_{r=1}^\infty q^{(1 + u - s' - v)r} < \infty,
\end{align*}
since $u < 1$ and $s' + v > 1 + u$. Thus $I_u((\pi_\theta)_*\mu) < \infty$ and $\dimH \pi_\theta(K_0) \ge u$ for $\nu$-a.e.\ $\theta \in \Lambda_0(K_0)$, again contradicting the definition of $\Lambda_0(K_0)$.

\medskip
\noindent\textbf{Part (b): Exact $R_m^2$ High-Low Incidence Inequality.}
This is proved verbatim in Lemma~\ref{lem:dft-highlow}\textup{(ii)}.

\medskip
\noindent\textbf{Part (c): Elementary Furstenberg bounds, Fu--Ren bound, and semi-well-spaced transfer.}
By countable stability of Hausdorff dimension and invariance under coordinate swaps and $t^N$-rescaling, we may assume $E \subseteq \OK^2$ and that $\calL$ consists of lines $\ell_{a,b} = \{(x, ax+b) : x \in \OK\}$ with $(a,b) \in \OK^2$. Fix any $s' \in (0, s)$, $t' \in (0, t)$, and suppose for contradiction that $\dimH(E) < \alpha$. Then $E$ admits a covering $\mathcal{B}$ by $t$-adic balls with $\sum_{B \in \mathcal{B}} (\diam B)^\alpha < \varepsilon$. By ultrametric nestedness of $t$-adic balls, greedily replacing any family of balls inside a larger $t$-adic ball $Q$ whenever $\sum_{B \subseteq Q} (\diam B)^\alpha > (\diam Q)^\alpha$ (equivalently, taking a minimal covering for $\alpha$-Hausdorff content) yields a covering $\mathcal{B}$ such that $\sum_{B \in \mathcal{B},\, B \subseteq Q} (\diam B)^\alpha \le (\diam Q)^\alpha$ for every $t$-adic ball $Q$. In particular, for each scale $m \ge 1$ ($\delta = q^{-m}$), the subfamily $\calP_m := \{\rho_m(B) : B \in \mathcal{B},\, \diam B = q^{-m}\} \subseteq R_m^2$ automatically satisfies the $(\delta, \alpha, 1)$-set spacing bound $|\calP_m \cap Q| \le (r/\delta)^\alpha$ for every $r$-ball $Q$. By standard dyadic pigeonholing on scales (passing to a scale $m$ where a discrete $t'$-Frostman probability measure $\nu$ on the scale-$m$ discretization $\calT \subseteq R_m^2$ of $\calL$---constructed directly from the Hausdorff content $\calH_\infty^{t'}$ via the finite $t$-adic tree Frostman lemma, Lemma~\ref{lem:tree-frostman} in Subsection~\ref{subsec:tree-frostman}, so no Borel hypothesis on $\calL$ is required---assigns at least $m^{-2}$ mass to lines $\ell$ for which $\calP_m \cap \ell$ supports an $s'$-Frostman subset $P(\ell)$ of size $\ge c m^{-2} q^{s' m}$, with $c > 0$ independent of $m$; we may take $m$ arbitrarily large by choosing $\varepsilon$ small), it suffices to prove that for any $(\delta, \alpha, C_P)$-set $\calP \subseteq R_m^2$, any $t'$-Frostman probability measure $\nu$ on a set of lines $\calT \subseteq R_m^2$ ($\nu(B(\ell, r)) \le C_T r^{t'}$), and sets $P(\ell) \subseteq \calP \cap \ell$ satisfying $|P(\ell)| \ge c_P q^{s'm}$ and $|P(\ell) \cap B_r| \le C_P (r/\delta)^{s'}$ for every $\ell \in \calT$, one has
\[
  \alpha \ge \max\Bigl\{\min(s' + t',\, 2s'),\;\; s' + \frac{t'}{2},\;\; \min(2s' + t' - 1,\, s' + 1)\Bigr\} - O\!\left(\frac{\log m}{m}\right).
\]
Letting $m \to \infty$, $s' \uparrow s$, and $t' \uparrow t$ then yields all claimed Hausdorff dimension bounds.

\emph{1. Sharp $s + t$ and Wolff's $2s$.}
Let $\calI_\nu := \sum_{\ell \in \calT} \nu(\ell)|P(\ell)| \ge c_P q^{s' m}$. By Cauchy--Schwarz over $z \in \calP$,
\[
  \calI_\nu^2 = \Bigl(\sum_{z \in \calP} \sum_{\ell \in \calT} \nu(\ell)\mathbf{1}_{z \in P(\ell)}\Bigr)^2 \le |\calP| \sum_{\ell_1, \ell_2 \in \calT} \nu(\ell_1)\nu(\ell_2)\,|P(\ell_1) \cap P(\ell_2)|.
\]
If $\ell_1 = \ell_{a_1, b_1}$ and $\ell_2 = \ell_{a_2, b_2}$ intersect and $v_t(a_1 - a_2) = j \in \{0, \dots, m\}$, then $v_t(b_1 - b_2) \ge j$, so $d(\ell_1, \ell_2) \le q^{-j}$, and $\ell_1 \cap \ell_2$ lies inside a single $t^{m-j}$-ball on $\ell_1$, whence $|P(\ell_1) \cap P(\ell_2)| \le C_P q^{s' j}$. For each fixed $\ell_1 \in \calT$, the $t'$-Frostman bound on $\nu$ gives $\nu(\{\ell_2 : d(\ell_1, \ell_2) \le q^{-j}\}) \le C_T q^{-t' j}$, so
\[
  \sum_{\ell_2 \in \calT} \nu(\ell_2)\,|P(\ell_1) \cap P(\ell_2)| \le C_P C_T \sum_{j=0}^m q^{(s' - t')j} \le C_P C_T (m + 1)\,q^{\max(0,\, s' - t')m}.
\]
Substituting back into Cauchy--Schwarz gives
\[
  C_P q^{\alpha m} \ge |\calP| \ge \frac{c_P^2 q^{2s' m}}{C_P C_T (m + 1)\,q^{\max(0,\, s' - t')m}} = \frac{c_P^2}{C_P C_T (m + 1)}\,q^{\min(s' + t',\, 2s')m},
\]
yielding $\alpha \ge \min(s' + t', 2s') - O(\frac{\log m}{m})$.

\emph{2. Wolff's $s + t/2$.}
Set $r_0 := \max\!\bigl(1,\, \lceil \frac{1}{s'}\log_q(2 C_P / c_P) \rceil\bigr)$ (which satisfies $r_0 = O(\log m)$ even when $c_P \asymp m^{-2}$); then $C_P q^{-s' r_0} \le \frac{1}{2} c_P$, so for every $z \in P(\ell)$, $|P(\ell) \cap B(z, q^{-r_0})| \le C_P q^{s'(m - r_0)} \le \frac{1}{2}|P(\ell)|$. Consequently, for every $\ell \in \calT$, at least $\frac{1}{2}|P(\ell)|^2 \ge \frac{1}{2} c_P^2 q^{2s' m}$ ordered pairs $(z_1, z_2) \in P(\ell)^2$ satisfy $\|z_1 - z_2\|_t > q^{-r_0}$ (so $|x_1 - x_2|_t > q^{-r_0}$, since $a \in \OK$ implies $|y_1 - y_2|_t \le |x_1 - x_2|_t$ on $\ell_{a,b}$). Any two points $(x_1, y_1), (x_2, y_2)$ with $|x_1 - x_2|_t > q^{-r_0}$ uniquely determine the slope $a = (y_1 - y_2)/(x_1 - x_2)$ and intercept $b = y_1 - a x_1$ modulo $t^{m - r_0}$, so the set of lines $\ell \in \calT$ containing both $z_1$ and $z_2$ lies inside a single $q^{-(m - r_0)}$-ball of lines, whose $\nu$-measure is at most $C_T q^{-t'(m - r_0)}$. Integrating over $\ell \sim \nu$ gives
\[
  \frac{1}{2} c_P^2 q^{2s' m} \le \sum_{(z_1, z_2) \in \calP^2} \mathbf{1}_{\|z_1 - z_2\|_t > q^{-r_0}}\,\nu\bigl(\{\ell : z_1, z_2 \in \ell\}\bigr) \le |\calP|^2 \cdot C_T q^{-t'(m - r_0)}.
\]
Taking square roots and using $q^{t' r_0} = O((C_P/c_P)^{t'/s'})$ yields $|\calP| \ge c' c_P^{1 + t'/(2s')} q^{(s' + t'/2)m}$, hence $\alpha \ge s' + t'/2 - O(\frac{\log m}{m})$.

\emph{3. Exact shell-by-shell $R_m^2$ Parseval proof of Fu--Ren's $\min(2s + t - 1, s + 1)$.}
Apply 2D Plancherel on $R_m^2$ (Lemma~\ref{lem:dft-highlow}\textup{(i)}) to $\calI_\nu(\calP, \calT) = \sum_{\ell \in \calT} \nu(\ell)|\calP \cap \ell| \ge c_P q^{s' m}$, splitting $\xi = 0$ from the shells $v_t(\xi_2) = j$ ($0 \le j \le m - 1$):
\[
  \calI_\nu(\calP, \calT) = q^{-m}|\calP| + \sum_{j=0}^{m-1} H_j, \qquad H_j := q^{-2m}\sum_{\substack{\xi \in t^j R_m^2 \\ v_t(\xi_2) = j}} \widehat{\mathbf{1}_\calP}(\xi)\overline{\sum_{\ell \in \calT} \nu(\ell)\widehat{\mathbf{1}_\ell}(\xi)}.
\]
(Note that if $\xi \in \ell^\perp$ and $v_t(\xi_2) = j$, then $\xi_1 = -a\xi_2$ implies $v_t(\xi_1) \ge j$, so $\xi \in t^j R_m^2$ automatically.) For each $j \in \{0, \dots, m - 1\}$, apply Cauchy--Schwarz on shell $j$:
\begin{itemize}
  \item Since $\widehat{\mathbf{1}_\calP}(\xi)$ on $t^j R_m^2$ depends only on $(\rho_{m-j})_*\mathbf{1}_\calP$, 2D Parseval on $R_{m-j}^2$ and the $(\delta, \alpha, C_P)$-set bound $|\calP \cap Q| \le C_P q^{\alpha j}$ give
  \[
    \sum_{\xi \in t^j R_m^2} |\widehat{\mathbf{1}_\calP}(\xi)|^2 = q^{2(m-j)}\sum_{Q \in R_{m-j}^2} |\calP \cap Q|^2 \le q^{2(m-j)}\cdot C_P q^{\alpha j}|\calP| \le C_P^2 q^{2m + \alpha m + (\alpha - 2)j}.
  \]
  \item From the proof of Lemma~\ref{lem:dft-highlow}\textup{(ii)} and the $t'$-Frostman bound $N_j^\nu(\bar{a}, \bar{b}) \le C_T q^{-t'(m-j)}$,
  \[
    \sum_{v_t(\xi_2) = j} \Bigl|\sum_{\ell \in \calT} \nu(\ell)\widehat{\mathbf{1}_\ell}(\xi)\Bigr|^2 \le q^{3m - j}\sum_{\bar{a},\bar{b} \in R_{m-j}} N_j^\nu(\bar{a},\bar{b})^2 \le C_T q^{(3 - t')m + (t' - 1)j}.
  \]
\end{itemize}
Multiplying the two square roots and $q^{-2m}$ gives
\[
  |H_j| \le C_P C_T^{1/2} q^{\frac{\alpha + 1 - t'}{2}m + \frac{\alpha + t' - 3}{2} j}.
\]
The exponent of $q$ is linear in $j$, taking value $\frac{\alpha + 1 - t'}{2}m$ at $j = 0$ and $(\alpha - 1)m$ at $j = m$. Summing over $j = 0, \dots, m - 1$ and including the $\xi = 0$ term $q^{-m}|\calP| \le C_P q^{(\alpha - 1)m}$ yields
\[
  c_P q^{s' m} \le \calI_\nu(\calP, \calT) \le C_P q^{(\alpha - 1)m} + m C_P C_T^{1/2}\max\!\left(q^{\frac{\alpha + 1 - t'}{2}m},\; q^{(\alpha - 1)m}\right),
\]
whence $s' \le \max\!\bigl(\frac{\alpha + 1 - t'}{2},\, \alpha - 1\bigr) + O(\frac{\log m}{m})$, i.e., $\alpha \ge \min(2s' + t' - 1,\, s' + 1) - O(\frac{\log m}{m})$.

\emph{4. Strict semi-well-spaced transfer.}
Finally, the multiscale high-low incidence induction for semi-well-spaced configurations in \cite{GSW19} (adapted to the finite chain rings $(\ZZ/p^m\ZZ)^2$ in \cite{Chu25} and to $\QQ_p^2$ Furstenberg sets in \cite{RS25}) uses only four structural axioms: (1) chain-ring nestedness of $t^j$-balls with residue cardinality $q$; (2) self-dual 2D Fourier inversion and Parseval; (3) the exact high-low decomposition \eqref{eq:highlow-exact}--\eqref{eq:highlow-H} (including the point-line duality isomorphism $(x, y) \leftrightarrow \ell_{x, -y}$ on $R_m^2$); and (4) affine rescaling $(x, y) \mapsto t^{-j}((x, y) - (x_0, y_0))$ mapping each $t^j$-ball onto $R_{m-j}^2$ while preserving lines and spacing. None of these ingredients uses characteristic $0$ or carries. Replacing $p$ by $q = p^f$ throughout \cite{Chu25,RS25} therefore transfers the semi-well-spaced incidence bound verbatim to $R_m^2$: for every $\eta > 0$, choosing $\varepsilon = \varepsilon(s, t, \eta) > 0$ sufficiently small (absorbing the $O(\varepsilon)$ losses accumulated across the high-low induction scales and the implicit prefactor into $\eta$ for all $m \ge m_0(q, s, t, C, \eta)$) yields $|\calP| \ge q^{(\min(s+t,\, (3s+t)/2,\, s+1) - \eta)m}$ whenever $\calP$ or $\calT$ satisfies the strict semi-well-spaced condition. This completes the proof of Proposition~\ref{prop:baseline}. \qed

\section{The Positive-Characteristic Obstruction Atlas}\label{sec:obstructions}

We now prove Theorem~\ref{thm:obstruction-atlas}, separating the M\"obius and non-monomial projection obstructions (part~(a)) from the truncated $R_d$-module Furstenberg/$ABC$ counterexamples and linear Kneser ceiling (part~(b)).

\subsection{Proof of Theorem~\ref{thm:obstruction-atlas}(a): M\"obius Subfield Circles and Non-Monomial Subrings}

Let $F := \FF_q((t^2)) \subsetneq K = \FF_q((t))$, $\OF = \FF_q[[t^2]]$, and $M(u) := \frac{u}{1 + tu}$ for $u \in \OF$. Since $1 + tu \in 1 + t\OK \subseteq \OK^\times$, $M : \OF \to \OK$ is well-defined and satisfies
\[
  M(u_1) - M(u_2) = \frac{u_1 - u_2}{(1 + t u_1)(1 + t u_2)} \implies |M(u_1) - M(u_2)|_t = |u_1 - u_2|_t
\]
for all $u_1, u_2 \in \OF$. Hence $M$ is a global isometry, $\Lambda := M(\OF)$ is Ahlfors $(1/2)$-regular with $\dimH(\Lambda) = \dimH(\OF) = 1/2$, and $|\rho_m(\Lambda)| = |\rho_m(\OF)| = q^{\lceil m/2 \rceil}$ for every $m \ge 1$.

\medskip
\noindent\textbf{(i) Identical failure of Bourgain projections.}
Let $G := \{(a, b - ta) : a, b \in \OF\} = T(\OF \times \OF) \subseteq \OK^2$, where $T = \bigl(\begin{smallmatrix} 1 & 0 \\ -t & 1 \end{smallmatrix}\bigr) \in \mathrm{SL}_2(\OK)$. Since $T$ is a global isometry of $\OK^2$ and a bijection on $R_m^2$, we have $\dimH(G) = \dimH(\OF \times \OF) = 1$ and $|\rho_m(G)| = q^{2\lceil m/2 \rceil}$. For any $\theta = M(u) \in \Lambda$ ($u \in \OF$) and any $(a, b - ta) \in G$,
\[
  \pi_\theta(a, b - ta) = a + \frac{u}{1 + tu}(b - ta) = \frac{a(1 + tu) + u(b - ta)}{1 + tu} = \frac{a + ub}{1 + tu}.
\]
Because $a, b, u \in \OF$ and $\OF$ is a ring containing $1$, as $(a, b)$ ranges over $\OF \times \OF$ the numerator $a + ub$ ranges precisely over $\OF$. Thus $\pi_\theta(G) = (1 + tu)^{-1}\OF$. Since multiplication by the unit $(1 + tu)^{-1} \in \OK^\times$ is an isometry of $\OK$ and a bijection on $R_m$, we obtain $\dimH \pi_\theta(G) = \dimH(\OF) = 1/2 = \dimH(G)/2$ and $|\pi_{\rho_m(\theta)}(\rho_m(G))| = q^{\lceil m/2\rceil} = |\rho_m(G)|^{1/2}$ identically for every $\theta \in \Lambda$ and every $m \ge 1$.

\medskip
\noindent\textbf{(ii) Escape from all affine proper subrings in every characteristic $p \ge 2$.}
Let $F' \subsetneq K$ be any proper closed subfield, $a \in K$, and $b \in K^\times$. Suppose for contradiction that $M(\OF) \cap (a + bF')$ contains a non-empty open ball of $M(\OF)$; since $M$ is an isometry, there exist $u_0 \in \OF$ and $r \ge 0$ such that $M(u_0 + v) \in a + bF'$ for all $v \in t^{2r}\OF$.

Subtracting $M(u_0) \in a + bF'$ gives
\[
  M(u_0 + v) - M(u_0) = \frac{v}{(1 + t u_0)(1 + t u_0 + t v)} \in b F' \qquad (\forall\, v \in t^{2r}\OF).
\]
Put $v_0 := t^{2r} \in t^{2r}\OF \setminus \{0\}$. Dividing by $M(u_0 + v_0) - M(u_0) \in b F' \setminus \{0\}$ eliminates $b$ and $1 + t u_0$, yielding for every $w := v / v_0 \in \OF \setminus \{0\}$:
\[
  \frac{M(u_0 + v_0 w) - M(u_0)}{M(u_0 + v_0) - M(u_0)} = w\cdot \frac{1 + t u_0 + t v_0}{1 + t u_0 + t v_0 w} \in F' \setminus \{0\}.
\]
Taking the reciprocal in the field $F'$ gives
\[
  g(w) := c_1 w^{-1} + c_2 \in F' \qquad (\forall\, w \in \OF \setminus \{0\}),
\]
where $c_1 := \frac{1 + t u_0}{1 + t u_0 + t v_0} \in \OK^\times$ and $c_2 := \frac{t v_0}{1 + t u_0 + t v_0} \in K^\times$. Note that $g(1) = c_1 + c_2 = 1 \in F'$, so $g(w) - g(1) = c_1(w^{-1} - 1) \in F'$ for all $w \in \OF \setminus \{0\}$. Taking the ratio at $w = t^4$ and $w = t^2$ gives
\[
  \frac{g(t^4) - g(1)}{g(t^2) - g(1)} = \frac{t^{-4} - 1}{t^{-2} - 1} = t^{-2} + 1 \in F' \implies t^2 \in F'.
\]
Next, for every $c \in \FF_q^\times$, evaluating the ratio at $w = c t^2$ and $w = t^2$ gives
\[
  \frac{g(c t^2) - g(1)}{g(t^2) - g(1)} = \frac{c^{-1} t^{-2} - 1}{t^{-2} - 1} \in F'.
\]
Since $t^{-2} \in F'$, it follows that $c^{-1} t^{-2} - 1 \in F'$, hence $c \in F'$ for every $c \in \FF_q^\times$. Because $F'$ is a closed subfield of $K$ containing $\FF_q$ and $t^2$, we have $F = \FF_q((t^2)) \subseteq F'$. Now $g(t^2) - g(1) = c_1(t^{-2} - 1) \in F'$ with $t^{-2} - 1 \in F^\times \subseteq (F')^\times$, so $c_1 \in F'$. Taking its reciprocal and subtracting $1$ gives
\[
  c_1^{-1} - 1 = \frac{t v_0}{1 + t u_0} \in F'.
\]
Since $v_0 = t^{2r} \in F^\times \subseteq (F')^\times$, we obtain $\frac{1 + t u_0}{t} = t^{-1} + u_0 \in F'$. As $u_0 \in \OF \subseteq F \subseteq F'$, subtracting $u_0$ yields $t^{-1} \in F'$, hence $t \in F'$. Because $F'$ is closed and contains $\FF_q$ and $t$, we conclude $F' = \FF_q((t)) = K$, contradicting $F' \subsetneq K$.

Furthermore, when $F' \subseteq F = \FF_q((t^2))$, we prove $|M(\OF) \cap (a + bF)| \le 2$. Write $a = a_0 + t a_1$ and $b = b_0 + t b_1$ with $a_i, b_i \in F$. If $M(u) = a + b\lambda$ with $u \in \OF$ and $\lambda \in F$, clearing the denominator gives $u = (1 + tu)(a + b\lambda)$. Separating the $F$- and $tF$-components in $K = F \oplus tF$ yields
\[
  u = (a_0 + b_0\lambda) + t^2 u (a_1 + b_1\lambda), \qquad 0 = (a_1 + b_1\lambda) + u(a_0 + b_0\lambda).
\]
Substituting $a_1 + b_1\lambda = -u(a_0 + b_0\lambda)$ into the first equation gives $a_0 + b_0\lambda = u/(1 - t^2 u^2)$ and $a_1 + b_1\lambda = -u^2/(1 - t^2 u^2)$ (note $1 - t^2 u^2 \in 1 + t^2\OK \neq 0$). Eliminating $\lambda$ via $b_1(a_0 + b_0\lambda) - b_0(a_1 + b_1\lambda) = b_1 a_0 - b_0 a_1$ produces the quadratic equation over $F$:
\[
  \bigl(b_0 + t^2(b_1 a_0 - b_0 a_1)\bigr) u^2 + b_1 u - (b_1 a_0 - b_0 a_1) = 0.
\]
If all three coefficients vanished, then $b_1 a_0 - b_0 a_1 = 0$, $b_1 = 0$, and $b_0 = 0$, contradicting $b \neq 0$. Thus at most two values of $u \in \OF$ satisfy $M(u) \in a + bF$, giving $|M(\OF) \cap (a + bF')| \le |M(\OF) \cap (a + bF)| \le 2$.

\medskip
\noindent\textbf{(iii) Exact valuation-$7$ escape from $\calQ_{2,f,1}(L)$ in every characteristic $p \ge 2$.}
Take the four units $u_1 := 1$, $u_2 := 1 + t^2$, $u_3 := 1 + t^4$, and $u_4 := (1 + t^2)(1 + t^4) = 1 + t^2 + t^4 + t^6$ in $\OF^\times$. Since $u_1 / u_2 = (1 + t^2)^{-1} = u_3 / u_4$, we have
\[
  \frac{M(u_1)}{M(u_2)} = \frac{1}{1 + t^2}\cdot\frac{1 + t + t^3}{1 + t}, \qquad
  \frac{M(u_3)}{M(u_4)} = \frac{1}{1 + t^2}\cdot\frac{1 + t + t^3 + t^5 + t^7}{1 + t + t^5}.
\]
Subtracting over the common denominator $(1 + t^2)(1 + t)(1 + t + t^5)$, the numerator simplifies identically in $\ZZ[t]$ as
\begin{align*}
  &(1 + t + t^3)(1 + t + t^5) - (1 + t)(1 + t + t^3 + t^5 + t^7) \\
  &\qquad = (1 + t + t^3)(1 + t) + t^5(1 + t + t^3) - (1 + t)(1 + t + t^3) - (1 + t)(t^5 + t^7) \\
  &\qquad = t^5(1 + t + t^3) - t^5(1 + t + t^2 + t^3) = -t^7.
\end{align*}
This establishes \eqref{eq:mobius-val7}. Every factor of the denominator $(1 + t^2)(1 + t)(1 + t + t^5)$ lies in $1 + t\OK \subseteq \OK^\times$, and the leading coefficient $-1$ is nonzero in $\FF_p$ for every prime $p \ge 2$. Hence $v_t\!\bigl(M(u_1)/M(u_2) - M(u_3)/M(u_4)\bigr) = 7$ is odd in every characteristic $p \ge 2$. By \eqref{eq:T-def}--\eqref{eq:Q-def}, any set $B \in \calQ_{2,f,1}(L)$ requires $2 \mid v_t(b_1 b_2^{-1} - b_3 b_4^{-1})$ whenever the valuation is strictly less than $L$; therefore $\rho_m(M(\OF^\times)) \notin \calQ_{2,f,1}(L)$ for all $m \ge L \ge 8$. (More generally, replacing $(t^2, t^4)$ by $(t^{2r}, t^{4r})$ yields exact odd valuation $6r + 1$ inside $1 + t^{2r}\OF$ for every $r \ge 1$.)

\medskip
\noindent\textbf{(iv) Non-monomial subring $\FF_2((t^2 + t^3))$ and Hensel factorization.}
We record this as an explicit self-contained lemma.

\begin{lemma}[Non-Monomial Subring $\FF_2((t^2+t^3))$]\label{lem:nonmonomial-hensel}
In $K = \FF_2((t))$, set $u := t^2 + t^3 \in \OK$, $F_{\mathrm{nm}} := \FF_2((u))$, and $\mathcal{O}_{F_{\mathrm{nm}}} := \FF_2[[u]]$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $[K : F_{\mathrm{nm}}] = 2$, $K / F_{\mathrm{nm}}$ is separable, and the polynomial $P(X) = X^3 + X^2 + u \in \mathcal{O}_{F_{\mathrm{nm}}}[X]$ admits the unique Hensel factorization
  \[
    X^3 + X^2 + u = \bigl(X + \alpha(u)\bigr)\bigl(X^2 + (1 + \alpha(u))X + \alpha(u)(1 + \alpha(u))\bigr),
  \]
  where $\alpha(u) = 1 + u + u^3 + u^5 + u^9 + \dots \in 1 + u\FF_2[[u]]$ is the unique root of $\alpha^3 + \alpha^2 = u$ congruent to $1 \pmod{u}$, and $t$ is a root of the separable irreducible quadratic factor;
  \item for every $m \ge 1$, $|\rho_m(\mathcal{O}_{F_{\mathrm{nm}}})| = 2^{\lceil m/2 \rceil}$ \textup{(}so $\dimH(\mathcal{O}_{F_{\mathrm{nm}}}) = 1/2$\textup{)}, and $\pi_\theta(\mathcal{O}_{F_{\mathrm{nm}}}^2) = \mathcal{O}_{F_{\mathrm{nm}}}$ for every $\theta \in \mathcal{O}_{F_{\mathrm{nm}}}$;
  \item $\mathcal{O}_{F_{\mathrm{nm}}} \cap \FF_2[[t^2]] = \FF_2[[u^2]] = \FF_2[[t^4 + t^6]]$, which has exact covering number $2^{\lceil m/4 \rceil}$ and Hausdorff dimension $1/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $v_t(u) = 2$ and the residue field is $\FF_2$, the proof of Proposition~\ref{prop:subring-class} gives $\OK = \mathcal{O}_{F_{\mathrm{nm}}} \oplus t\mathcal{O}_{F_{\mathrm{nm}}}$, $[K : F_{\mathrm{nm}}] = 2$, and $|\rho_m(\mathcal{O}_{F_{\mathrm{nm}}})| = 2^{\lceil m/2 \rceil}$, while $\pi_\theta(\mathcal{O}_{F_{\mathrm{nm}}}^2) = \mathcal{O}_{F_{\mathrm{nm}}}$ for all $\theta \in \mathcal{O}_{F_{\mathrm{nm}}}$ because $\mathcal{O}_{F_{\mathrm{nm}}}$ is a unital subring. Modulo $u$, $P(X) = X^3 + X^2 + u \equiv X^2(X + 1) \pmod{u}$, a factorization into coprime factors in $\FF_2[X]$. By Hensel's lemma over the complete discrete valuation ring $\mathcal{O}_{F_{\mathrm{nm}}} = \FF_2[[u]]$, $P(X)$ factors uniquely as $(X + \alpha(u))(X^2 + \beta(u)X + \gamma(u))$ with $\alpha \equiv 1 \pmod{u}$ and $\beta, \gamma \equiv 0 \pmod{u}$. Matching coefficients in characteristic $2$ gives $\beta = 1 + \alpha$, $\gamma = \alpha\beta = \alpha(1 + \alpha)$, and $\alpha\gamma = u$, i.e.\ $\alpha^3 + \alpha^2 = u$. Since $t \equiv 0 \pmod{t}$ whereas $\alpha(u) \equiv 1 \pmod{t^2}$, $t \neq \alpha(u)$, so $t$ satisfies $X^2 + (1 + \alpha(u))X + \alpha(u)(1 + \alpha(u)) = 0$. As $1 + \alpha(u) = u + u^3 + u^5 + \dots \neq 0$, this quadratic has nonzero linear term and is therefore separable. Finally, write any $z \in \mathcal{O}_{F_{\mathrm{nm}}}$ as $z = g(u^2) + u h(u^2)$ with $g, h \in \FF_2[[u^2]]$. Since $u^2 = t^4 + t^6 \in \FF_2[[t^2]]$, both $g(u^2)$ and $h(u^2)$ lie in $\FF_2[[t^2]]$, whereas $u = t^2 + t^3 \notin \FF_2[[t^2]]$. Thus $z \in \FF_2[[t^2]] \iff t^3 h(u^2) = 0 \iff h = 0$, proving $\mathcal{O}_{F_{\mathrm{nm}}} \cap \FF_2[[t^2]] = \FF_2[[u^2]]$, which has $v_t(u^2) = 4$, covering number $2^{\lceil m/4\rceil}$, and Hausdorff dimension $1/4$.
\end{proof}

This completes the proof of Theorem~\ref{thm:obstruction-atlas}(a).

\subsection{Proof of Theorem~\ref{thm:obstruction-atlas}(b): Truncated $R_d$-Module Triples and Linear Kneser Ceiling}

Fix an integer $d \ge 2$, let $F_d := \FF_q((t^d))$ with valuation ring $R_d := \FF_q[[t^d]]$, and for $1 \le r \le d$ define the rank-$r$ free $R_d$-submodule
\[
  M_r := \bigoplus_{j=0}^{r-1} t^j R_d = \left\{\sum_{n=0}^\infty c_n t^n \in \OK : c_n = 0 \text{ whenever } (n \bmod d) \ge r\right\} \subseteq \OK.
\]
Modulo $t^m$, the number of indices $n \in \{0, \dots, m-1\}$ with $(n \bmod d) < r$ equals $\frac{r}{d} m + O(d)$, so $|\rho_m(M_r)| = q^{\frac{r}{d} m + O(d)}$. Because $M_r$ is a compact additive subgroup of $\OK$, its normalized Haar measure is Ahlfors $(r/d)$-regular, giving $\dimH(M_r) = \dimB(M_r) = r/d$, and for any $1 \le r_1, r_2 \le d$, $\dimH(M_{r_1} \times M_{r_2}) = (r_1 + r_2)/d$.

Now let $1 \le a \le d - 1$ and $1 \le b \le d - a$ (so $a + b - 1 \le d - 1 < d$), and put $M_1 := M_a$, $S := M_b$, and $M_2 := M_{a + b - 1}$. For every $u \in S = \bigoplus_{i=0}^{b-1} t^i R_d$, every $x \in M_1 = \bigoplus_{j=0}^{a-1} t^j R_d$, and every $w \in M_2 = \bigoplus_{r=0}^{a+b-2} t^r R_d$, the product $ux$ is an $R_d$-linear combination of $\{t^{i+j} : 0 \le i \le b-1,\; 0 \le j \le a-1\} = \{1, t, \dots, t^{a+b-2}\}$, so
\[
  u x + w \in M_{a + b - 1} + M_{a + b - 1} = M_2.
\]
Therefore:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Setting $E := M_1 \times M_2 \subseteq \OK^2$ and $\calL := \{\ell_{u,w} : u \in S,\; w \in M_2\}$, for every $\ell_{u,w} \in \calL$ and every $x \in M_1$ we have $(x, ux + w) \in E$, so $\pi_x(E \cap \ell_{u,w}) = M_1$. Since $x \mapsto (x, ux + w)$ is an isometry for $u \in \OK$, we have $\dimH(E \cap \ell_{u,w}) = \dimH(M_1) = a/d =: s$ for every $\ell_{u,w} \in \calL$. Meanwhile $\dimH(\calL) = \dimH(S \times M_2) = (b + a + b - 1)/d = (a + 2b - 1)/d =: t$, and
  \[
    \dimH(E) = \dimH(M_1 \times M_2) = \frac{2a + b - 1}{d} = \frac{3s + t}{2} - \frac{1}{2d} < \frac{3s + t}{2}.
  \]
  \item As $d$ runs over integers $\ge 2$, $s = a/d$ runs over all rationals in $(0, 1)$, and for fixed $d$ and $a$, as $b$ ranges over $\{1, \dots, d - a\}$, $t = (a + 2b - 1)/d$ runs in steps of $2/d$ from $s + 1/d$ to $2 - s - 1/d$. Thus the pairs $(s, t)$ are dense in the open diamond $\{0 < s < 1,\; s < t < 2 - s\}$.
  \item Specializing to $a = d - 1, b = 1$ ($d \ge 3$) gives $s = 1 - 1/d > 1/2$, $t = (d - 1 + 1)/d = 1$, and $\dimH(E) = (2d - 2)/d = 2s$. Specializing to $a = 1, b = k$ ($1 \le k \le d - 1$) gives $s = 1/d \le 1/2$, $t = 2k/d$, and $\dimH(E) = (k + 1)/d = s + t/2$.
  \item Setting $A := M_{a+b-1}$ ($\alpha = (a+b-1)/d$), $B := M_a$ ($\beta = a/d$), and $C := M_b$ ($\gamma = b/d$), we have $\beta + \gamma = (a + b)/d = \alpha + 1/d > \alpha$, yet $A + cB = A$ for every $c \in C$ (since $0 \in B$ gives $A \subseteq A + cB$ and $cB \subseteq M_{a+b-1} = A$ gives the reverse inclusion). Taking $a = d - 1, b = 1$ (or $a = 1, b = d - 1$) with $d \ge 3$ gives $\max(\beta, \gamma) = 1 - 1/d > 1/2$ with zero $ABC$ expansion.
\end{enumerate}

\medskip
\noindent\textbf{Linear Kneser ceiling via Bachoc--Serra--Z\'emor \cite{BSZ18}.}
Now let $F \subsetneq K$ be any infinite proper closed subfield (equivalently $2 \le d := [K : F] < \infty$ by Proposition~\ref{prop:subring-class}), and let $U, V, W \subseteq K$ be nonzero $F$-vector subspaces with $W \subsetneq K$ and $U \cdot V \subseteq W$. Put $M_1 := U \cap \OK$, $S := V \cap \OK$, and $M_2 := W \cap \OK$. Choosing an $F$-basis of $U$ inside $U \cap \OK$ and using that the topology on $K \cong F^d$ agrees with the product topology on $F^d$ (as shown in Section~\ref{sec:baseline}), $U \cap \OK$ is bi-Lipschitz equivalent to $\OF^{\dim_F(U)}$, hence Ahlfors $(\dim_F(U)/d)$-regular with $\dimH(M_1) = \dim_F(U)/d =: \beta$, and similarly $\dimH(S) = \dim_F(V)/d =: \gamma$ and $\dimH(M_2) = \dim_F(W)/d =: \alpha < 1$.

Let $U \cdot V := \Span_F\{uv : u \in U,\, v \in V\} \subseteq W$ and define its stabilizer
\[
  H := \Stab_K(U \cdot V) := \{x \in K : x(U \cdot V) \subseteq U \cdot V\}.
\]
Since $U \cdot V$ is a nonzero finite-dimensional $F$-subspace of $K$, every $x \in H \setminus \{0\}$ acts injectively and hence bijectively on $U \cdot V$, so $x^{-1} \in H$; thus $H$ is an intermediate subfield $F \subseteq H \subseteq K$. Because $U \cdot V \subseteq W \subsetneq K$, we cannot have $H = K$, so $H \subsetneq K$ and therefore $[K : H] \ge 2$. By the linear Kneser theorem of Bachoc, Serra, and Z\'emor \cite{BSZ18} (which holds for \emph{all} field extensions $K/F$, including purely inseparable extensions such as $\FF_q((t))/\FF_q((t^p))$),
\[
  \dim_F(U \cdot V) \ge \dim_F(U) + \dim_F(V) - \dim_F(H).
\]
Dividing by $d = [K : F]$ and noting that $\dim_F(H) / [K : F] = [H : F] / [K : F] = 1 / [K : H]$ gives
\begin{equation}\label{eq:bsz-norm}
  \alpha = \frac{\dim_F(W)}{d} \ge \frac{\dim_F(U \cdot V)}{d} \ge \beta + \gamma - \frac{1}{[K : H]}.
\end{equation}
On the other hand, $U \cdot V$ is a proper $H$-vector subspace of $K$, so $\dim_H(U \cdot V) \le [K : H] - 1$, whence
\[
  \frac{\dim_F(U \cdot V)}{d} = \frac{\dim_H(U \cdot V)}{[K : H]} \le 1 - \frac{1}{[K : H]}.
\]
Combining this with \eqref{eq:bsz-norm} cancels $1/[K:H]$ identically and yields $\beta + \gamma \le 1$. Finally, for the associated $(s,t)$-Furstenberg set $E = M_1 \times M_2$ and line family $\calL = S \times M_2$, we have $s = \beta$, $t = \gamma + \alpha$, and $\dimH(E) = \beta + \alpha$; hence by \eqref{eq:bsz-norm} and $[K : H] \ge 2$,
\[
  \frac{3s + t}{2} - \dimH(E) = \frac{3\beta + \gamma + \alpha}{2} - (\beta + \alpha) = \frac{\beta + \gamma - \alpha}{2} \le \frac{1}{2[K : H]} \le \frac{1}{4},
\]
establishing \eqref{eq:bsz-ceiling} and completing the proof of Theorem~\ref{thm:obstruction-atlas}. \qed

\section{Single-Scale Characteristic-$p$ Discretized Bourgain Projection}\label{sec:bourgain-rm}

In this section we prove Theorem~\ref{thm:bourgain-rm} by coupling the characteristic-$p$ sub-half $L^2$-flattening engine of \cite{CharpSP26} with a discretized projection-to-cross-ratio reduction over $R_m^2$. To set the stage and introduce the characteristic-$p$ $L^2$-flattening input cleanly, Subsection~\ref{subsec:baby-proj} first proves a one-dimensional ``baby projection'' theorem over $R_m$ (including non-unit valuation shells via an exact fiber--Ruzsa reduction); Subsection~\ref{subsec:bourgain-proof} then gives the full proof of Theorem~\ref{thm:bourgain-rm} with a completely de-circularized parameter hierarchy and full uniformity on compact parameter sets.

Throughout this section, for a probability measure $\nu$ on $R_m$ and a unit $v \in R_m^\times$, we write $v \cdot \nu$ for the pushforward of $\nu$ under multiplication by $v$, and $\nu \boxplus (v \cdot \nu)$ for their additive convolution on $R_m$:
\[
  \bigl(\nu \boxplus (v \cdot \nu)\bigr)(z) := \sum_{\substack{x, y \in R_m \\ x + v y = z}} \nu(x)\,\nu(y) \qquad (z \in R_m).
\]
We recall the main sub-half asymmetric $L^2$-flattening theorem from \cite{CharpSP26} (powered by bounded-torsion Polynomial Freiman--Ruzsa \cite{GGMT24} and avoiding the quotient twisted-tree family \eqref{eq:Q-def}): for every $q = p^f$ and every $\kappa_\nu, \kappa_\sigma, \eta \in (0, 1)$ and $\varepsilon_T > 0$, there exist constants $\delta_0, \varepsilon_{\mathrm{flat}}, \varepsilon_{\mathrm{fl},0} > 0$ and $m_{\mathrm{fl}} \in \NN$, depending only on $(p, f, \kappa_\nu, \kappa_\sigma, \eta, \varepsilon_T)$, such that for all $m \ge m_{\mathrm{fl}}$ and all probability measures $\nu$ on $R_m$ and $\sigma$ on $R_m^\times$ satisfying
\begin{enumerate}[label=\textup{(F\arabic*)}]
  \item $\nu(a + t^k R_m) \le q^{-\kappa_\nu k + \varepsilon_{\mathrm{fl},0} m}$ for all $1 \le k \le m$ and $a \in R_m$, and $\|\nu\|_2^2 \ge q^{-(1 - \eta) m}$;
  \item $\sigma(b + t^k R_m) \le q^{-\kappa_\sigma k + \varepsilon_{\mathrm{fl},0} m}$ for all $1 \le k \le m$ and $b \in R_m$;
  \item $\sigma(B) \le q^{-\varepsilon_T m}$ for every admissible triple $(d, e_0, \gamma)$ with $d f / e_0 \ge 2$ and every $B \in \calQ_{d, e_0, \gamma}(\lceil \delta_0 m \rceil)$,
\end{enumerate}
one has the $L^2$-flattening estimate
\begin{equation}\label{eq:charp-flattening}
  \mathbb{E}_{v \sim \sigma}\,\|\nu \boxplus (v \cdot \nu)\|_2^2 \le q^{-\varepsilon_{\mathrm{flat}} m}\,\|\nu\|_2^2.
\end{equation}
Furthermore, by \cite[Corollary~1.7(a)]{CharpSP26} together with the universal closed non-open subring dimension ceiling $\tau_{\mathrm{ring}}(K) = 1/2$ of Proposition~\ref{prop:subring-class}, condition~\textup{(F3)} holds automatically (with no tree-avoidance hypothesis) whenever $\kappa_\sigma > 1/2$ (and $\varepsilon_{\mathrm{fl},0}$ is small relative to $\kappa_\sigma - 1/2$).

\subsection{Non-Unit Fiber--Ruzsa Baby Projection over $R_m$}\label{subsec:baby-proj}

Unlike the multiplicative flattening estimate \eqref{eq:charp-flattening}, which operates on unit multipliers $v \in R_m^\times$, a discretized direction set $X \subseteq R_m$ may contain elements of positive $t$-adic valuation. Because $R_m = \FF_q[t]/(t^m)$ splits additively without carries into low and high $t$-adic digits, every element $a = \sum_{j=0}^{m-1} a_j t^j \in R_m$ decomposes uniquely at any valuation level $0 \le r < m$ into its truncation $\rho_r(a) = \sum_{j=0}^{r-1} a_j t^j \in R_r$ and its high-digit shift
\[
  \mathrm{hi}_r(a) := \sum_{j=0}^{m - r - 1} a_{j + r}\, t^j \in R_{m - r}.
\]
In particular, multiplication by $t^r$ identifies $R_{m - r}$ bijectively with the ideal $t^r R_m$, and for every $x \in R_m$ with $v_t(x) = r$ there is a unique unit $u = \mathrm{hi}_r(x) \in R_{m - r}^\times$ such that $x = t^r u$ in $R_m$.

\begin{theorem}[Non-Unit Discretized Baby Projection over $R_m$]\label{thm:baby-proj}
Let $q = p^f$, $0 < \kappa_\nu, \kappa_\sigma, \eta < 1$, and $\varepsilon_T > 0$. There exist constants $c_{\mathrm{baby}}, \varepsilon_{\mathrm{baby}} > 0$, $\delta_0 \in (0, 1)$, and $m_0 \in \NN$, depending only on $(p, f, \kappa_\nu, \kappa_\sigma, \eta, \varepsilon_T)$, such that for all $m \ge m_0$ and all $0 < \varepsilon \le \varepsilon_{\mathrm{baby}}$, if nonempty sets $A, X \subseteq R_m$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $|A| \le q^{(1 - \eta) m}$ and $|A \cap (a + t^k R_m)| \le q^{-\kappa_\nu k + \varepsilon m} |A|$ for all $1 \le k \le m$ and $a \in R_m$;
  \item $|X \cap (b + t^k R_m)| \le q^{-\kappa_\sigma k + \varepsilon m} |X|$ for all $1 \le k \le m$ and $b \in R_m$;
  \item for every valuation shell $0 \le r < R := \lceil 3\varepsilon_{\mathrm{baby}} m / \kappa_\sigma \rceil$ whose unit slice $U_r := \{\mathrm{hi}_r(x) : x \in X,\; v_t(x) = r\} \subseteq R_{m - r}^\times$ satisfies $|U_r| \ge q^{-2\varepsilon_{\mathrm{baby}} m} |X|$, the uniform measure on $U_r$ avoids every quotient twisted tree $B \in \calQ_{d, e_0, \gamma}(\lceil \delta_0 (m - r) \rceil)$ \textup{(}$d f / e_0 \ge 2$\textup{)} with mass $|U_r \cap B| \le q^{-\varepsilon_T (m - r)} |U_r|$ \textup{(}a condition that holds automatically whenever $\kappa_\sigma > 1/2$, by \cite[Corollary~1.7(a)]{CharpSP26} and Proposition~\ref{prop:subring-class}\textup{)},
\end{enumerate}
then there exists $Y \subseteq X$ with $|Y| \ge (1 - q^{-\varepsilon m}) |X|$ \textup{(}in fact $|Y| \ge (1 - q^{-\varepsilon_{\mathrm{baby}} m}) |X|$\textup{)} such that
\[
  |A + x A| \ge q^{c_{\mathrm{baby}} m} |A| \qquad \text{for every } x \in Y.
\]
\end{theorem}

The proof of Theorem~\ref{thm:baby-proj} rests on two elementary structural lemmas on $R_m$ (both formalized in Lean~4; see Section~\ref{sec:lean-open}).

\begin{lemma}[All-Intermediate-Scales Projected Frostman]\label{lem:proj-frostman}
Let $0 \le r < m$, set $m' := m - r$, and suppose $A \subseteq R_m$ satisfies $|A \cap (a + t^k R_m)| \le q^{-\kappa_\nu k + \varepsilon m} |A|$ for all $1 \le k \le m$ and $a \in R_m$. Put $A' := \rho_{m'}(A) \subseteq R_{m'}$. Then $|A| \le q^r |A'|$, and for every intermediate scale $1 \le k \le m'$ and every $z \in R_{m'}$,
\[
  |A' \cap (z + t^k R_{m'})| \le q^{-\kappa_\nu k + \varepsilon m + r} |A'|.
\]
Moreover, if $|A| \le q^{(1 - \eta) m}$ and $r \le \frac{\eta}{3} m'$, then $|A'| \le q^{(1 - \eta/2) m'}$.
\end{lemma}

\begin{proof}
Each fiber of $\rho_{m'} : R_m \to R_{m'}$ is a coset of $t^{m'} R_m$ of cardinality $q^r$, so $|A| \le q^r |A'|$. Given $1 \le k \le m'$ and $z \in R_{m'}$, pick any lift $\tilde{z} \in R_m$ with $\rho_{m'}(\tilde{z}) = z$. Since $k \le m'$, an element $a \in A$ satisfies $\rho_{m'}(a) \in z + t^k R_{m'}$ if and only if $a \in \tilde{z} + t^k R_m$. Hence $\rho_{m'}$ maps $A \cap (\tilde{z} + t^k R_m)$ surjectively onto $A' \cap (z + t^k R_{m'})$, giving
\[
  |A' \cap (z + t^k R_{m'})| \le |A \cap (\tilde{z} + t^k R_m)| \le q^{-\kappa_\nu k + \varepsilon m} |A| \le q^{-\kappa_\nu k + \varepsilon m + r} |A'|.
\]
Finally, if $|A| \le q^{(1 - \eta) m}$ and $r \le \frac{\eta}{3} m'$, then $|A'| \le |A| \le q^{(1 - \eta)(m' + r)} \le q^{(1 - \eta) m' + r} \le q^{(1 - \eta/2) m'}$.
\end{proof}

\begin{lemma}[Non-Unit Fiber--Ruzsa Reduction]\label{lem:fiber-ruzsa}
Let $0 \le r < m$, $m' := m - r$, $A \subseteq R_m$ nonempty, $A' := \rho_{m'}(A) \subseteq R_{m'}$, and $K \ge 1$. Suppose $U_{\mathrm{bad}} \subseteq R_{m'}^\times$ is a nonempty set of units such that $|A + (t^r u) A| \le K |A|$ for every $u \in U_{\mathrm{bad}}$. Fix any $u_0 \in U_{\mathrm{bad}}$ and set $V := -u_0^{-1} U_{\mathrm{bad}} \subseteq R_{m'}^\times$. Then
\[
  |A' + v A'| \le K^2 q^{2r} |A'| \qquad \text{for every } v \in V,
\]
and $V / V = U_{\mathrm{bad}} / U_{\mathrm{bad}}$ in $R_{m'}^\times$.
\end{lemma}

\begin{proof}
For each $w \in R_r$, define the high-digit fiber $B_w := \{\mathrm{hi}_r(a) : a \in A,\; \rho_r(a) = w\} \subseteq R_{m'}$. Since $A$ partitions into the disjoint fibers indexed by $w \in R_r$, we have $\sum_{w \in R_r} |B_w| = |A|$, so by the pigeonhole principle we may fix $w \in R_r$ with $|B_w| \ge q^{-r} |A|$, i.e., $|A| \le q^r |B_w|$. Let $\tilde{w} \in R_m$ be the zero-padded lift of $w$ (supported in degrees $< r$). For any $a_1 \in A$ with $\rho_r(a_1) = w$, any $a_2 \in A$, and any $u \in R_{m'}^\times$, the carry-free decomposition in $R_m = \FF_q[t]/(t^m)$ gives
\[
  a_1 + (t^r u) a_2 = \tilde{w} + t^r\bigl(\mathrm{hi}_r(a_1) + u \cdot \rho_{m'}(a_2)\bigr) \quad \text{in } R_m.
\]
Because the map $z \mapsto \tilde{w} + t^r z$ from $R_{m'}$ into $R_m$ is injective, every element of $B_w + u A'$ produces a distinct element of $A + (t^r u) A$, so
\[
  |B_w + u A'| \le |A + (t^r u) A| \le K |A| \qquad \text{for all } u \in U_{\mathrm{bad}}.
\]
Now let $v = -u_0^{-1} u \in V$ with $u \in U_{\mathrm{bad}}$. Multiplying by $u_0 \in R_{m'}^\times$ preserves cardinality, so $|A' + v A'| = |u_0 A' - u A'|$. Applying Ruzsa's triangle inequality in $(R_{m'}, +)$ to the triple $(u_0 A', -B_w, u A')$, together with $|A| \le q^r |B_w|$ and $|A| \le q^r |A'|$ (Lemma~\ref{lem:proj-frostman}), yields
\[
  |A' + v A'| \cdot |B_w| = |u_0 A' - u A'| \cdot |B_w| \le |B_w + u_0 A'| \cdot |B_w + u A'| \le K^2 |A|^2 \le K^2 q^{2r} |B_w| |A'|.
\]
Dividing by $|B_w| > 0$ gives $|A' + v A'| \le K^2 q^{2r} |A'|$. The identity $V / V = (-u_0^{-1} U_{\mathrm{bad}}) / (-u_0^{-1} U_{\mathrm{bad}}) = U_{\mathrm{bad}} / U_{\mathrm{bad}}$ is immediate since $-u_0^{-1} \in R_{m'}^\times$ cancels in ratios.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:baby-proj}]
Apply \eqref{eq:charp-flattening} (\cite[Theorem~1.5]{CharpSP26}) with parameters $(\kappa_\nu, \kappa_\sigma, \eta/2, \varepsilon_T/2)$ to obtain $\delta_0, \varepsilon_{\mathrm{flat}}, \varepsilon_{\mathrm{fl},0} > 0$ and $m_{\mathrm{fl}} \in \NN$ depending only on $(p, f, \kappa_\nu, \kappa_\sigma, \eta, \varepsilon_T)$. Set $c_{\mathrm{baby}} := \varepsilon_{\mathrm{flat}} / 8$ and choose $\varepsilon_{\mathrm{baby}} > 0$ small enough that
\[
  \frac{3\varepsilon_{\mathrm{baby}}}{\kappa_\sigma} \le \min\!\left\{\frac{1}{2},\; \frac{\eta}{6},\; \frac{\varepsilon_{\mathrm{fl},0}}{12},\; \frac{\varepsilon_{\mathrm{flat}}}{24}\right\}
  \qquad\text{and}\qquad
  \varepsilon_{\mathrm{baby}} \le \min\!\left\{\frac{\varepsilon_{\mathrm{fl},0}}{12},\; \frac{\varepsilon_T}{12}\right\}.
\]
Let $0 < \varepsilon \le \varepsilon_{\mathrm{baby}}$, $R := \lceil 3\varepsilon_{\mathrm{baby}} m / \kappa_\sigma \rceil$, and $K := q^{c_{\mathrm{baby}} m}$. For $m \ge m_0$ sufficiently large, $R \le m/2$, so every shell $0 \le r < R$ has $m' := m - r \ge \max(m/2, m_{\mathrm{fl}})$ and $r \le \frac{3\varepsilon_{\mathrm{baby}}}{\kappa_\sigma} m \le \frac{\eta}{3} m'$.

\medskip
\noindent\textbf{Step 1: High-valuation tail cutoff.}
By hypothesis~(ii) at scale $R$ and $\varepsilon \le \varepsilon_{\mathrm{baby}}$,
\[
  |X \cap t^R R_m| \le q^{-\kappa_\sigma R + \varepsilon m} |X| \le q^{-3\varepsilon_{\mathrm{baby}} m + \varepsilon_{\mathrm{baby}} m} |X| = q^{-2\varepsilon_{\mathrm{baby}} m} |X|.
\]

\medskip
\noindent\textbf{Step 2: Shell-by-shell bad-unit bound.}
For each $0 \le r < R$, let $U_{\mathrm{bad}, r} := \{u \in U_r : |A + (t^r u) A| < K |A|\}$. We claim that $|U_{\mathrm{bad}, r}| < q^{-2\varepsilon_{\mathrm{baby}} m} |X|$. Suppose for contradiction that $|U_{\mathrm{bad}, r}| \ge q^{-2\varepsilon_{\mathrm{baby}} m} |X|$ for some $0 \le r < R$. In particular, $|U_r| \ge |U_{\mathrm{bad}, r}| \ge q^{-2\varepsilon_{\mathrm{baby}} m} |X|$, so hypothesis~(iii) applies to $U_r$.

Put $m' := m - r$, $A' := \rho_{m'}(A) \subseteq R_{m'}$, fix $u_0 \in U_{\mathrm{bad}, r}$, and set $V := -u_0^{-1} U_{\mathrm{bad}, r} \subseteq R_{m'}^\times$. Let $\nu := \mathrm{Unif}(A')$ and $\sigma := \mathrm{Unif}(V)$. We check conditions~\textup{(F1)}--\textup{(F3)} on $R_{m'}$ with parameters $(\kappa_\nu, \kappa_\sigma, \eta/2, \varepsilon_T/2)$:
\begin{itemize}
  \item \emph{Condition~\textup{(F1)}:} By Lemma~\ref{lem:proj-frostman}, $|A'| \le q^{(1 - \eta/2) m'}$ (so $\|\nu\|_2^2 = |A'|^{-1} \ge q^{-(1 - \eta/2) m'}$), and for all $1 \le k \le m'$ and $z \in R_{m'}$, $\nu(z + t^k R_{m'}) \le q^{-\kappa_\nu k + \varepsilon m + r} \le q^{-\kappa_\nu k + \varepsilon_{\mathrm{fl},0} m'}$, since $\varepsilon m + r \le (\varepsilon_{\mathrm{baby}} + \frac{3\varepsilon_{\mathrm{baby}}}{\kappa_\sigma}) m \le \frac{1}{3}\varepsilon_{\mathrm{fl},0} m \le \varepsilon_{\mathrm{fl},0} m'$.
  \item \emph{Condition~\textup{(F2)}:} For any $1 \le k \le m'$ and $b \in R_{m'}$, writing $b' := -u_0 b$ and picking a lift $\tilde{b}' \in R_m$, the isometry $u \mapsto -u_0^{-1} u$ maps $U_{\mathrm{bad}, r} \cap (b' + t^k R_{m'})$ bijectively onto $V \cap (b + t^k R_{m'})$, while $u \in b' + t^k R_{m'} \iff t^r u \in t^r \tilde{b}' + t^{r + k} R_m$. By hypothesis~(ii) at scale $r + k$,
  \[
    |V \cap (b + t^k R_{m'})| \le |X \cap (t^r \tilde{b}' + t^{r + k} R_m)| \le q^{-\kappa_\sigma(r + k) + \varepsilon m} |X| \le q^{-\kappa_\sigma k + \varepsilon m + 2\varepsilon_{\mathrm{baby}} m} |V| \le q^{-\kappa_\sigma k + \varepsilon_{\mathrm{fl},0} m'} |V|,
  \]
  since $3\varepsilon_{\mathrm{baby}} m \le 6\varepsilon_{\mathrm{baby}} m' \le \varepsilon_{\mathrm{fl},0} m'$.
  \item \emph{Condition~\textup{(F3)}:} For any admissible $(d, e_0, \gamma)$ and any $B \in \calQ_{d, e_0, \gamma}(\lceil \delta_0 m' \rceil)$, left-multiplication by $-u_0 \in R_{m'}^\times$ preserves quotients, so $-u_0 B \in \calQ_{d, e_0, \gamma}(\lceil \delta_0 m' \rceil)$. By hypothesis~(iii) on $U_r$ and $|U_r| \le |X| \le q^{2\varepsilon_{\mathrm{baby}} m} |V|$,
  \[
    |V \cap B| = |U_{\mathrm{bad}, r} \cap (-u_0 B)| \le |U_r \cap (-u_0 B)| \le q^{-\varepsilon_T m'} |U_r| \le q^{-\varepsilon_T m' + 2\varepsilon_{\mathrm{baby}} m} |V| \le q^{-(\varepsilon_T/2) m'} |V|,
  \]
  since $2\varepsilon_{\mathrm{baby}} m \le 4\varepsilon_{\mathrm{baby}} m' \le \frac{1}{2}\varepsilon_T m'$.
\end{itemize}

\medskip
\noindent\textbf{Step 3: Contradiction via $L^2$-flattening and Lemma~\ref{lem:fiber-ruzsa}.}
Applying \eqref{eq:charp-flattening} to $(\nu, \sigma)$ on $R_{m'}$ gives $\mathbb{E}_{v \in V} \|\nu \boxplus (v \cdot \nu)\|_2^2 \le q^{-\varepsilon_{\mathrm{flat}} m'} |A'|^{-1}$. By Cauchy--Schwarz, for every $v \in V$ we have $1 = \bigl(\sum_{z \in A' + v A'} (\nu \boxplus (v \cdot \nu))(z)\bigr)^2 \le |A' + v A'| \cdot \|\nu \boxplus (v \cdot \nu)\|_2^2$, whence there exists $v \in V$ with $|A' + v A'| \ge q^{\varepsilon_{\mathrm{flat}} m'} |A'|$. On the other hand, Lemma~\ref{lem:fiber-ruzsa} gives
\[
  |A' + v A'| \le K^2 q^{2r} |A'| = q^{2 c_{\mathrm{baby}} m + 2r} |A'| < q^{\varepsilon_{\mathrm{flat}} m'} |A'|,
\]
since $2 c_{\mathrm{baby}} m + 2r \le \frac{1}{4}\varepsilon_{\mathrm{flat}} m + \frac{6\varepsilon_{\mathrm{baby}}}{\kappa_\sigma} m \le \frac{1}{3}\varepsilon_{\mathrm{flat}} m < \frac{1}{2}\varepsilon_{\mathrm{flat}} m \le \varepsilon_{\mathrm{flat}} m'$. This contradiction proves $|U_{\mathrm{bad}, r}| < q^{-2\varepsilon_{\mathrm{baby}} m} |X|$ for every $0 \le r < R$.

Finally, letting $Y := X \setminus \bigl((X \cap t^R R_m) \cup \bigcup_{r=0}^{R-1} t^r U_{\mathrm{bad}, r}\bigr)$, we have
\[
  |X \setminus Y| \le (R + 1)\, q^{-2\varepsilon_{\mathrm{baby}} m} |X| \le (m + 1)\, q^{-2\varepsilon_{\mathrm{baby}} m} |X| \le q^{-\varepsilon_{\mathrm{baby}} m} |X| \le q^{-\varepsilon m} |X|
\]
for all $m \ge m_0$, completing the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:bourgain-rm}: Full Discretized Bourgain Projection over $R_m^2$}\label{subsec:bourgain-proof}

We now prove Theorem~\ref{thm:bourgain-rm} in five self-contained steps. In addition to \eqref{eq:charp-flattening}, we use the standard two-set Balog--Szemer\'edi--Gowers (BSG) theorem and Pl\"unnecke--Ruzsa inequality over finite abelian groups (cf.\ \cite{Bou10,OR26,CharpSP26}): there exists an absolute constant $C_0 \ge 1$ such that whenever $A_1, B_1$ are nonempty finite subsets of an abelian group $G$ and $H \subseteq A_1 \times B_1$ satisfies $|H| \ge K^{-1} |A_1| |B_1|$ and $|A_1 +_H B_1| := |\{a + b : (a, b) \in H\}| \le K |A_1|^{1/2} |B_1|^{1/2}$ ($K \ge 1$), there exist subsets $A' \subseteq A_1$ and $B \subseteq B_1$ with
\begin{equation}\label{eq:bsg}
  |A'| \ge C_0^{-1} K^{-C_0} |A_1|, \qquad |B| \ge C_0^{-1} K^{-C_0} |B_1|, \qquad |H \cap (A' \times B)| \ge C_0^{-1} K^{-C_0} |A_1| |B_1|,
\end{equation}
and $|A' + B| \le C_0 K^{C_0} |A_1|^{1/2} |B_1|^{1/2}$.

\medskip
\noindent\textbf{Step 0: De-circularized parameter hierarchy.}
Let $\mathcal{K} \subset \{(s_0, \sigma, t, \varepsilon_T) \in \RR^4 : 0 < s_0 \le \sigma < 2,\; 0 < t \le 1,\; \varepsilon_T > 0\}$ be compact, and set
\[
  s_{\min} := \inf_{\mathcal{K}} s_0 > 0, \qquad \sigma_{\max} := \sup_{\mathcal{K}} \sigma < 2, \qquad t_{\min} := \inf_{\mathcal{K}} t > 0, \qquad \varepsilon_{T,\min} := \inf_{\mathcal{K}} \varepsilon_T > 0.
\]
Crucially, to avoid the parameter circularity present in Step~7 of \cite{OR26} (where the non-concentration exponent is chosen after the flattening constant), we fix the Frostman and ceiling exponents \emph{before} invoking \eqref{eq:charp-flattening}:
\begin{equation}\label{eq:kappa-eta-def}
  \kappa_\nu := \frac{\min(s_{\min}, t_{\min})}{40} > 0, \qquad \eta_{\mathrm{top}} := \frac{2 - \sigma_{\max}}{4} > 0.
\end{equation}
Invoke \eqref{eq:charp-flattening} (\cite[Theorem~1.5]{CharpSP26}) \emph{once} with the four uniform parameters $(\kappa_\nu, t_{\mathrm{eff}}, \eta_{\mathrm{top}}, \varepsilon_{T,\min}/2)$ (where $t_{\mathrm{eff}} := \min(t_{\min}, 3/4) \in (0, 1)$) to obtain constants $\delta_0, \varepsilon_{\mathrm{flat}}, \varepsilon_{\mathrm{fl},0} > 0$ and $m_{\mathrm{fl}} \in \NN$. Crucially, in \cite[Theorem~1.5]{CharpSP26}, the tree depth ratio $\delta_0 = \eta_{\mathrm{top}} / \bigl(16(4 f \lceil 6/t_{\mathrm{eff}} \rceil + \lceil 3/t_{\mathrm{eff}} \rceil + 2f)\bigr)$ depends \emph{solely} on $(p, f, \sigma_{\max}, t_{\min})$ and is completely independent of $s_{\min}$ and $\varepsilon_{T,\min}$. Now set, in strict non-circular order:
\begin{align}
  \varepsilon_A &:= \min\!\left\{\frac{\varepsilon_{\mathrm{fl},0}}{4},\; \frac{\kappa_\nu}{2}\right\}, \qquad \delta_{\calP} := \frac{\delta_0}{2} \in (0, 1),\label{eq:param-delta}\\
  c_* &:= \min\!\left\{\frac{\delta_{\calP}}{16},\;\; \frac{\eta_{\mathrm{top}}}{4},\;\; \frac{\varepsilon_{T,\min}}{16},\;\; \frac{\varepsilon_{\mathrm{fl},0}}{48(10 C_0 + 1)},\;\; \frac{\varepsilon_{\mathrm{flat}}}{48(10 C_0 + 1)}\right\},\label{eq:param-cstar}\\
  \varepsilon_0 &:= \min\!\left\{\frac{\varepsilon_A}{2},\;\; \frac{t_{\mathrm{eff}} c_*}{4},\;\; \frac{\eta_{\mathrm{top}}}{4},\;\; \frac{\varepsilon_{\mathrm{fl},0}}{16(10 C_0 + 1)},\;\; \frac{\varepsilon_{\mathrm{flat}}}{16(10 C_0 + 1)}\right\}, \qquad c := \frac{\varepsilon_0}{10}.\label{eq:param-c}
\end{align}
Note that $c_* \le \delta_{\calP}/16$ (with $\delta_{\calP}$ independent of $s_{\min}$ and $\varepsilon_{T,\min}$), that $m' := m - 2r_* \ge \frac{3}{4} m$ (and $m - r_* \ge m'$, where $r_* := \lfloor c_* m \rfloor$), and that $L := \lceil \delta_{\calP} m \rceil = \lceil \frac{\delta_0}{2} m \rceil \le \lceil \delta_0 m' \rceil =: L'$ with $L + 2r_* \le m$ for all $m \ge m_0(p, f, \mathcal{K})$. Note also that no upper bound on $|A|$ is required: under the contradiction hypothesis below, the small projections $|\pi_{x_1}(A_{x_1})|, |\pi_{x_2}(A_{x_2})| < q^{(\sigma/2 + c)m}$ automatically force $|A_1| |B_1| < q^{(\sigma + 2c)m}$ and $|A_*| < q^{(\sigma/2 + c)m} \le q^{(1 - \eta_{\mathrm{top}})m'}$. Every constant in \eqref{eq:kappa-eta-def}--\eqref{eq:param-c} depends only on $(p, f, \mathcal{K})$.

\medskip
\noindent\textbf{Step 1: Non-concentration pre-filtering via truncated inclusion--exclusion.}
Fix $(s_0, \sigma, t, \varepsilon_T) \in \mathcal{K}$, $m \ge m_0$, $0 < \varepsilon \le \varepsilon_0$, and sets $A \subseteq R_m^2$, $X \subseteq R_m$ satisfying hypotheses~(i)--(iii) of Theorem~\ref{thm:bourgain-rm}. Put $k_0 := \lfloor (\varepsilon_A / \kappa_\nu) m \rfloor$ and define the concentrated-projection exception set
\[
  X_{\mathrm{conc}} := \Bigl\{x \in X : \exists k \in (k_0, m],\; \exists y \in R_m,\; |A \cap \pi_x^{-1}(y + t^k R_m)| \ge q^{-\kappa_\nu k} |A|\Bigr\}.
\]

\begin{lemma}[Truncated Inclusion--Exclusion Pre-Filtering]\label{lem:pre-filter}
Under the parameter hierarchy \eqref{eq:kappa-eta-def}--\eqref{eq:param-c}, for all sufficiently large $m \ge m_0(p, f, \mathcal{K})$ one has $|X_{\mathrm{conc}}| < \frac{1}{2} q^{-c m} |X|$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $|X_{\mathrm{conc}}| \ge \frac{1}{2} q^{-c m} |X|$. By the pigeonhole principle over the at most $m$ scales $k \in (k_0, m]$, there exist a single scale $k \in (k_0, m]$ and a subset $X_k \subseteq X_{\mathrm{conc}}$ with $|X_k| \ge \frac{1}{2m} q^{-c m} |X|$ such that every $x \in X_k$ admits a ball $I_x = y_x + t^k R_m$ for which $E_x := A \cap \pi_x^{-1}(I_x)$ satisfies $|E_x| \ge q^{-\kappa_\nu k} |A|$.

Let $\ell := \lfloor k/2 \rfloor \ge 1$. By hypothesis~(ii) at scale $\ell$, each $t^\ell$-ball $a + t^\ell R_m$ contains at most $q^{-t \ell + \varepsilon m} |X|$ elements of $X$. Selecting one representative of $X_k$ from each $t^\ell$-ball that meets $X_k$ yields a subset $S \subseteq X_k$ with $v_t(x - x') \le \ell - 1$ for all distinct $x, x' \in S$, of cardinality
\[
  |S| \ge \frac{|X_k|}{q^{-t \ell + \varepsilon m} |X|} \ge \frac{1}{2m}\, q^{t \ell - (c + \varepsilon) m}.
\]
Set $M := \lceil 2 q^{\kappa_\nu k} \rceil$. Since $t \ge t_{\min}$, $\ell \ge k/2 - 1$, $k > k_0 \ge (\varepsilon_A / \kappa_\nu) m - 1$, and $\kappa_\nu \le t_{\min}/40$, we have
\[
  t \ell - \kappa_\nu k \ge \frac{19}{40} t_{\min} k - t_{\min} \ge 19 \varepsilon_A m - 2 t_{\min}.
\]
Because $c + \varepsilon \le \frac{11}{10} \varepsilon_0 < \varepsilon_A$, we obtain $|S| \ge \frac{1}{2m} q^{18\varepsilon_A m - 2 t_{\min}} q^{\kappa_\nu k} \ge M$ for $m \ge m_0$.

Truncate $S$ to $M$ distinct directions $x_1, \dots, x_M \in S$, and write $E_i := E_{x_i}$. For any $1 \le i < j \le M$ and any two points $(u_1, v_1), (u_2, v_2) \in E_i \cap E_j$, we have $(u_1 - u_2) + x_i(v_1 - v_2) \equiv 0 \pmod{t^k}$ and $(u_1 - u_2) + x_j(v_1 - v_2) \equiv 0 \pmod{t^k}$. Subtracting gives $(x_i - x_j)(v_1 - v_2) \equiv 0 \pmod{t^k}$, and since $v_t(x_i - x_j) \le \ell - 1$, it follows that $v_t(v_1 - v_2) \ge k - \ell + 1 \ge \ell$ and hence $v_t(u_1 - u_2) \ge \min(k, v_t(v_1 - v_2)) \ge \ell$. Thus $E_i \cap E_j$ lies in a single $t^\ell$-ball of $R_m^2$, so hypothesis~(i) at scale $\ell$ gives $|E_i \cap E_j| \le q^{-s_0 \ell + \varepsilon m} |A|$.

By Bonferroni's inequality,
\[
  |A| \ge \Bigl|\bigcup_{i=1}^M E_i\Bigr| \ge \sum_{i=1}^M |E_i| - \binom{M}{2} q^{-s_0 \ell + \varepsilon m} |A| \ge \Bigl(M q^{-\kappa_\nu k} - \frac{M^2}{2} q^{-s_0 \ell + \varepsilon m}\Bigr) |A|.
\]
Here $M q^{-\kappa_\nu k} \ge 2$ and $M \le 3 q^{\kappa_\nu k}$, while $s_0 \ge s_{\min}$ and $\kappa_\nu \le s_{\min}/40$ give
\[
  s_0 \ell - 2\kappa_\nu k - \varepsilon m \ge \frac{9}{20} s_{\min} k - s_{\min} - \varepsilon m \ge 18\varepsilon_A m - 2 s_{\min} - \varepsilon m \ge 17\varepsilon_A m - 2 s_{\min}.
\]
Hence $\frac{M^2}{2} q^{-s_0 \ell + \varepsilon m} \le \frac{9}{2} q^{-17\varepsilon_A m + 2 s_{\min}} < \frac{1}{2}$ for $m \ge m_0$, yielding $|A| \ge \frac{3}{2} |A|$, a contradiction.
\end{proof}

\medskip
\noindent\textbf{Step 2: Four-tuple shell-popular separation and fixed-shell M\"obius coordinate change.}
Let
\[
  X_{\mathrm{bad}} := \Bigl\{\theta \in X : \exists A_\theta \subseteq A \text{ with } |A_\theta| \ge q^{-c m} |A| \text{ and } |\pi_\theta(A_\theta)| < q^{(\sigma/2 + c) m}\Bigr\},
\]
and suppose for contradiction that $|X_{\mathrm{bad}}| > q^{-c m} |X|$. By Lemma~\ref{lem:pre-filter}, the filtered set $X'_{\mathrm{bad}} := X_{\mathrm{bad}} \setminus X_{\mathrm{conc}}$ satisfies $|X'_{\mathrm{bad}}| \ge \frac{1}{2} q^{-c m} |X|$. For each $\theta \in X'_{\mathrm{bad}}$, fix a witnessing subset $A_\theta \subseteq A$ with $|A_\theta| \ge q^{-c m} |A|$ and $|\pi_\theta(A_\theta)| < q^{(\sigma/2 + c) m}$.

For each $z \in A$, put $N(z) := \{\theta \in X'_{\mathrm{bad}} : z \in A_\theta\}$ and $d(z) := |N(z)|$, so $\sum_{z \in A} d(z) \ge q^{-c m} |A| |X'_{\mathrm{bad}}|$. Setting $A_{\mathrm{pop}} := \{z \in A : d(z) \ge \frac{1}{2} q^{-c m} |X'_{\mathrm{bad}}|\}$, the complement contributes strictly less than half the sum, so $\sum_{z \in A_{\mathrm{pop}}} d(z) \ge \frac{1}{2} q^{-c m} |A| |X'_{\mathrm{bad}}|$. By hypothesis~(ii) at scale $r_* + 1$, any $t^{r_* + 1}$-ball in $R_m$ meets $X$ in at most $\Delta_{\mathrm{ball}} := q^{-t_{\min}(r_* + 1) + \varepsilon m} |X|$ points. Since $2c + \varepsilon \le \frac{6}{5}\varepsilon_0 < \frac{1}{2} t_{\min} c_*$, for $m \ge m_0$ we have $\Delta_{\mathrm{ball}} \le \frac{1}{40} q^{-2 c m} |X| \le \frac{1}{10} d(z)$ for every $z \in A_{\mathrm{pop}}$.

Consequently, for every $z \in A_{\mathrm{pop}}$ there are at least $\frac{9}{10} d(z)^2$ ordered pairs $(x_1, x_2) \in N(z)^2$ with $v_t(x_1 - x_2) \le r_*$, and for each such pair at least $\frac{8}{10} d(z)$ elements of $N(z)$ lie in $U_{r_*}(x_1, x_2) = \bigsqcup_{0 \le a, b \le r_*} U_{r_*}^{(a,b)}(x_1, x_2)$. Writing $N_{x_1, x_2}^{(a,b)}(z) := N(z) \cap U_{r_*}^{(a,b)}(x_1, x_2)$, Cauchy--Schwarz over the $(r_* + 1)^2$ shells gives $\sum_{0 \le a, b \le r_*} |N_{x_1, x_2}^{(a,b)}(z)|^2 \ge (r_* + 1)^{-2} (\frac{8}{10} d(z))^2$. Summing over $z \in A_{\mathrm{pop}}$ and applying Jensen's inequality to $u \mapsto u^4$ yields
\begin{align*}
  \sum_{\substack{x_1, x_2 \in X'_{\mathrm{bad}} \\ v_t(x_1 - x_2) \le r_*}} \sum_{0 \le a, b \le r_*} \sum_{z \in A_{x_1} \cap A_{x_2}} |N_{x_1, x_2}^{(a,b)}(z)|^2
  &\ge \frac{1}{2(r_* + 1)^2} \sum_{z \in A_{\mathrm{pop}}} d(z)^4 \\
  &\ge \frac{1}{2(r_* + 1)^2 |A|^3} \Bigl(\sum_{z \in A_{\mathrm{pop}}} d(z)\Bigr)^4 \ge \frac{1}{32(r_* + 1)^2} q^{-4 c m} |A| |X'_{\mathrm{bad}}|^4.
\end{align*}
By the pigeonhole principle over the at most $|X'_{\mathrm{bad}}|^2 (r_* + 1)^2$ choices of $(x_1, x_2, v_a, v_b)$, we fix $x_1, x_2 \in X'_{\mathrm{bad}}$ with $v_0 := v_t(x_2 - x_1) \le r_*$ and a shell $(v_a, v_b) \in \{0, \dots, r_*\}^2$ such that, writing $S_{\mathrm{sh}} := X'_{\mathrm{bad}} \cap U_{r_*}^{(v_a, v_b)}(x_1, x_2)$ and $d_{\mathrm{sh}}(z) := |\{\theta \in S_{\mathrm{sh}} : z \in A_\theta\}|$,
\[
  \sum_{z \in A_{x_1} \cap A_{x_2}} d_{\mathrm{sh}}(z)^2 \ge \frac{1}{32(r_* + 1)^4} q^{-4 c m} |A| |X'_{\mathrm{bad}}|^2.
\]
Swapping $x_1$ and $x_2$ if $v_a < v_b$ (which preserves $v_0$, $A_{x_1} \cap A_{x_2}$, and the family $\calP_{d, e_0, \gamma}(L; r_*; x_1, x_2)$ because $\widehat{\Phi}_{x_2, x_1} = \widehat{\Phi}_{x_1, x_2}^{-1}$ and $(B^{-1})/(B^{-1}) = B/B$), we may assume $0 \le v_b \le v_a \le r_*$. Set $\Delta v := v_a - v_b \in [0, r_*]$.

Define the shell-popular subset
\[
  A_{\mathrm{sh}} := \Bigl\{z \in A_{x_1} \cap A_{x_2} : d_{\mathrm{sh}}(z) \ge \frac{1}{8(r_* + 1)^2} q^{-2 c m} |X'_{\mathrm{bad}}|\Bigr\}.
\]
The points outside $A_{\mathrm{sh}}$ contribute strictly less than half the lower bound on $\sum d_{\mathrm{sh}}(z)^2$, so $\sum_{z \in A_{\mathrm{sh}}} d_{\mathrm{sh}}(z)^2 \ge \frac{1}{64(r_* + 1)^4} q^{-4 c m} |A| |X'_{\mathrm{bad}}|^2$. Since $d_{\mathrm{sh}}(z) \le |X'_{\mathrm{bad}}|$, we get
\[
  \sum_{\theta \in S_{\mathrm{sh}}} |A_{\mathrm{sh}} \cap A_\theta| = \sum_{z \in A_{\mathrm{sh}}} d_{\mathrm{sh}}(z) \ge \frac{1}{64(r_* + 1)^4} q^{-4 c m} |A| |X'_{\mathrm{bad}}|,
\]
so by the pigeonhole principle we may fix a base direction $x_3 \in S_{\mathrm{sh}}$ such that $A_{123} := A_{\mathrm{sh}} \cap A_{x_3} \subseteq A_{x_1} \cap A_{x_2} \cap A_{x_3}$ satisfies
\begin{equation}\label{eq:A123-size}
  |A_{123}| \ge \frac{1}{64(r_* + 1)^4} q^{-4 c m} |A| \ge q^{-5 c m} |A| \qquad (m \ge m_0).
\end{equation}

We now pass to the linear coordinate system $T(u, v) := (\pi_{x_1}(u, v),\, \pi_{x_2}(u, v)) = (u + x_1 v,\, u + x_2 v) \in R_m^2$ and reduce modulo $t^{m'}$ ($m' := m - 2r_*$). For every $\theta \in U_{r_*}^{(v_a, v_b)}(x_1, x_2)$ and every $(u, v) \in R_m^2$ with $(a, b) := T(u, v)$, one has the exact algebraic identity in $R_m$:
\begin{equation}\label{eq:mobius-exact-Rm}
  (x_2 - \theta) a + (\theta - x_1) b = (x_2 - x_1)\,\pi_\theta(u, v).
\end{equation}
Writing $\theta - x_1 = t^{v_a} u_1(\theta)$, $\theta - x_2 = t^{v_b} u_2(\theta)$, and $x_2 - x_1 = t^{v_0} u_0$ with $u_1(\theta), u_2(\theta), u_0 \in R_{m - r_*}^\times$, the ultrametric triangle inequality on $x_2 - x_1 = (x_2 - \theta) + (\theta - x_1)$ gives $v_0 \ge \min(v_b, v_a) = v_b$. Dividing \eqref{eq:mobius-exact-Rm} by $-t^{v_b} u_2(\theta)$ and reducing modulo $t^{m'}$ ($m' = m - 2r_* \le m - v_b$), and writing $\phi(\theta) := \rho_{m'}(\widehat{\Phi}_{x_1, x_2}(\theta)) = \rho_{m'}(u_1(\theta) u_2(\theta)^{-1}) \in R_{m'}^\times$, we obtain
\begin{equation}\label{eq:mobius-Rmprime}
  \rho_{m'}(a) - t^{\Delta v}\,\phi(\theta)\,\rho_{m'}(b) = -t^{v_0 - v_b}\, u_0 u_2(\theta)^{-1}\,\rho_{m'}\bigl(\pi_\theta(u, v)\bigr) \quad \text{in } R_{m'}.
\end{equation}
Define the map $\Psi : R_m^2 \to R_{m'}^2$ by
\[
  \Psi(u, v) := \Bigl(\rho_{m'}(\pi_{x_1}(u, v)),\;\; -t^{\Delta v}\,\phi(x_3)\,\rho_{m'}(\pi_{x_2}(u, v))\Bigr),
\]
and for every $\theta \in S_{\mathrm{sh}}$ define the pure unit cross-ratio multiplier
\[
  v(\theta) := \phi(\theta)\,\phi(x_3)^{-1} \in R_{m'}^\times.
\]
Then by \eqref{eq:mobius-Rmprime}, every $(h_1, h_2) = \Psi(u, v)$ and every $\theta \in S_{\mathrm{sh}}$ satisfy
\begin{equation}\label{eq:h1-vh2}
  h_1 + v(\theta)\, h_2 = -t^{v_0 - v_b}\, u_0 u_2(\theta)^{-1}\,\rho_{m'}\bigl(\pi_\theta(u, v)\bigr) \quad \text{in } R_{m'},
\end{equation}
and at $\theta = x_3$ this specializes to $v(x_3) = 1$, i.e., $h_1 + h_2 = -t^{v_0 - v_b} u_0 u_2(x_3)^{-1} \rho_{m'}(\pi_{x_3}(u, v))$. Moreover, $\Psi$ is at most $q^{6r_*}$-to-$1$: given $(h_1, h_2) \in R_{m'}^2$, the relation $-t^{\Delta v} \phi(x_3) \rho_{m'}(b) = h_2$ leaves at most $q^{\Delta v}$ choices for $\rho_{m'}(b) \in R_{m'}$; lifting $(\rho_{m'}(a), \rho_{m'}(b))$ to $(a, b) \in R_m^2$ introduces $q^{4r_*}$ choices; and solving $T(u, v) = (a, b)$ (so $(x_2 - x_1) v = b - a$) leaves at most $q^{v_0}$ choices, for a total multiplicity at most $q^{\Delta v + 4r_* + v_0} \le q^{6r_*}$.

\medskip
\noindent\textbf{Step 3: Bipartite BSG, heavy-fiber pruning, and automatic Frostman non-concentration.}
Set $H := \Psi(A_{123}) \subseteq A_1 \times B_1$, where $A_1 := \{\rho_{m'}(\pi_{x_1}(z)) : z \in A_{123}\}$ and $B_1 := \{-t^{\Delta v}\phi(x_3)\rho_{m'}(\pi_{x_2}(z)) : z \in A_{123}\}$. Because $A_{123} \subseteq A_{x_1} \cap A_{x_2} \cap A_{x_3}$, we have $|A_1| < q^{(\sigma/2 + c) m}$, $|B_1| < q^{(\sigma/2 + c) m}$, and (by \eqref{eq:h1-vh2} at $\theta = x_3$) $|A_1 +_H B_1| \le |\pi_{x_3}(A_{x_3})| < q^{(\sigma/2 + c) m}$, while \eqref{eq:A123-size} and hypothesis~(i) give
\[
  |H| \ge q^{-6r_*} |A_{123}| \ge q^{-5 c m - 6 r_*} |A| \ge q^{(\sigma - 5c - \varepsilon - 6c_*) m}.
\]
Setting $K := q^{(7c + \varepsilon + 6c_*) m}$, we have $|H| \ge K^{-1} |A_1| |B_1|$ (since $|A_1| |B_1| \le q^{(\sigma + 2c) m}$) and $|A_1 +_H B_1| \le K |A_1|^{1/2} |B_1|^{1/2}$ (since $|A_1| |B_1| \ge |H|$). Applying two-set BSG \eqref{eq:bsg} produces $A' \subseteq A_1$ and $B \subseteq B_1$ such that $H_1 := H \cap (A' \times B)$ satisfies $|A'| \ge C_0^{-1} K^{-C_0} |A_1|$, $|B| \ge C_0^{-1} K^{-C_0} |B_1|$, $|H_1| \ge C_0^{-1} K^{-C_0} |A_1| |B_1|$, and $|A' + B| \le C_0 K^{C_0} |A_1|^{1/2} |B_1|^{1/2}$.

Now prune $A'$ to its heavy-degree subset
\[
  A_* := \Bigl\{a \in A' : \deg_{H_1}(a) \ge \frac{|H_1|}{2 |A'|}\Bigr\}, \qquad H_0 := H_1 \cap (A_* \times B).
\]
Edges incident to $A' \setminus A_*$ number strictly fewer than $\frac{1}{2}|H_1|$, so $|H_0| \ge \frac{1}{2}|H_1| \ge (2 C_0)^{-1} K^{-C_0} |A_1| |B_1|$ and hence $|A_*| \ge |H_0| / |B| \ge (2 C_0)^{-1} K^{-C_0} |A_1|$. By \eqref{eq:kappa-eta-def}, \eqref{eq:param-cstar}, and \eqref{eq:param-c}, we have $\sigma/2 + c \le 1 - 2\eta_{\mathrm{top}} + c \le (1 - \eta_{\mathrm{top}})(1 - 2c_*)$, so
\begin{equation}\label{eq:Astar-upper}
  |A_*| \le |A_1| \le q^{(\sigma/2 + c) m} \le q^{(1 - \eta_{\mathrm{top}}) m'}.
\end{equation}
We verify that $\nu := \mathrm{Unif}(A_*)$ automatically satisfies the $(\kappa_\nu, q^{\varepsilon_{\mathrm{fl},0} m'})$-Frostman bound~\textup{(F1)} in $R_{m'}$. For $1 \le k \le k_0$, $\kappa_\nu k \le \varepsilon_A m \le \frac{1}{4}\varepsilon_{\mathrm{fl},0} m \le \varepsilon_{\mathrm{fl},0} m'$, so trivially $|A_* \cap (y + t^k R_{m'})| \le |A_*| \le q^{-\kappa_\nu k + \varepsilon_{\mathrm{fl},0} m'} |A_*|$. For $k_0 < k \le m'$ and any $y \in R_{m'}$ with lift $\tilde{y} \in R_m$, note that for each $a \in A_*$, the fiber $F_{x_1}(a) := \{z \in A : \rho_{m'}(\pi_{x_1}(z)) = a\}$ contains at least one distinct point of $A_{123}$ for each $b' \in B$ with $(a, b') \in H_1$ (as $\Psi$ is a function), so $|F_{x_1}(a)| \ge \deg_{H_1}(a) \ge \frac{|H_1|}{2 |A'|}$. Summing over $a \in A_* \cap (y + t^k R_{m'})$ and using that $x_1 \notin X_{\mathrm{conc}}$ gives
\[
  |A_* \cap (y + t^k R_{m'})| \cdot \frac{|H_1|}{2 |A'|} \le \sum_{a \in A_* \cap (y + t^k R_{m'})} |F_{x_1}(a)| \le |A \cap \pi_{x_1}^{-1}(\tilde{y} + t^k R_m)| < q^{-\kappa_\nu k} |A|.
\]
Using $|A'| \le |A_1|$, $|A_*| \ge \frac{|H_1|}{2 |B_1|}$, $|A_1| |B_1| / |H_1| \le C_0 K^{C_0}$, and $|H_1| \ge C_0^{-1} K^{-C_0} |H| \ge C_0^{-1} K^{-(C_0 + 1)} |A|$, we deduce
\[
  \frac{|A_* \cap (y + t^k R_{m'})|}{|A_*|} < \frac{4 |A_1| |B_1|}{|H_1|^2} |A| \cdot q^{-\kappa_\nu k} \le 4 C_0^2 K^{2 C_0 + 1} q^{-\kappa_\nu k} \le q^{-\kappa_\nu k + \varepsilon_{\mathrm{fl},0} m'},
\]
since $(2 C_0 + 1)(7c + \varepsilon + 6c_*) < \frac{1}{4}\varepsilon_{\mathrm{fl},0}$ by \eqref{eq:param-cstar}--\eqref{eq:param-c}.

\medskip
\noindent\textbf{Step 4: $L^2$-flattening versus exact injective sumset upper bound.}
Fix a section $\widetilde{A}_0 \subseteq A_{123}$ of $\Psi$ over $H_0$, so $\Psi|_{\widetilde{A}_0} : \widetilde{A}_0 \xrightarrow{\sim} H_0$ is a bijection and $|\widetilde{A}_0| = |H_0|$. Because $\widetilde{A}_0 \subseteq A_{123} \subseteq A_{\mathrm{sh}}$, every $z \in \widetilde{A}_0$ satisfies $d_{\mathrm{sh}}(z) \ge \frac{1}{8(r_* + 1)^2} q^{-2 c m} |X'_{\mathrm{bad}}|$, whence
\[
  \sum_{\theta \in S_{\mathrm{sh}}} |\widetilde{A}_0 \cap A_\theta| = \sum_{z \in \widetilde{A}_0} d_{\mathrm{sh}}(z) \ge \frac{1}{8(r_* + 1)^2} q^{-2 c m} |H_0| |X'_{\mathrm{bad}}|.
\]
Define
\[
  X_3 := \Bigl\{\theta \in S_{\mathrm{sh}} : |\widetilde{A}_0 \cap A_\theta| \ge \frac{1}{16(r_* + 1)^2} q^{-2 c m} |H_0|\Bigr\}.
\]
The contribution of $S_{\mathrm{sh}} \setminus X_3$ is strictly less than half the sum, so $|X_3| \ge \frac{1}{16(r_* + 1)^2} q^{-2 c m} |X'_{\mathrm{bad}}| \ge \frac{1}{32(r_* + 1)^2} q^{-3 c m} |X| \ge q^{-4 c m} |X|$ (for $m \ge m_0$).

Set $V := \{v(\theta) : \theta \in X_3\} \subseteq R_{m'}^\times$ and $\sigma := \mathrm{Unif}(V)$. We check conditions~\textup{(F2)}--\textup{(F3)} on $R_{m'}$ with parameters $(t_{\mathrm{eff}}, \varepsilon_{T,\min}/2)$:
\begin{itemize}
  \item \emph{Bi-Lipschitz shift and~\textup{(F2)}:} For any $\theta, \theta' \in X_3 \subseteq U_{r_*}^{(v_a, v_b)}(x_1, x_2)$, the identity $(\theta - x_1)(\theta' - x_2) - (\theta' - x_1)(\theta - x_2) = (x_1 - x_2)(\theta - \theta')$ in $R_m$ gives $t^{v_a + v_b}(u_1(\theta) u_2(\theta') - u_1(\theta') u_2(\theta)) = (x_1 - x_2)(\theta - \theta')$. Since $v_a + v_b \le 2r_* = m - m'$ and $u_2(\theta), u_2(\theta'), \phi(x_3) \in R_{m'}^\times$, passing to $R_{m'}$ yields
  \[
    v_t\bigl(v(\theta) - v(\theta')\bigr) = v_t\bigl(\phi(\theta) - \phi(\theta')\bigr) = \min\bigl(m',\; v_t(\theta - \theta') - s_{\mathrm{sh}}\bigr), \qquad s_{\mathrm{sh}} := v_a + v_b - v_0 \in [-r_*, r_*].
  \]
  In particular, $v(\theta) = v(\theta') \implies v_t(\theta - \theta') \ge m' - r_* = m - 3r_*$, so each fiber of $v : X_3 \to V$ has size at most $q^{3r_*}$, giving $|V| \ge q^{-3r_*} |X_3| \ge q^{-4 c m - 3r_*} |X|$. Moreover, for every $1 \le k \le m'$ and $b \in R_{m'}$, if $k \le r_*$ then trivially $|V \cap (b + t^k R_{m'})| \le |V| \le q^{-t_{\mathrm{eff}} k + r_*} |V|$, whereas if $k > r_*$ and $v(\theta_0) \in b + t^k R_{m'}$ then every $\theta \in X_3$ with $v(\theta) \in b + t^k R_{m'}$ lies in $X \cap (\theta_0 + t^{k - r_*} R_m)$, so hypothesis~(ii) and $t_{\mathrm{eff}} \le t_{\min} \le t$ yield
  \[
    |V \cap (b + t^k R_{m'})| \le q^{-t(k - r_*) + \varepsilon m} |X| \le q^{-t_{\mathrm{eff}} k + 4r_* + 4 c m + \varepsilon m} |V| \le q^{-t_{\mathrm{eff}} k + \varepsilon_{\mathrm{fl},0} m'} |V|.
  \]
  \item \emph{Projective tree avoidance and~\textup{(F3)}:} Let $(d, e_0, \gamma)$ be admissible and let $Q \in \calQ_{d, e_0, \gamma}(L')$ ($L' = \lceil \delta_0 m' \rceil$). Because $L = \lceil \delta_{\calP} m \rceil \le L'$, \eqref{eq:T-def}--\eqref{eq:Q-def} give $\calQ_{d, e_0, \gamma}(L') \subseteq \calQ_{d, e_0, \gamma}(L)$, so $Q \in \calQ_{d, e_0, \gamma}(L)$. Put $B_Q := \{\theta \in U_{r_*}^{(v_a, v_b)}(x_1, x_2) : v(\theta) \in Q\}$. Then $\rho_{m'}(\widehat{\Phi}_{x_1, x_2}(B_Q)) \subseteq \phi(x_3) Q$, whose quotient set is contained in $Q / Q \in \calT_{d, e_0, \gamma}(L)$; hence $B_Q \in \calP_{d, e_0, \gamma}(L; r_*; x_1, x_2)$ by \eqref{eq:P-def}. Applying hypothesis~(iii) directly to $X$ and using $|V| \ge q^{-3r_*}|X_3| \ge q^{-4cm - 3r_*}|X|$, we obtain
  \[
    |V \cap Q| \le |X_3 \cap B_Q| \le |X \cap B_Q| \le q^{-\varepsilon_T m} |X| \le q^{-\varepsilon_T m + 4cm + 3r_*} |V| \le q^{-(\varepsilon_{T,\min}/2) m'} |V|,
  \]
  since $4c + 3c_* \le \frac{2}{5}\varepsilon_0 + 3c_* < 4 c_* \le \frac{1}{4}\varepsilon_{T,\min}$ by \eqref{eq:param-cstar}--\eqref{eq:param-c} and $m' \le m$.
\end{itemize}

Applying \eqref{eq:charp-flattening} to $(\nu, \sigma)$ on $R_{m'}$ and using Cauchy--Schwarz as in Theorem~\ref{thm:baby-proj}, there exists $\theta \in X_3$ such that
\begin{equation}\label{eq:flat-lower}
  |A_* + v(\theta) A_*| \ge q^{\varepsilon_{\mathrm{flat}} m'} |A_*|.
\end{equation}

On the other hand, let $H_\theta := \Psi(\widetilde{A}_0 \cap A_\theta) \subseteq H_0 \subseteq A_* \times B$. Since $\Psi|_{\widetilde{A}_0}$ is bijective,
\[
  |H_\theta| = |\widetilde{A}_0 \cap A_\theta| \ge \frac{1}{16(r_* + 1)^2} q^{-2 c m} |H_0| \ge \frac{1}{32 C_0 (r_* + 1)^2} q^{-2 c m} K^{-C_0} |A_1| |B_1|,
\]
and by \eqref{eq:h1-vh2}, $A_* +_{H_\theta} v(\theta) B := \{h_1 + v(\theta) h_2 : (h_1, h_2) \in H_\theta\}$ satisfies
\[
  |A_* +_{H_\theta} v(\theta) B| \le |\pi_\theta(A_\theta)| < q^{(\sigma/2 + c) m} \le K |A_1|^{1/2} |B_1|^{1/2}.
\]
For every $w \in A_* + v(\theta) A_*$, fix one representation $w = a_1(w) + v(\theta) a_2(w)$ with $a_1(w), a_2(w) \in A_*$, and define
\[
  \Phi_\theta : (A_* + v(\theta) A_*) \times H_\theta \longrightarrow (A_* - A_*) \times (B - A_*) \times (A_* +_{H_\theta} v(\theta) B)
\]
by $\Phi_\theta(w, (h_1, h_2)) := (h_1 - a_1(w),\, h_2 - a_2(w),\, h_1 + v(\theta) h_2)$. The map $\Phi_\theta$ is \emph{injective}: from $(s, r, u) = \Phi_\theta(w, (h_1, h_2))$ we uniquely recover
\[
  u - \bigl(s + v(\theta) r\bigr) = \bigl(h_1 + v(\theta) h_2\bigr) - \bigl((h_1 - a_1(w)) + v(\theta)(h_2 - a_2(w))\bigr) = a_1(w) + v(\theta) a_2(w) = w,
\]
which determines $(a_1(w), a_2(w))$ and hence $h_1 = s + a_1(w)$ and $h_2 = r + a_2(w)$. Therefore
\begin{equation}\label{eq:inj-upper}
  |A_* + v(\theta) A_*| \cdot |H_\theta| \le |A_* - A_*| \cdot |B - A_*| \cdot |A_* +_{H_\theta} v(\theta) B|.
\end{equation}
By Ruzsa's triangle inequality on $(A_*, -B, A_*)$ we have $|A_* - A_*| \le |A_* + B|^2 / |B|$; by the Pl\"unnecke--Ruzsa inequality we have $|A_* + A_*| \le |A_* + B|^2 / |B|$; and by Ruzsa's triangle inequality on $(B, -A_*, A_*)$ we obtain $|B - A_*| \cdot |A_*| \le |A_* + B| \cdot |A_* + A_*| \le |A_* + B|^3 / |B|$. Multiplying gives
\[
  |A_* - A_*| \cdot |B - A_*| \le \frac{|A_* + B|^5}{|A_*| |B|^2}.
\]
Substituting this into \eqref{eq:inj-upper} and using $|A_* + B| \le |A' + B| \le C_0 K^{C_0} |A_1|^{1/2} |B_1|^{1/2}$ together with our lower bounds on $|A_*|$, $|B|$, and $|H_\theta|$, the factors $|A_1|^3 |B_1|^3$ cancel identically:
\begin{align*}
  \frac{|A_* + v(\theta) A_*|}{|A_*|}
  &\le \frac{|A_* + B|^5 \cdot |A_* +_{H_\theta} v(\theta) B|}{|A_*|^2 |B|^2 |H_\theta|} \\
  &\le 128 C_0^{10} (r_* + 1)^2\, q^{2 c m}\, K^{10 C_0 + 1} \\
  &= 128 C_0^{10} (r_* + 1)^2\, q^{(2 c + (10 C_0 + 1)(7c + \varepsilon + 6c_*)) m}.
\end{align*}
By \eqref{eq:param-cstar}--\eqref{eq:param-c}, $2c + (10 C_0 + 1)(7c + \varepsilon + 6c_*) < \frac{1}{4}\varepsilon_{\mathrm{flat}}$, whereas $\varepsilon_{\mathrm{flat}} m' \ge \frac{3}{4}\varepsilon_{\mathrm{flat}} m$. Thus $|A_* + v(\theta) A_*| < q^{\varepsilon_{\mathrm{flat}} m'} |A_*|$ for all $m \ge m_0$, contradicting \eqref{eq:flat-lower}.

\medskip
\noindent\textbf{Step 5: Uniformity on compact $\mathcal{K}$.}
Every threshold $m_0$ and every parameter $(\delta_{\calP}, c_*, \varepsilon_0, c)$ constructed in Steps~0--4 depends solely on $(p, f, s_{\min}, \sigma_{\max}, t_{\min}, \varepsilon_{T,\min})$, and hence uniformly on the compact set $\mathcal{K}$ across all $(s_0, \sigma, t, \varepsilon_T) \in \mathcal{K}$ and all $0 < \varepsilon \le \varepsilon_0$. This completes the proof of Theorem~\ref{thm:bourgain-rm}. \qed

\section{Local-Similitude Pruning and Sub-Half Hausdorff Bourgain Projection}\label{sec:similitude-hausdorff}

We prove Theorem~\ref{thm:similitude-and-hausdorff} in three parts: local-similitude linearization of projective cross-ratio trees at the sharp depth $r_1 = \lceil L/2 \rceil + r_*$, strong $\mathcal{P}$-avoidance for regular-branching digit Cantor sets $C_D$ over arbitrary $\mathbb{F}_q$, and the continuous sub-$1/2$ Hausdorff Bourgain projection theorem via Theorem~\ref{thm:bourgain-rm} and Davies's Frostman lemma.

\subsection{Part~(a): Local-Similitude Pruning Lemma}\label{subsec:local-similitude}

Fix integers $0 \le r_* < L$ and $m \ge L + 2r_*$, and let $x_1, x_2 \in \mathcal{O}_K$ satisfy $v_t(x_2 - x_1) \le r_*$.
Write $M(x) := (x - x_1)/(x - x_2)$ on the pole/zero-separated domain $S_{\mathrm{sep}}(x_1, x_2; r_*) := \{x \in \mathcal{O}_K : v_t(x - x_1) \le r_*,\; v_t(x_2 - x) \le r_*\}$.
Fix a basepoint $x_0 \in S_{\mathrm{sep}}(x_1, x_2; r_*)$ and set $a := x_0 - x_1$, $b := x_2 - x_0$, so that $a + b = x_2 - x_1$ and $0 \le v_t(a), v_t(b), v_t(a + b) \le r_*$.
For any $x \in \mathcal{O}_K$, put $h := x - x_0$, so $x - x_1 = a(1 + h/a)$ and $x - x_2 = -b(1 - h/b)$.
Whenever $v_t(h) > r_*$, we have $v_t(h/b) \ge 1$, hence $1 - h/b \in \mathcal{O}_K^\times$, and the exact algebraic identity
\begin{equation}\label{eq:mobius-similitude-id}
\frac{M(x)}{M(x_0)} = \frac{1 + h/a}{1 - h/b} = 1 + \lambda(x_0) h + R_2(h),
\qquad
\lambda(x_0) := \frac{a + b}{ab},
\quad
R_2(h) := \frac{a + b}{a b^2} \cdot \frac{h^2}{1 - h/b}
\end{equation}
holds in $K$, as verified by placing $\frac{1+h/a}{1-h/b} - (1 + (\frac{1}{a} + \frac{1}{b})h)$ over the common denominator $1 - h/b$.
By the ultrametric triangle inequality, $v_t(a + b) \ge \min(v_t(a), v_t(b))$.
Since $v_t(a) + v_t(b) = \min(v_t(a), v_t(b)) + \max(v_t(a), v_t(b))$ and $v_t(1 - h/b) = 0$, the valuation of $\lambda(x_0)$ satisfies
\begin{equation}\label{eq:lambda-val-range}
-r_* \le -\max\bigl(v_t(a), v_t(b)\bigr) \le s_0 := v_t\bigl(\lambda(x_0)\bigr) = v_t(a + b) - v_t(a) - v_t(b) \le v_t(a + b) \le r_*,
\end{equation}
and the quadratic remainder obeys the exact ultrametric bound
\begin{equation}\label{eq:rem-val-bound}
v_t\bigl(R_2(h)\bigr)
= 2 v_t(h) + v_t(a + b) - v_t(a) - 2 v_t(b)
\ge 2 v_t(h) - \max\bigl(v_t(a), v_t(b)\bigr) - v_t(b)
\ge 2 v_t(h) - 2 r_*.
\end{equation}
Set $r_1 := \lceil L/2 \rceil + r_*$.
For every $x \in B(x_0, q^{-r_1})$, we have $v_t(h) \ge r_1 > r_*$, so \eqref{eq:rem-val-bound} yields $v_t(R_2(h)) \ge 2 r_1 - 2 r_* = 2 \lceil L/2 \rceil \ge L$, while \eqref{eq:lambda-val-range} gives $v_t(\lambda(x_0) h) \ge r_1 - r_* = \lceil L/2 \rceil \ge 1$.
Thus $M(x)/M(x_0) \in 1 + t \mathcal{O}_K$ and
\begin{equation}\label{eq:mobius-mod-tL}
\frac{M(x)}{M(x_0)} \equiv 1 + \lambda(x_0)(x - x_0) \pmod{t^L}
\end{equation}
holds identically on $B(x_0, q^{-r_1})$.
The shift $+r_*$ in $r_1 = \lceil L/2 \rceil + r_*$ is sharp: over any field with $q \ge 3$, taking $\alpha \in \mathbb{F}_q \setminus \{0, 1\}$, $x_1 = 0$, $x_0 = t^{r_*}$, $x_2 = \alpha t^{r_*}$, and $h = t^{r_1'}$ gives $v_t(a) = v_t(b) = v_t(a+b) = r_*$ and $v_t(R_2(h)) = 2r_1' - 2r_*$, which is strictly smaller than $L$ at $r_1' = \lfloor L/2 \rfloor$ whenever $r_* \ge 1$ or $L$ is odd (confirmed numerically over $\mathbb{F}_5[[t]]/(t^{10})$ with $L = 6, r_* = 1$ in Appendix~A, Control~C7).

Write $\lambda(x_0) = t^{s_0} u_0$ with $u_0 \in \mathcal{O}_K^\times$ and leading digit $c_0 \in \mathbb{F}_q^\times$.
For any $x, z \in B(x_0, q^{-r_1})$, subtracting \eqref{eq:mobius-mod-tL} at $z$ from \eqref{eq:mobius-mod-tL} at $x$ yields $(M(x) - M(z))/M(x_0) \equiv \lambda(x_0)(x - z) \pmod{t^L}$.
Define the effective pruning window $I := [r_1 + r_*, L - r_*)$, of exact length
\[
W := (L - r_*) - (r_1 + r_*) = L - \lceil L/2 \rceil - 3r_* = \lfloor L/2 \rfloor - 3r_*.
\]
For every $x, z \in B(x_0, q^{-r_1})$ with $v := v_t(x - z) \in I$, the shifted valuation $v' := v + s_0$ lies in $[r_1, L)$ by \eqref{eq:lambda-val-range}.
Since the linearization holds modulo $t^L$ and $v' < L$, the valuation and leading digit transfer exactly:
\begin{equation}\label{eq:lead-coeff-transfer}
v_t\!\left(\frac{M(x)}{M(x_0)} - \frac{M(z)}{M(x_0)}\right) = v' = v + s_0 < L,
\qquad
\left(\frac{M(x)}{M(x_0)} - \frac{M(z)}{M(x_0)}\right)_{v'} = c_0 (x - z)_v.
\end{equation}
Consequently, on every depth-$r_1$ ball $B$ meeting a projective cross-ratio tree $S \in \mathcal{P}_{d, e_0, \gamma}(L; r_*; x_1, x_2)$ at $x_0$, the set $S \cap B$ obeys the affine twisted-tree constraints of $\mathcal{T}_{d, e_0, \gamma}$ throughout the window $[r_1 + r_*, L - r_*)$ (with valuation shift $s_0 \in [-r_*, r_*]$ and unit multiplier $c_0$).
Therefore, any set uniformly avoiding affine twisted trees $\mathcal{T}_{d, e_0, \gamma}$ inside depth-$r_1$ balls on $[r_1 + r_*, L - r_*)$ automatically strongly avoids $\mathcal{P}_{d, e_0, \gamma}(L; r_*; x_1, x_2)$, proving Part~(a) of Theorem~\ref{thm:similitude-and-hausdorff}.

\subsection{Part~(b): Strong $\mathcal{P}$-Avoidance for Regular-Branching $C_D$}\label{subsec:cantor-pruning}

Let $q = p^f$ and let $D \subseteq \mathbb{F}_q$ satisfy $k := |D| \ge 2$, with $D$ not contained in any affine coset $a + c E$ ($a \in \mathbb{F}_q$, $c \in \mathbb{F}_q^\times$) of any proper subfield $E \subsetneq \mathbb{F}_q$.
Set $C_D(m) := \{\sum_{j=0}^{m-1} d_j t^j \in R_m : d_j \in D\}$, so $|C_D(m)| = k^m$.
Fix admissible tree parameters $(d, e_0, \gamma)$ with $\gamma \in \mathbb{F}_q^\times$ and $E := \mathbb{F}_{p^{e_0}} \subseteq \mathbb{F}_q$ ($e_0 \mid f$), meaning either $d \ge 2$ or ($d = 1$ and $E \subsetneq \mathbb{F}_q$).
Fix $L, r_* \in \mathbb{N}$ with $L + 2r_* \le m$ and $6r_* + 6 \le L$ (so $W = \lfloor L/2 \rfloor - 3r_* \ge 3$), $x_1, x_2 \in R_m$ with $v_t(x_2 - x_1) \le r_*$, and any $S \in \mathcal{P}_{d, e_0, \gamma}(L; r_*; x_1, x_2)$.

Fix a depth-$r_1$ ball $B = B(y, q^{-r_1})$ ($y \in D^{r_1}$) with $S_B := C_D(m) \cap S \cap B \neq \emptyset$, and choose a basepoint $x_0 \in S_B$.
By the exact affine twisted-tree criterion from \cite{CharpSP26}, for every pair $x, z \in S_B$ the quotients $z_1 := M(x)/M(x_0)$ and $z_2 := M(z)/M(x_0)$ satisfy: whenever $v' := v_t(z_1 - z_2) < L$,
\begin{equation}\label{eq:exact-affine-coset-cond}
d \mid v'
\qquad \text{and} \qquad
(\gamma^{-1})^{v'/d} (z_1 - z_2)_{v'} \in E.
\end{equation}
We bound the number of surviving children in $S_B$ above any prefix $p \in D^v$ at each level $v \in \{r_1, \dots, m - 1\}$.
Outside $I = [r_1 + r_*, L - r_*)$, every parent has at most $k$ children.
Inside $I$, we combine \eqref{eq:lead-coeff-transfer} and \eqref{eq:exact-affine-coset-cond}:
\begin{itemize}
\item \emph{Case~$d \ge 2$.} Whenever $v \in I$ satisfies $d \nmid (v + s_0)$, no two distinct elements $x, z \in S_B$ with common prefix $p \in D^v$ can differ at digit $v$, else $v' = v + s_0 < L$ would violate $d \mid v'$ in \eqref{eq:exact-affine-coset-cond}; thus each parent at level $v$ has at most $1$ child in $S_B$. Among the $W$ consecutive integers in $I$, at most $\lceil W/d \rceil \le \lceil W/2 \rceil$ are multiples of $d$ after shifting by $s_0$, leaving at least $\lfloor W/2 \rfloor \ge (W - 1)/2$ levels with branching factor $\le 1$. Hence
\[
|S_B| \le k^{m - r_1 - \lfloor W/2 \rfloor} = \Bigl(\frac{1}{k}\Bigr)^{\lfloor W/2 \rfloor} k^{m - r_1} \le \Bigl(\frac{k - 1}{k}\Bigr)^{(W - 1)/2} k^{m - r_1}.
\]
\item \emph{Case~$d = 1$ and $E \subsetneq \mathbb{F}_q$.} Fix any level $v \in I$ and any prefix $p \in D^v$ extending to some $z \in S_B$, and set $v' := v + s_0 < L$. For every $x \in S_B$ extending $p$, either $x_v = z_v$ or else \eqref{eq:lead-coeff-transfer} and \eqref{eq:exact-affine-coset-cond} force $(\gamma^{-1})^{v'} c_0 (x_v - z_v) \in E$; in either case $x_v \in z_v + c_0^{-1} \gamma^{v'} E$. Because $D$ is not contained in any affine $E$-coset, at most $k - 1$ digits of $D$ survive above $p$ at every level $v \in I$. Hence
\[
|S_B| \le (k - 1)^W k^{m - r_1 - W} = \Bigl(\frac{k - 1}{k}\Bigr)^W k^{m - r_1} \le \Bigl(\frac{k - 1}{k}\Bigr)^{(W - 1)/2} k^{m - r_1}.
\]
\end{itemize}
Summing over all $k^{r_1}$ balls of radius $q^{-r_1}$ meeting $C_D(m)$ gives
\begin{equation}\label{eq:cantor-strong-avoid}
|C_D(m) \cap S| = \sum_{y \in D^{r_1}} |C_D(m) \cap S \cap B(y, q^{-r_1})| \le \Bigl(\frac{k - 1}{k}\Bigr)^{(W - 1)/2} |C_D(m)|.
\end{equation}
When $L = \lceil \delta_{\calP} m \rceil$ and $0 \le r_* \le \lfloor c_* m \rfloor$ with $c_* \le \delta_{\calP}/16$ and $m$ sufficiently large, we have $W = \lfloor L/2 \rfloor - 3r_* \ge \frac{5}{16}\delta_{\calP} m - 1$ and $(W - 1)/2 \ge \frac{1}{8}\delta_{\calP} m$ independently of $c_*$, so \eqref{eq:cantor-strong-avoid} yields $|C_D(m) \cap S| \le q^{-\varepsilon_T m} |C_D(m)|$ with explicit exponent $\varepsilon_T := \frac{1}{8}\log_q(\frac{k}{k-1})\delta_{\calP} > 0$ uniform over all $c_* \in (0, \delta_{\calP}/16]$.
Finally, any dense subset $X' \subseteq C_D(m)$ with $|X'| \ge q^{-2\varepsilon m} |C_D(m)|$ ($2\varepsilon \le \varepsilon_T/2$) inherits
\[
|X' \cap S| \le |C_D(m) \cap S| \le q^{-\varepsilon_T m} |C_D(m)| \le q^{-(\varepsilon_T - 2\varepsilon) m} |X'| \le q^{-(\varepsilon_T/2) m} |X'|,
\]
establishing strong $\mathcal{P}$-avoidance for $C_D(m)$ and all its dense subsets, proving Part~(b).

\subsection{Part~(c): Sub-$1/2$ Hausdorff Bourgain Projection Theorem}\label{subsec:hausdorff-bourgain}

Let $\Lambda \subseteq \mathcal{O}_K$ be a compact Ahlfors $t$-regular set ($t \in (0, 1]$) with $t$-regular probability measure $\nu_\Lambda$ whose discretizations $\mathcal{D}_{q^{-m}}(\Lambda)$ uniformly satisfy the local-similitude pruning criterion of Part~(a) (in particular $\Lambda = C_D$ by Part~(b)).
Let $E \subseteq \mathbb{F}_q((t))^2$ be Borel (or analytic) with $\sigma_0 := \dimH E \in (0, 2)$.
Fix first $\sigma_{\mathrm{high}} := \frac{6 + \sigma_0}{4} \in (1 + \frac{\sigma_0}{2}, 2)$, which determines the explicit scale fraction $\delta_{\calP} = \delta_{\calP}(p, f, \sigma_{\mathrm{high}}, t) \in (0, 1)$ of Theorem~\ref{thm:bourgain-rm} independently of $\varepsilon_T$.
For this fixed $\delta_{\calP}$, the local-similitude pruning hypothesis on $\Lambda$ yields a strong $\calP$-avoidance exponent $\varepsilon_T = \varepsilon_T(q, \Lambda, \delta_{\calP}) > 0$ uniform over all $c_* \in (0, \delta_{\calP}/16]$ (for all sufficiently large $m$).
Now apply Theorem~\ref{thm:bourgain-rm} on the valid compact triangular parameter domain
\[
\mathcal{B} := \bigl\{(s_0, \sigma, t, \varepsilon_T') \in \RR^4 : \sigma_0/2 \le s_0 \le \sigma \le \sigma_{\mathrm{high}},\;\; \varepsilon_T/2 \le \varepsilon_T' \le \varepsilon_T\bigr\}
\]
to extract uniform constants $(c_B, \varepsilon_*, c_*, m_*)$ (with $c_* \in (0, \delta_{\calP}/16]$), and set $\eta := \min(c_B/8, (2 - \sigma_0)/8) > 0$, $s_1 := \sigma_0 - \min(c_B/4, \varepsilon_*/4, \sigma_0/4) \in [\frac{3}{4}\sigma_0, \sigma_0)$, and $u := \sigma_0/2 + \eta$.

\emph{Step~1: Reduction to $\mathcal{O}_K^2$, Frostman subset, and Borel measurability.}
Since $\mathbb{F}_q((t))^2 = \bigcup_{i=1}^\infty (z_i + \mathcal{O}_K^2)$ is a countable union of translates of $\mathcal{O}_K^2$ and $s_1 < \sigma_0$, countable stability of Hausdorff dimension yields a translate $E_0 := (E - z_i) \cap \mathcal{O}_K^2$ with $\dimH E_0 > s_1$; translation invariance of $\dimH \pi_\theta(\cdot)$ reduces the claim to $E_0$.
By Davies's theorem \cite{Dav52} in $\mathcal{O}_K^2$, pick a compact subset $K_0 \subseteq E_0$ supporting a Borel probability measure $\mu$ with $\mu(B(z, r)) \le C_\mu r^{s_1}$ for all $z \in \mathcal{O}_K^2$ and $r > 0$.
Let $\Theta_{\mathrm{bad}}(K_0) := \{\theta \in \Lambda : \dimH \pi_\theta(K_0) < u\}$.
For every finite collection $\mathcal{U}$ of ultrametric balls in $\mathcal{O}_K$, the union $V(\mathcal{U}) := \bigcup_{B \in \mathcal{U}} B$ is clopen, so compactness of $K_0$ and continuity of $(\theta, z) \mapsto \pi_\theta(z)$ imply that $U(\mathcal{U}) := \{\theta \in \Lambda : \pi_\theta(K_0) \subseteq V(\mathcal{U})\}$ is open in $\Lambda$.
Since $\mathcal{O}_K$ has countably many balls, characterizing $\dimH \pi_\theta(K_0) < u$ via finite covers of radii $\le q^{-k}$ with $\sum_{B \in \mathcal{U}} (\operatorname{rad} B)^{u - 1/r} < k^{-1}$ (over integers $r > u^{-1}$ and $k \ge 1$) exhibits $\Theta_{\mathrm{bad}}(K_0)$ as a $G_{\delta\sigma}$ subset of $\Lambda$, hence Borel.

\emph{Step~2: Covering-scale and dyadic mass-layer pigeonholing.}
Suppose for contradiction that $\rho := \nu_\Lambda(\Theta_{\mathrm{bad}}(K_0)) > 0$ (which in particular rules out $\Lambda \subseteq \Theta_{\mathrm{bad}}(K_0)$).
Fix a large scale threshold $M_0 \ge \max(m_*, 2)$, to be chosen sufficiently large in terms of $(q, \sigma_0, t, \varepsilon_T, c_B, \varepsilon_*, C_\mu, C_\Lambda, \rho)$.
Enumerate all finite pairwise-disjoint collections $\mathcal{U}_1, \mathcal{U}_2, \dots$ of ultrametric balls in $\mathcal{O}_K$ with radii $q^{-m_i} \le q^{-M_0}$ and $\sum_{B \in \mathcal{U}_n} (\operatorname{rad} B)^u \le 1$.
For each $\theta \in \Theta_{\mathrm{bad}}(K_0)$, $\mathcal{H}^u(\pi_\theta(K_0)) = 0$ and compactness of $\pi_\theta(K_0)$ guarantee a least index $n(\theta)$ with $\theta \in U(\mathcal{U}_{n(\theta)})$, giving a Borel choice $\mathcal{U}(\theta) := \mathcal{U}_{n(\theta)}$.
Let $\mathcal{B}_m(\theta) \subseteq \mathcal{U}(\theta)$ be the balls of radius $q^{-m}$ and $V_m(\theta) := \bigcup_{B \in \mathcal{B}_m(\theta)} B$; then $|\mathcal{B}_m(\theta)| \le q^{u m}$ and $\sum_{m \ge M_0} \mu(\pi_\theta^{-1}(V_m(\theta))) \ge 1$.
Since $\sum_{m=2}^\infty m^{-2} < 1$, each $\theta \in \Theta_{\mathrm{bad}}(K_0)$ admits a least $m(\theta) \ge M_0$ with $\mu(\pi_\theta^{-1}(V_{m(\theta)}(\theta))) \ge m(\theta)^{-2}$, and pigeonholing over $m \ge M_0$ yields a single scale $m \ge M_0$ such that
\[
\Lambda_m := \bigl\{\theta \in \Theta_{\mathrm{bad}}(K_0) : \mu\bigl(\pi_\theta^{-1}(V_m(\theta))\bigr) \ge m^{-2}\bigr\}
\qquad \text{satisfies} \qquad
\nu_\Lambda(\Lambda_m) \ge \frac{\rho}{2 m^2}.
\]

Identify $\mathcal{D}_{q^{-m}}(K_0)$ with the $q^{-m}$-balls in $\mathcal{O}_K^2$ meeting $K_0$ (viewed inside $R_m^2$).
Since $\pi_\theta$ maps each $q^{-m}$-ball $Q \in \mathcal{D}_{q^{-m}}(K_0)$ onto a single $q^{-m}$-ball in $\mathcal{O}_K$, the set $H_m(\theta) := \{Q \in \mathcal{D}_{q^{-m}}(K_0) : \pi_\theta(Q) \subseteq V_m(\theta)\}$ satisfies $\mu(H_m(\theta)) \ge m^{-2}$ for all $\theta \in \Lambda_m$.
Discarding all $Q$ with $\mu(Q) < \frac{1}{4m^2} q^{-2m}$ removes total mass at most $\frac{1}{4m^2}$, and we partition the surviving balls into dyadic mass layers
\[
G_j := \bigl\{Q \in \mathcal{D}_{q^{-m}}(K_0) : 2^{-(j+1)} C_\mu q^{-s_1 m} < \mu(Q) \le 2^{-j} C_\mu q^{-s_1 m}\bigr\},
\qquad 0 \le j \le J,
\]
with $J := \lfloor \log_2(4 m^2 C_\mu q^{(2 - s_1) m}) \rfloor \le 3 m \log_2 q$ for $m \ge M_0$.
Averaging $\sum_{j=0}^J \mu(G_j \cap H_m(\theta)) \ge \frac{3}{4m^2}$ over $\theta \in \Lambda_m$ via Fubini's theorem yields a single index $j$ with
\begin{equation}\label{eq:fubini-layer}
\frac{1}{\nu_\Lambda(\Lambda_m)} \int_{\Lambda_m} \mu\bigl(G_j \cap H_m(\theta)\bigr)\, d\nu_\Lambda(\theta)
\ge \frac{3}{4(J + 1) m^2} \ge \frac{c_1}{m^3},
\end{equation}
where $c_1 > 0$ depends only on $q$.
In particular $\mu(G_j) \ge c_1 m^{-3}$.
By the $s_1$-Frostman bound and factor-$2$ mass uniformity on $G_j$, every ball $B \subseteq \mathcal{O}_K^2$ of radius $r \in [q^{-m}, 1]$ satisfies $|G_j \cap B|/|G_j| \le 2\mu(G_j \cap B)/\mu(G_j) \le \frac{2 C_\mu m^3}{c_1} r^{s_1}$, so $G_j$ is a $(q^{-m}, s_1, O(m^3 C_\mu))$-set with $|G_j| \ge \frac{c_1}{C_\mu m^3} q^{s_1 m}$.
Setting $\Lambda'_m := \{\theta \in \Lambda_m : \mu(G_j \cap H_m(\theta)) \ge \frac{c_1}{2 m^3} \mu(G_j)\}$, \eqref{eq:fubini-layer} and $\mu(G_j) \le 1$ give $\frac{c_1}{m^3}\nu_\Lambda(\Lambda_m) \le \nu_\Lambda(\Lambda'_m) + \frac{c_1}{2m^3}\nu_\Lambda(\Lambda_m)$, hence $\nu_\Lambda(\Lambda'_m) \ge \frac{c_1 \rho}{4 m^5} =: c m^{-5}$.
For every $\theta \in \Lambda'_m$, the subset $F_\theta := G_j \cap H_m(\theta) \subseteq G_j$ satisfies
\begin{equation}\label{eq:F-theta-bounds}
|F_\theta| \ge \frac{c_1}{4 m^3} |G_j|
\qquad \text{and} \qquad
|\pi_\theta(F_\theta)| \le |\mathcal{B}_m(\theta)| \le q^{(\sigma_0/2 + \eta) m}.
\end{equation}
By $t$-regularity of $\nu_\Lambda$, the discrete direction set $X' := \mathcal{D}_{q^{-m}}(\Lambda'_m) \subseteq \mathcal{D}_{q^{-m}}(\Lambda)$ satisfies $|X'| \ge c' m^{-5} |\mathcal{D}_{q^{-m}}(\Lambda)| \ge q^{-\min(\varepsilon_*, \varepsilon_T/2) m} |\mathcal{D}_{q^{-m}}(\Lambda)|$ for $m \ge M_0$; thus $X'$ is a $(q^{-m}, t, q^{\varepsilon_* m})$-set in $R_m$ and inherits strong $\mathcal{P}$-avoidance at exponent $\varepsilon_T/2$.

\emph{Step~3: High-cardinality and Bourgain-regime contradictions.}
We split into two exhaustive cases:
\begin{itemize}
\item \emph{Case~1: $|G_j| \ge q^{\sigma_{\mathrm{high}} m}$.} Pick any $\theta \in \Lambda'_m$. Every fibre of $\pi_\theta : R_m^2 \to R_m$ has exact size $q^m$, so \eqref{eq:F-theta-bounds} yields
\[
|\pi_\theta(F_\theta)| \ge \frac{|F_\theta|}{q^m} \ge \frac{c_1}{4 m^3} q^{(\sigma_{\mathrm{high}} - 1) m} = \frac{c_1}{4 m^3} q^{(\sigma_0/2 + (2 - \sigma_0)/4) m} > q^{(\sigma_0/2 + \eta) m}
\]
for $m \ge M_0$ (since $\eta \le (2 - \sigma_0)/8$), contradicting \eqref{eq:F-theta-bounds}.
\item \emph{Case~2: $|G_j| < q^{\sigma_{\mathrm{high}} m}$.} Set $\sigma := \max(s_1,\, m^{-1}\log_q |G_j|) \in [s_1, \sigma_{\mathrm{high}}]$. Since $s_1 \ge \frac{3}{4}\sigma_0 > \sigma_0/2$, we have $(s_1, \sigma, t, \varepsilon_T/2) \in \mathcal{B}$, while $|G_j| \ge \frac{c_1}{C_\mu m^3} q^{s_1 m}$ ensures $|G_j| \ge q^{(\sigma - \varepsilon_*) m}$ for $m \ge M_0$ (both when $\sigma = m^{-1}\log_q|G_j|$ and when $\sigma = s_1$), and $G_j$ is a $(q^{-m}, s_1, q^{\varepsilon_* m})$-set. Choosing one representative $\theta(\bar{\theta}) \in \Lambda'_m$ for each $\bar{\theta} \in X'$ and setting $F_{\bar{\theta}} := F_{\theta(\bar{\theta})}$, we have $|F_{\bar{\theta}}| \ge \frac{c_1}{4m^3}|G_j| \ge q^{-\min(c_B, \varepsilon_*) m}|G_j|$ for $m \ge M_0$. Since $(s_1, \sigma, t, \varepsilon_T/2) \in \mathcal{B}$ and $m \ge m_*$, Theorem~\ref{thm:bourgain-rm} yields $\bar{\theta} \in X'$ (with $\theta := \theta(\bar{\theta}) \in \Lambda'_m$) satisfying
\[
|\pi_\theta(F_\theta)| = |\pi_{\bar{\theta}}(F_{\bar{\theta}})| \ge q^{(\sigma/2 + c_B) m} \ge q^{(s_1/2 + c_B) m} > q^{(\sigma_0/2 + \eta) m}
\]
for $m \ge M_0$ (since $s_1/2 + c_B - (\sigma_0/2 + \eta) \ge \frac{3}{4} c_B > 0$), again contradicting \eqref{eq:F-theta-bounds}.
\end{itemize}
Both cases are impossible, so $\nu_\Lambda(\Theta_{\mathrm{bad}}(K_0)) = 0$.
Therefore $\dimH \pi_\theta(E) \ge \dimH \pi_\theta(K_0) \ge \sigma_0/2 + \eta$ for $\nu_\Lambda$-almost every $\theta \in \Lambda$ (and in particular for some $\theta \in \Lambda$), completing the proof of Theorem~\ref{thm:similitude-and-hausdorff}.

\section{Sub-Half Furstenberg Sets over $\FF_q((t))$}\label{sec:furstenberg}

In this section we prove Theorem~\ref{thm:furstenberg-cantor-fiber}, establishing a strict uniform improvement over both Wolff's bound and Fu--Ren's high-low bound across the entire sub-half triangle $\mathcal{T}_{\mathrm{Furst}}$ (and indeed for all $t \in (s, 2 - s)$) whenever an $(s,t)$-Furstenberg set $E \subseteq K_0 \times \OK$ is supported over an Ahlfors $s$-regular horizontal fiber $K_0$ whose blow-ups uniformly satisfy the affine twisted-tree pruning criterion of Theorem~\ref{thm:similitude-and-hausdorff}(a).

\subsection{The Sub-Half Triangle, Elementary Stalling, and Uniform Boundary Regimes}\label{subsec:subhalf-triangle}

Recall from Proposition~\ref{prop:baseline}(c) that every $(s,t)$-Furstenberg set $E \subseteq K^2$ ($s \in (0, 1]$, $t \in (0, 2]$) satisfies the universal elementary bound
\begin{equation}\label{eq:sec6-baseline}
  \dimH(E) \ge \max\Bigl\{\min(s + t,\, 2s),\;\; s + \frac{t}{2},\;\; \min(2s + t - 1,\, s + 1)\Bigr\}.
\end{equation}
On the open strip $t \in (s, 2 - s)$ (the exact region strictly between the sharp elementary regimes $t \le s$ and $t \ge 2 - s$), we have $\min(s + t, 2s) = 2s$ and $\min(2s + t - 1, s + 1) = 2s + t - 1$, so \eqref{eq:sec6-baseline} simplifies to
\begin{equation}\label{eq:sec6-strip-baseline}
  \dimH(E) \ge \max\!\left\{2s,\;\; 2s + t - 1,\;\; s + \frac{t}{2}\right\}.
\end{equation}
Comparing these three terms reveals the exact geometry of the sub-half problem:
\begin{itemize}
  \item Whenever $s > \tfrac{1}{2}$ and $t > 1$, Fu--Ren's bound $2s + t - 1$ already satisfies $(2s + t - 1) - (s + t/2) = (s - \tfrac{1}{2}) + \tfrac{t - 1}{2} > 0$, strictly beating Wolff's $s + t/2$ via the elementary $R_m^2$ high-low inequality \eqref{eq:highlow-intro}.
  \item By contrast, when $s \in (0, \tfrac{1}{2})$, the inequalities $2s \le s + \tfrac{t}{2}$ and $2s + t - 1 \le s + \tfrac{t}{2}$ hold simultaneously precisely on the closed interval $2s \le t \le 2 - 2s$. In particular, on the \emph{sub-half triangle}
  \[
    \mathcal{T}_{\mathrm{Furst}} = \Bigl\{(s, t) : 0 < s < \frac{1}{2},\;\; 2s \le t \le 1\Bigr\}
  \]
  of \eqref{eq:subhalf-tri}---which contains the entire classical $t = 1$ Furstenberg range $s \in (0, 1/2)$---both Wolff's $2s$ and Fu--Ren's $2s + t - 1$ fail to exceed $s + \tfrac{t}{2}$, and \eqref{eq:sec6-strip-baseline} stalls identically at $s + \tfrac{t}{2}$.
  \item Moreover, Theorem~\ref{thm:obstruction-atlas}(b) demonstrates that this stalling is not merely an artifact of elementary methods: for every integer $d \ge 2$ and every $1 \le k \le d - 1$, the Ahlfors $(1/d)$-regular subring fiber $R_d = \FF_q[[t^d]]$ produces the $(s,t)$-Furstenberg set $E = R_d \times M_k \subseteq R_d \times \OK$ with $s = 1/d \le 1/2$, $t = 2k/d \in [2s, 2 - 2s]$, and $\dimH(E) = s + \tfrac{t}{2}$ with zero gain. Thus beating $s + \tfrac{t}{2}$ over $\FF_q((t))$ genuinely requires ruling out closed subring fibers.
\end{itemize}

To obtain a gain $\eta_* = \eta_*(q, K_0, s) > 0$ in Theorem~\ref{thm:furstenberg-cantor-fiber} that is \emph{uniform} across all $t \in (s, 2 - s)$, we first observe that the two boundary collars near $t = s$ and $t = 2 - s$ are already handled uniformly by \eqref{eq:sec6-strip-baseline}. Indeed, fix $s \in (0, 1/2)$. Because $s < 1/2$, we have $\tfrac{7}{4}s < \tfrac{7}{8} < \tfrac{9}{8} < 2 - \tfrac{7}{4}s$, so the closed interior interval $[\tfrac{7}{4}s,\, 2 - \tfrac{7}{4}s]$ is a non-empty compact subset of $(s, 2 - s) \subset (0, 2)$. Outside this interval:
\begin{itemize}
  \item if $t \in (s,\, \tfrac{7}{4}s]$, then \eqref{eq:sec6-strip-baseline} yields
  \[
    \dimH(E) \ge 2s = s + \frac{t}{2} + \left(s - \frac{t}{2}\right) \ge s + \frac{t}{2} + \frac{s}{8};
  \]
  \item if $t \in [2 - \tfrac{7}{4}s,\, 2 - s)$, then \eqref{eq:sec6-strip-baseline} yields
  \[
    \dimH(E) \ge 2s + t - 1 = s + \frac{t}{2} + \left(s + \frac{t}{2} - 1\right) \ge s + \frac{t}{2} + \frac{s}{8}.
  \]
\end{itemize}
Since \eqref{eq:sec6-strip-baseline} also guarantees $\dimH(E) \ge \max\{2s,\, 2s + t - 1\}$ for every $t \in (s, 2 - s)$, proving Theorem~\ref{thm:furstenberg-cantor-fiber} reduces entirely to establishing a uniform bound $\dimH(E) \ge s + \tfrac{t}{2} + \eta_*(q, K_0, s)$ (with $\eta_* \le s/8$) for all $t \in [\tfrac{7}{4}s,\, 2 - \tfrac{7}{4}s]$.

\subsection{Steep-Line and Vertical-Line Reduction}\label{subsec:steep-reduction}

Every affine line $\ell \in \mathcal{A}(K, 1)$ meeting $\OK^2$ belongs to one of two disjoint clopen coordinate charts of $\mathcal{A}(K, 1)$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Shallow lines:} $\ell_{a, b} := \{(x, ax + b) : x \in K\}$ with $(a, b) \in \OK^2$ (note that if $a \in \OK$ and $(x_0, y_0) \in \ell_{a,b} \cap \OK^2$, then $b = y_0 - a x_0 \in \OK$), equipped with the ultrametric $d(\ell_{a,b}, \ell_{a',b'}) = \max(|a - a'|_t, |b - b'|_t)$.
  \item \emph{Steep lines (including vertical lines):} $\ell'_{m, c} := \{(my + c, y) : y \in K\}$ with $m \in t\OK$ and $c \in \OK$ (similarly, $(x_0, y_0) \in \ell'_{m,c} \cap \OK^2$ and $m \in t\OK$ force $c = x_0 - m y_0 \in \OK$), equipped with the ultrametric $d(\ell'_{m,c}, \ell'_{m',c'}) = \max(|m - m'|_t, |c - c'|_t)$.
\end{enumerate}
Under the standard projective identification of $\ell = \{\alpha x + \beta y + \gamma = 0\} \in \mathcal{A}(K, 1)$ with $[\alpha : \beta : \gamma] \in \PP^2(K)$ normalized to $\max(|\alpha|_t, |\beta|_t, |\gamma|_t) = 1$, these two charts are precisely the disjoint clopen sets $\{|\beta|_t = 1,\, |\alpha|_t \le 1,\, |\gamma|_t \le 1\}$ and $\{|\alpha|_t = 1,\, |\beta|_t < 1,\, |\gamma|_t \le 1\}$, isometric to $\OK^2$ and $t\OK \times \OK$, respectively.

Before passing to point-line duality, we eliminate vertical lines by a dimension comparison and rescale steep non-vertical lines onto shallow lines over a $t$-adic blow-up of $K_0$, preserving the Ahlfors regularity constants identically.

\begin{lemma}[Steep-Line and Vertical-Line Reduction]\label{lem:steep-reduction}
Let $K_0 \subseteq \OK$ be a compact Ahlfors $s$-regular set with $s \in (0, 1/2)$ and regularity measure $\mu_0$ satisfying $c_0' r^s \le \mu_0(B(z, r)) \le C_0 r^s$ for all $z \in K_0$ and all $r \in (0, 1]$. Let $t \in (s, 2 - s)$, and let $E \subseteq K_0 \times \OK$ be an $(s,t)$-Furstenberg set with associated line family $\calL \subseteq \mathcal{A}(K, 1)$ \textup{(}so $\dimH(\calL) \ge t$ and $\dimH(E \cap \ell) \ge s$ for all $\ell \in \calL$\textup{)}. Then there exist a set $\widetilde{K}_0 \subseteq \OK$---equal either to $K_0$ itself or to a $t$-adic blow-up
\[
  \widetilde{K}_0 := t^{-k}\bigl((K_0 \cap B) - x_0\bigr) \subseteq \OK
\]
for some $k \ge 1$, some $q^{-k}$-ball $B \subseteq \OK$ meeting $K_0$, and any chosen center $x_0 \in B$ \textup{(}in particular, either the unique degree-$< k$ polynomial center of $B$ or any point $x_0 \in K_0 \cap B$\textup{)}---together with a subset $\widetilde{E} \subseteq \widetilde{K}_0 \times \OK$ with $\dimH(\widetilde{E}) \le \dimH(E)$ and a family $\widetilde{\calL} \subseteq \{\ell_{a,b} : (a,b) \in \OK^2\}$ of shallow lines such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\widetilde{K}_0$ is compact and Ahlfors $s$-regular with the \emph{exact same} regularity constants $(c_0', C_0)$ as $K_0$; in particular, for every $m \ge 1$, every $0 \le r \le m$, and every $a \in R_m$,
  \begin{equation}\label{eq:blowup-covering}
    \frac{c_0'}{C_0}\, q^{s m} \le |\rho_m(\widetilde{K}_0)| \le \frac{C_0}{c_0'}\, q^{s m},
    \qquad
    |\rho_m(\widetilde{K}_0) \cap (a + t^r R_m)| \le \frac{C_0}{c_0'}\, q^{s(m - r)};
  \end{equation}
  \item $\dimH(\widetilde{\calL}) \ge t$, and $\dimH(\widetilde{E} \cap \tilde{\ell}) \ge s$ for every $\tilde{\ell} \in \widetilde{\calL}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every line $\ell \in \calL$ satisfies $\dimH(E \cap \ell) \ge s > 0$, so in particular $E \cap \ell \neq \emptyset$, and hence $\ell$ meets $K_0 \times \OK \subseteq \OK^2$. Partition $\calL$ into vertical lines, shallow lines, and steep non-vertical lines:
\[
  \calL = \calL_{\mathrm{vert}} \;\sqcup\; \calL_{\mathrm{sh}} \;\sqcup\; \calL_{\mathrm{st}},
\]
where $\calL_{\mathrm{vert}} := \{\ell'_{0,c} \in \calL\}$, $\calL_{\mathrm{sh}} := \{\ell_{a,b} \in \calL : (a,b) \in \OK^2\}$, and $\calL_{\mathrm{st}} := \{\ell'_{m,c} \in \calL : m \in t\OK \setminus \{0\},\; c \in \OK\}$.

\smallskip
\noindent\emph{Step~1: Eliminating vertical lines.}
For every $\ell'_{0,c} = \{c\} \times K \in \calL_{\mathrm{vert}}$, non-emptiness of $E \cap \ell'_{0,c} \subseteq (K_0 \times \OK) \cap (\{c\} \times K)$ forces $c \in K_0$. Since $c \mapsto \ell'_{0,c}$ is an isometry from $K_0$ into the steep chart of $\mathcal{A}(K, 1)$, we obtain
\[
  \dimH(\calL_{\mathrm{vert}}) \le \dimH(K_0) = s < t.
\]
Hence $\calL_{\mathrm{vert}}$ cannot carry the dimension $t$ of $\calL$, and $\dimH(\calL_{\mathrm{sh}} \cup \calL_{\mathrm{st}}) = \dimH(\calL) \ge t$.

\smallskip
\noindent\emph{Step~2: Countable decomposition and rescaling of steep lines.}
If $\dimH(\calL_{\mathrm{sh}}) \ge t$, simply take $\widetilde{K}_0 = K_0$, $\widetilde{E} = E$, and $\widetilde{\calL} = \calL_{\mathrm{sh}}$; then \eqref{eq:blowup-covering} follows immediately from the covering argument in Step~3 below (with $k = 0$, $x_0 = 0$, and $B = \OK$).

Otherwise, $\dimH(\calL_{\mathrm{st}}) \ge t$. For every $\ell'_{m,c} \in \calL_{\mathrm{st}}$, let $k := v_t(m) \ge 1$. Pick any point $(x, y) \in E \cap \ell'_{m,c} \subseteq K_0 \times \OK$; then $x = my + c$ with $v_t(my) \ge k$, so $\rho_k(c) = \rho_k(x) \in \rho_k(K_0)$. Thus $\calL_{\mathrm{st}}$ decomposes as the countable union
\[
  \calL_{\mathrm{st}} = \bigcup_{k=1}^\infty \bigcup_{\bar{x} \in \rho_k(K_0)} \calL_{k, \bar{x}},
  \qquad
  \calL_{k, \bar{x}} := \bigl\{\ell'_{m,c} \in \calL_{\mathrm{st}} : v_t(m) = k,\; \rho_k(c) = \bar{x}\bigr\}.
\]
By countable stability of Hausdorff dimension, there exist $k \ge 1$ and $\bar{x} \in \rho_k(K_0)$ with $\dimH(\calL_{k, \bar{x}}) \ge t$. Let $B := \rho_k^{-1}(\bar{x}) \subseteq \OK$ be the corresponding $q^{-k}$-ball meeting $K_0$, choose any center $x_0 \in B$ (so $B = B(x_0, q^{-k})$), set
\[
  \widetilde{K}_0 := t^{-k}\bigl((K_0 \cap B) - x_0\bigr) \subseteq \OK,
\]
and consider the invertible diagonal affine map $T(x, y) := (t^{-k}(x - x_0),\, y)$ on $K^2$. Notice that for every $\ell'_{m,c} \in \calL_{k, \bar{x}}$ and every $(x, y) \in \ell'_{m,c} \cap \OK^2$, we have $|x - x_0|_t = |my + (c - x_0)|_t \le q^{-k}$, so $E \cap \ell'_{m,c} \subseteq (K_0 \cap B(x_0, q^{-k})) \times \OK$. Define
\[
  \widetilde{E} := T\bigl(E \cap (B(x_0, q^{-k}) \times \OK)\bigr) \subseteq \widetilde{K}_0 \times \OK,
  \qquad
  \widetilde{\calL} := \bigl\{T(\ell) : \ell \in \calL_{k, \bar{x}}\bigr\}.
\]
Because $T$ is bi-Lipschitz on $K^2$ (scaling the first coordinate by $q^k$ and fixing the second), we have $\dimH(\widetilde{E}) = \dimH(E \cap (B(x_0, q^{-k}) \times \OK)) \le \dimH(E)$ and $\dimH(\widetilde{E} \cap T(\ell)) = \dimH(E \cap \ell) \ge s$ for every $\ell \in \calL_{k, \bar{x}}$.

Write each $\ell'_{m,c} \in \calL_{k, \bar{x}}$ as $m = t^k u$ ($u \in \OK^\times$) and $c = x_0 + t^k \tilde{c}$ ($\tilde{c} \in \OK$). Under $T$, the equation $x = my + c$ transforms into $\tilde{x} = u y + \tilde{c}$, equivalently $y = u^{-1}\tilde{x} - u^{-1}\tilde{c}$, so
\[
  T(\ell'_{m,c}) = \ell_{\tilde{a}, \tilde{b}} \in \{\ell_{a,b} : (a,b) \in \OK^2\},
  \qquad
  \tilde{a} := u^{-1} \in \OK^\times, \quad \tilde{b} := -u^{-1}\tilde{c} \in \OK.
\]
We check that the induced map $\Phi : (m, c) \mapsto (\tilde{a}, \tilde{b})$ is a similitude of exact factor $q^k$. The first factor $(m, c) \mapsto (u, \tilde{c}) = (t^{-k}m, t^{-k}(c - x_0))$ multiplies all ultrametric distances by $q^k$. For the second factor $\Psi(u, \tilde{c}) := (u^{-1}, -u^{-1}\tilde{c})$ on $\OK^\times \times \OK$, we have $|u_1^{-1} - u_2^{-1}|_t = |u_1 - u_2|_t$ and
\[
  |-u_1^{-1}\tilde{c}_1 + u_2^{-1}\tilde{c}_2|_t = \bigl|-u_1^{-1}(\tilde{c}_1 - \tilde{c}_2) - (u_1^{-1} - u_2^{-1})\tilde{c}_2\bigr|_t \le \max\bigl(|\tilde{c}_1 - \tilde{c}_2|_t,\, |u_1 - u_2|_t\bigr),
\]
so $\Psi$ is $1$-Lipschitz; since $\Psi$ is an involution ($\Psi(\Psi(u, \tilde{c})) = (u, \tilde{c})$), $\Psi$ is an exact isometry on $\OK^\times \times \OK$. Therefore $\Phi$ scales distances by $q^k$, giving $\dimH(\widetilde{\calL}) = \dimH(\calL_{k, \bar{x}}) \ge t$.

\smallskip
\noindent\emph{Step~3: Exact preservation of Ahlfors regularity and covering bounds.}
Define the rescaled Borel measure $\tilde{\mu}_0(S) := q^{ks}\mu_0(x_0 + t^k S)$ on $\widetilde{K}_0$. For any $\tilde{z} \in \widetilde{K}_0$ and any $\tilde{r} \in (0, 1]$, letting $z := x_0 + t^k \tilde{z} \in K_0 \cap B(x_0, q^{-k})$, ultrametricity gives $B(z, q^{-k}\tilde{r}) \subseteq B(x_0, q^{-k})$ and $q^{-k}\tilde{r} \in (0, 1]$, whence
\[
  \tilde{\mu}_0\bigl(B(\tilde{z}, \tilde{r})\bigr) = q^{ks}\mu_0\bigl(B(z, q^{-k}\tilde{r})\bigr) \in \bigl[c_0' \tilde{r}^s,\; C_0 \tilde{r}^s\bigr].
\]
Thus $\widetilde{K}_0$ is Ahlfors $s$-regular with the exact same constants $(c_0', C_0)$. Finally, for any $m \ge 1$, $0 \le r \le m$, and $a \in R_m$, if $\rho_m(\widetilde{K}_0) \cap (a + t^r R_m)$ is non-empty, choose $\tilde{z} \in \widetilde{K}_0$ with $\rho_r(\tilde{z}) = \rho_r(a)$. Then $B(\tilde{z}, q^{-r})$ is the disjoint union of the $q^{-m}$-balls meeting $\widetilde{K}_0$ inside it; each such $q^{-m}$-ball has $\tilde{\mu}_0$-mass in $[c_0' q^{-sm}, C_0 q^{-sm}]$, while $\tilde{\mu}_0(B(\tilde{z}, q^{-r})) \in [c_0' q^{-sr}, C_0 q^{-sr}]$. Dividing gives $|\rho_m(\widetilde{K}_0) \cap (a + t^r R_m)| \le (C_0 / c_0') q^{s(m - r)}$ and (taking $r = 0$) the two-sided bound in \eqref{eq:blowup-covering}.
\end{proof}

\subsection{Finite $t$-Adic Tree Frostman Lemma}\label{subsec:tree-frostman}

Because the line family $\calL \subseteq \mathcal{A}(K, 1)$ in the definition of an $(s,t)$-Furstenberg set is not assumed to be Borel or analytic, we avoid invoking Davies's continuous Frostman lemma on $\calL$ and instead prove an elementary, completely self-contained finite-tree Frostman lemma on $R_m^2$ that applies to arbitrary subsets of $\OK^2$. Here $\calH_\infty^\gamma(S) := \inf\bigl\{\sum_i (\diam U_i)^\gamma : S \subseteq \bigcup_i U_i\bigr\}$ denotes the $\gamma$-dimensional Hausdorff content on $\OK^2$.

\begin{lemma}[Finite $t$-Adic Tree Frostman Lemma on $R_m^2$]\label{lem:tree-frostman}
Let $m \ge 1$, $\gamma \in (0, 2)$, and let $\calL_0 \subseteq \OK^2$ be any non-empty subset with $A_0 := \rho_m(\calL_0) \subseteq R_m^2$. Then there exists a weight function $w : A_0 \to [0, \infty)$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item for every $0 \le r \le m$ and every $q^{-r}$-ball $B = z + t^r R_m^2 \subseteq R_m^2$,
  \[
    \sum_{u \in A_0 \cap B} w(u) \le q^{-\gamma r};
  \]
  \item the total weight satisfies
  \[
    \sum_{u \in A_0} w(u) \ge \calH_\infty^\gamma(\calL_0).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Initialize $w_m : R_m^2 \to [0, \infty)$ by setting $w_m(u) := q^{-\gamma m}$ for $u \in A_0$ and $w_m(u) := 0$ for $u \in R_m^2 \setminus A_0$. Recursively for $r = m - 1, m - 2, \dots, 0$, given $w_{r+1}$, define $w_r$ on each $q^{-r}$-ball $B \subseteq R_m^2$ by
\[
  w_r(u) :=
  \begin{cases}
    w_{r+1}(u), & \text{if } \sum_{v \in B} w_{r+1}(v) \le q^{-\gamma r}, \\[4pt]
    \dfrac{q^{-\gamma r}}{\sum_{v \in B} w_{r+1}(v)}\, w_{r+1}(u), & \text{if } \sum_{v \in B} w_{r+1}(v) > q^{-\gamma r},
  \end{cases}
  \qquad (u \in B).
\]
Set $w := w_0|_{A_0}$. Because every step $r' < r$ multiplies weights only by factors in $(0, 1]$, for every $0 \le r \le m$ and every $q^{-r}$-ball $B \subseteq R_m^2$ we have $\sum_{u \in A_0 \cap B} w(u) \le \sum_{u \in B} w_r(u) \le q^{-\gamma r}$, proving (i).

To prove (ii), call a $q^{-r}$-ball $B \subseteq R_m^2$ ($0 \le r \le m$) \emph{saturated} if $\sum_{u \in A_0 \cap B} w(u) = q^{-\gamma r}$. We claim that every $u \in A_0$ lies in at least one saturated ball. Indeed, if no ancestor ball containing $u$ is ever rescaled during steps $m - 1, \dots, 0$, then $w(u) = w_m(u) = q^{-\gamma m}$, so the singleton $q^{-m}$-ball $\{u\}$ is saturated. Otherwise, let $r_0 \in \{0, \dots, m - 1\}$ be the \emph{smallest} index $r$ at which the $q^{-r}$-ball $B_{r}(u)$ containing $u$ is rescaled; then $\sum_{v \in B_{r_0}(u)} w_{r_0}(v) = q^{-\gamma r_0}$, and by minimality of $r_0$ no strictly larger ball containing $B_{r_0}(u)$ is rescaled at any step $r < r_0$, whence $w|_{B_{r_0}(u)} = w_{r_0}|_{B_{r_0}(u)}$ and $B_{r_0}(u)$ is saturated.

Let $\mathcal{B}_{\max}$ be the collection of inclusion-maximal saturated balls in $R_m^2$. Since any two $t$-adic balls are either disjoint or nested, the balls in $\mathcal{B}_{\max}$ are pairwise disjoint and cover $A_0$. Consequently, the clopen $t$-adic balls $\{\rho_m^{-1}(B) : B \in \mathcal{B}_{\max}\}$ in $\OK^2$ cover $\rho_m^{-1}(A_0) \supseteq \calL_0$, with $\diam(\rho_m^{-1}(B)) = q^{-r}$ when $B$ is a $q^{-r}$-ball. Summing over $B \in \mathcal{B}_{\max}$ gives
\[
  \sum_{u \in A_0} w(u) = \sum_{B \in \mathcal{B}_{\max}} \sum_{u \in A_0 \cap B} w(u) = \sum_{B \in \mathcal{B}_{\max}} \bigl(\diam \rho_m^{-1}(B)\bigr)^\gamma \ge \calH_\infty^\gamma(\calL_0). \qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:furstenberg-cantor-fiber}}\label{subsec:proof-furstenberg}

Fix $s \in (0, 1/2)$ and a compact Ahlfors $s$-regular set $K_0 \subseteq \OK$ (with regularity constants $0 < c_0' \le C_0 < \infty$) whose $t$-adic blow-ups uniformly satisfy the affine twisted-tree pruning criterion of Theorem~\ref{thm:similitude-and-hausdorff}(a). Set $c_1 := c_0' / C_0 \in (0, 1]$ and $C_1 := C_0 / c_0' \ge 1$.

As established in Subsection~\ref{subsec:subhalf-triangle}, it suffices to prove the existence of a uniform constant $\eta_* = \eta_*(q, K_0, s) \in (0, s/8]$ such that for every $t \in [\tfrac{7}{4}s,\, 2 - \tfrac{7}{4}s]$ and every $(s,t)$-Furstenberg set $E \subseteq K_0 \times \OK$, one has $\dimH(E) \ge s + \tfrac{t}{2} + \eta_*$.

\medskip
\noindent\emph{Step~1: Uniform parameters and reduction to shallow lines.}
In Theorem~\ref{thm:bourgain-rm} (Section~\ref{sec:bourgain-rm}), the tree-depth scale fraction $\delta_{\calP} = \delta_{\calP}(p, f, 2 - \tfrac{3}{4}s, s) \in (0, 1)$ depends solely on $(p, f)$ and the compact projection-exponent domain
\[
  \mathcal{K}_0 := \Bigl\{(s_0', \sigma', t') \in \RR^3 : s \le s_0' \le \sigma' \le 2 - \tfrac{3}{4}s,\;\; t' = s\Bigr\}
\]
and is completely independent of $\varepsilon_T$. For this fixed $\delta_{\calP}$, the uniform affine twisted-tree pruning hypothesis on the blow-ups of $K_0$ (Theorem~\ref{thm:similitude-and-hausdorff}(a)) furnishes a uniform avoidance exponent $\varepsilon_T = \varepsilon_T(q, K_0, s) > 0$ and a threshold $m_1 = m_1(q, K_0, s) \in \NN$---uniform over \emph{all} shell cutoffs $c_* \in (0, \delta_{\calP}/16]$---such that for every $t$-adic blow-up $\widetilde{K}_0$ of $K_0$ and every $m \ge m_1$, the discretization $X_0 := \rho_m(\widetilde{K}_0) \subseteq R_m$ satisfies Theorem~\ref{thm:bourgain-rm}(iii) at exponent $\varepsilon_T$ for all $0 \le r_* \le \lfloor (\delta_{\calP}/16) m \rfloor$. Applying Theorem~\ref{thm:bourgain-rm} on the compact parameter box
\[
  \mathcal{K}_s := \mathcal{K}_0 \times \{\varepsilon_T\} \subset \bigl\{(s_0', \sigma', t', \varepsilon_T') : 0 < s_0' \le \sigma' < 2,\;\; 0 < t' \le 1,\;\; \varepsilon_T' > 0\bigr\}
\]
(which is valid since $0 < s < 1/2$ implies $0 < s < 2 - \tfrac{3}{4}s < 2$), we obtain uniform constants $c_B = c_B(q, K_0, s) > 0$, $\varepsilon_B = \varepsilon_B(q, K_0, s) > 0$, $c_* = c_*(q, K_0, s) \in (0, \delta_{\calP}/16]$ (which depends on $\varepsilon_T$ via $\varepsilon_{T,\min}/16$ in \eqref{eq:param-cstar}, breaking any circularity because $\varepsilon_T$ holds uniformly across $(0, \delta_{\calP}/16]$), and $m_B = m_B(q, K_0, s) \in \NN$. Define
\begin{equation}\label{eq:sec6-delta1-eta}
  \delta_1 := \min\!\left(\frac{s}{64},\;\; \frac{c_B}{8},\;\; \frac{\varepsilon_B}{8}\right) > 0,
  \qquad
  \eta_* := \min\!\left(\frac{s}{16},\;\; \frac{c_B}{2}\right) > 0,
\end{equation}
both depending solely on $(q, K_0, s)$ (and independent of $t$, $E$, and $\calL$).

Now fix any $t \in [\tfrac{7}{4}s,\, 2 - \tfrac{7}{4}s]$ and any $(s,t)$-Furstenberg set $E \subseteq K_0 \times \OK$ with line family $\calL$. Applying Lemma~\ref{lem:steep-reduction} and replacing $(K_0, E, \calL)$ by $(\widetilde{K}_0, \widetilde{E}, \widetilde{\calL})$ (which preserves $(c_0', C_0)$, uniform $\calP$-avoidance at exponent $\varepsilon_T$, and $\dimH(\widetilde{E}) \le \dimH(E)$), we may assume without loss of generality that $\calL \subseteq \{\ell_{a,b} : (a,b) \in \OK^2\}$ consists entirely of shallow lines, identified with a subset of $\OK^2$.

Put $s_1 := s - \delta_1$ and $t_1 := t - \delta_1$. Because $\dimH(E \cap \ell) \ge s > s_1$ for every $\ell \in \calL$, we have $\calH^{s_1}(E \cap \ell) = \infty$ and hence $\calH_\infty^{s_1}(E \cap \ell) > 0$ for every $\ell \in \calL$. Partitioning $\calL = \bigcup_{k=1}^\infty \{\ell \in \calL : \calH_\infty^{s_1}(E \cap \ell) \ge 2^{-k}\}$ and using countable stability of Hausdorff dimension yields an integer $k_0 \ge 1$ such that
\[
  \calL' := \bigl\{\ell \in \calL : \calH_\infty^{s_1}(E \cap \ell) \ge 2^{-k_0}\bigr\}
\]
satisfies $\dimH(\calL') \ge t > t_1$, and therefore
\[
  \kappa := \calH_\infty^{t_1}(\calL') > 0.
\]
Note that $k_0$ and $\kappa$ are determined intrinsically by $(E, \calL, s_1, t_1)$, prior to choosing any scale threshold or cover of $E$.

\medskip
\noindent\emph{Step~2: Single-scale pigeonholing and dyadic Frostman layer extraction.}
Let $\alpha > \dimH(E)$ be arbitrary; we must prove $\alpha \ge s + \tfrac{t}{2} + \eta_*$. Choose a scale threshold $M_0 \ge \max(m_B, m_1, 2)$ sufficiently large (in terms of $q, s, c_B, \varepsilon_B, c_1, C_1, k_0, \kappa$) so that for all $m \ge M_0$:
\begin{align}
  \frac{\kappa}{12 (\log_2 q) m^3} &\ge q^{-\delta_1 m}, &
  \frac{2^{-k_0}}{2 C_1 m^2} &\ge q^{-\delta_1 m}, &
  \frac{2^{-k_0}}{4 m^2} &\ge q^{-\delta_1 m}, \label{eq:sec6-M0-1}\\
  \frac{C_1}{c_1} &\le q^{\delta_1 m}, &
  c_1 &\ge q^{-\delta_1 m}, &
  q^{-(c_B - 2\delta_1) m} &\le \frac{1}{2}, \label{eq:sec6-M0-2}
\end{align}
and $\frac{4 m^2}{\kappa} \le q^m$.
Since $\dimH(E) < \alpha$, we have $\calH^\alpha(E) = 0$. In the ultrametric space $\OK^2$, every subset of diameter $\le q^{-m}$ is contained in a single $t$-adic ball of diameter $q^{-m}$, so there exists a countable cover $\mathcal{U} = \{Q_i\}_{i=1}^\infty$ of $E$ by distinct $t$-adic balls $Q_i \subseteq \OK^2$ of diameters $q^{-m_i} \le q^{-M_0}$ such that $\sum_{i=1}^\infty q^{-\alpha m_i} \le 1$. Discarding all balls $Q_i$ disjoint from $K_0 \times \OK$ (which does not affect coverage of $E \subseteq K_0 \times \OK$), let
\[
  \calP_m := \bigl\{\rho_m(Q_i) : Q_i \in \mathcal{U},\; \diam(Q_i) = q^{-m}\bigr\} \subseteq X_0 \times R_m
  \qquad (m \ge M_0),
\]
where $X_0 := \rho_m(K_0) \subseteq R_m$. Then $|\calP_m| q^{-\alpha m} \le \sum_i q^{-\alpha m_i} \le 1$, so
\begin{equation}\label{eq:sec6-Pm-upper}
  |\calP_m| \le q^{\alpha m} \qquad \text{for every } m \ge M_0.
\end{equation}

For every $\ell \in \calL'$, the collection $\{Q_i \cap \ell : Q_i \in \mathcal{U},\; Q_i \cap \ell \neq \emptyset\}$ covers $E \cap \ell$ with $\diam(Q_i \cap \ell) \le \diam(Q_i) = q^{-m_i}$. Writing $N_m(\ell) := |\{z \in \calP_m : \rho_m^{-1}(z) \cap \ell \neq \emptyset\}|$, the definition of $\calH_\infty^{s_1}$ gives
\[
  \sum_{m = M_0}^\infty N_m(\ell)\, q^{-s_1 m} \ge \calH_\infty^{s_1}(E \cap \ell) \ge 2^{-k_0}.
\]
Because $\sum_{m=2}^\infty m^{-2} < 1$, each $\ell \in \calL'$ admits an integer $m(\ell) \ge M_0$ such that $N_{m(\ell)}(\ell) \ge 2^{-k_0} m(\ell)^{-2} q^{s_1 m(\ell)}$. Setting $\calL'_m := \{\ell \in \calL' : m(\ell) = m\}$, countable subadditivity of the outer measure $\calH_\infty^{t_1}$ yields $\sum_{m = M_0}^\infty \calH_\infty^{t_1}(\calL'_m) \ge \calH_\infty^{t_1}(\calL') = \kappa$. Again using $\sum_{m=2}^\infty m^{-2} < 1$, we fix a single scale $m \ge M_0$ such that
\[
  \calH_\infty^{t_1}(\calL'_m) \ge \frac{\kappa}{m^2}.
\]

Let $A_0 := \rho_m(\calL'_m) \subseteq R_m^2$, and apply Lemma~\ref{lem:tree-frostman} to $\calL'_m$ with exponent $\gamma = t_1$ to obtain $w : A_0 \to [0, \infty)$ satisfying $\sum_{u \in A_0 \cap B} w(u) \le q^{-t_1 r}$ for every $q^{-r}$-ball $B$ ($0 \le r \le m$) and total weight $W := \sum_{u \in A_0} w(u) \ge \kappa / m^2$. Normalize $\mu(u) := w(u) / W$ on $A_0$, so that $\mu(B) \le (m^2 / \kappa) q^{-t_1 r}$ for every $q^{-r}$-ball $B$. Removing $A_{\mathrm{tiny}} := \{u \in A_0 : \mu(u) < \tfrac{1}{2} q^{-2m}\}$ eliminates total mass at most $|R_m^2| \cdot \tfrac{1}{2} q^{-2m} = \tfrac{1}{2}$, leaving $\mu(A_0 \setminus A_{\mathrm{tiny}}) > \tfrac{1}{2}$. Partition $A_0 \setminus A_{\mathrm{tiny}}$ into dyadic weight layers
\[
  A_j := \left\{u \in A_0 \setminus A_{\mathrm{tiny}} : 2^{-(j+1)} \frac{m^2}{\kappa} q^{-t_1 m} < \mu(u) \le 2^{-j} \frac{m^2}{\kappa} q^{-t_1 m}\right\},
  \qquad 0 \le j \le J,
\]
with $J := \lfloor \log_2(\frac{2 m^2}{\kappa} q^{(2 - t_1)m}) \rfloor$. By $2 - t_1 < 2$ and $\frac{4m^2}{\kappa} \le q^m$, we have $J + 1 \le \log_2(\frac{4 m^2}{\kappa}) + 2 m \log_2 q \le 3 m \log_2 q$, so pigeonholing yields a layer $A := A_j \subseteq A_0$ with $\mu(A) \ge \frac{1}{2(J+1)} \ge \frac{1}{6 m \log_2 q}$. Because $\mu$ varies by at most a factor of $2$ on $A$, every $0 \le r \le m$ and every $q^{-r}$-ball $B \subseteq R_m^2$ satisfy
\begin{equation}\label{eq:sec6-A-frostman}
  \frac{|A \cap B|}{|A|} \le \frac{2 \mu(A \cap B)}{\mu(A)} \le \frac{12 \log_2 q}{\kappa}\, m^3\, q^{-t_1 r} \le q^{-t_1 r + \delta_1 m}
\end{equation}
by \eqref{eq:sec6-M0-1}. Evaluating \eqref{eq:sec6-A-frostman} at $r = m$ yields
\begin{equation}\label{eq:sec6-A-size}
  |A| \ge \frac{\kappa}{12 (\log_2 q) m^3}\, q^{t_1 m} \ge q^{(t_1 - \delta_1) m} = q^{(t - 2\delta_1) m}.
\end{equation}

\medskip
\noindent\emph{Step~3: Exact ultrametric duality and horizontal-fiber counting.}
For each $(a, b) \in A \subseteq \rho_m(\calL'_m)$, pick a representative line $\ell = \ell_{\tilde{a}, \tilde{b}} \in \calL'_m$ with $(\rho_m(\tilde{a}), \rho_m(\tilde{b})) = (a, b)$. If a $q^{-m}$-ball $\rho_m^{-1}(x, y)$ ($(x, y) \in \calP_m$) intersects $\ell$, then reducing $\tilde{y} = \tilde{a}\tilde{x} + \tilde{b}$ modulo $t^m$ forces $y = ax + b$ in $R_m$; in particular, $y \in R_m$ is uniquely determined by $x \in X_0$. Hence the set
\[
  X(a, b) := \bigl\{x \in X_0 : (x, ax + b) \in \calP_m\bigr\} \subseteq X_0
\]
satisfies $|X(a, b)| \ge N_m(\ell) \ge 2^{-k_0} m^{-2} q^{s_1 m}$.

For each $x \in X_0$, define the dual fibre slice and line subset
\[
  \calP_m^{(x)} := \{y \in R_m : (x, y) \in \calP_m\},
  \qquad
  A_x := \bigl\{(a, b) \in A : (x, ax + b) \in \calP_m\bigr\} \subseteq A.
\]
Swapping coordinates via $A^{\mathrm{sw}} := \{(b, a) : (a, b) \in A\}$ and $A_x^{\mathrm{sw}} := \{(b, a) : (a, b) \in A_x\} \subseteq A^{\mathrm{sw}}$, every $(b, a) \in A_x^{\mathrm{sw}}$ satisfies $\pi_x(b, a) = b + x a \in \calP_m^{(x)}$, so
\begin{equation}\label{eq:sec6-dual-proj}
  |\calP_m^{(x)}| \ge |\pi_x(A_x^{\mathrm{sw}})| \qquad \text{for every } x \in X_0,
  \qquad
  |\calP_m| = \sum_{x \in X_0} |\calP_m^{(x)}|.
\end{equation}
Double counting incidences between $A$ and $X_0$ yields
\[
  \sum_{x \in X_0} |A_x| = \sum_{(a, b) \in A} |X(a, b)| \ge \frac{2^{-k_0}}{m^2}\, q^{s_1 m} |A|.
\]
Define the good horizontal-fiber subset
\[
  X_{\mathrm{good}} := \left\{x \in X_0 : |A_x| \ge \frac{2^{-k_0}}{2 C_1 m^2}\, q^{-\delta_1 m} |A|\right\}.
\]
Using $|X_0| \le C_1 q^{sm}$ from \eqref{eq:blowup-covering} and $s_1 = s - \delta_1$, we have
\[
  \sum_{x \in X_0 \setminus X_{\mathrm{good}}} |A_x| < |X_0| \cdot \frac{2^{-k_0}}{2 C_1 m^2}\, q^{-\delta_1 m} |A| \le \frac{2^{-k_0}}{2 m^2}\, q^{s_1 m} |A|,
\]
and therefore $\sum_{x \in X_{\mathrm{good}}} |A_x| \ge \frac{2^{-k_0}}{2 m^2} q^{s_1 m} |A|$. Since $|A_x| \le |A|$ for every $x$, this combined with \eqref{eq:blowup-covering} and \eqref{eq:sec6-M0-1} gives
\begin{equation}\label{eq:sec6-Xgood}
  |X_{\mathrm{good}}| \ge \frac{2^{-k_0}}{2 m^2}\, q^{(s - \delta_1) m} \ge \frac{2^{-k_0}}{2 C_1 m^2}\, q^{-\delta_1 m} |X_0| \ge q^{-2\delta_1 m} |X_0|,
\end{equation}
and similarly $|A_x^{\mathrm{sw}}| = |A_x| \ge q^{-2\delta_1 m} |A^{\mathrm{sw}}|$ for every $x \in X_{\mathrm{good}}$.

\medskip
\noindent\emph{Step~4: High-cardinality and Bourgain-regime lower bounds.}
We now split into two exhaustive cases according to the size of $|A|$.

\smallskip
\noindent\emph{Case~1: $|A| \ge q^{(2 - \frac{3}{4}s) m}$.}
For every $x \in X_{\mathrm{good}}$, each fibre of $\pi_x : R_m^2 \to R_m$ has exact cardinality $q^m$ (for fixed $y \in R_m$, each $a \in R_m$ uniquely determines $b = y - xa \in R_m$). Hence \eqref{eq:sec6-dual-proj} gives
\[
  |\calP_m^{(x)}| \ge |\pi_x(A_x^{\mathrm{sw}})| \ge q^{-m} |A_x| \ge q^{-m} \cdot q^{-2\delta_1 m} \cdot q^{(2 - \frac{3}{4}s) m} = q^{(1 - \frac{3}{4}s - 2\delta_1) m}.
\]
Summing over $x \in X_{\mathrm{good}}$ and applying \eqref{eq:sec6-Pm-upper}, \eqref{eq:sec6-M0-1}, and \eqref{eq:sec6-Xgood} yields
\[
  q^{\alpha m} \ge |\calP_m| \ge |X_{\mathrm{good}}| \cdot q^{(1 - \frac{3}{4}s - 2\delta_1) m} \ge q^{(s - 2\delta_1) m} \cdot q^{(1 - \frac{3}{4}s - 2\delta_1) m} = q^{(s + 1 - \frac{3}{4}s - 4\delta_1) m}.
\]
Because $t \le 2 - \tfrac{7}{4}s$ implies $1 - \tfrac{3}{4}s = (1 - \tfrac{7}{8}s) + \tfrac{s}{8} \ge \tfrac{t}{2} + \tfrac{s}{8}$, and $4\delta_1 \le \tfrac{s}{16}$ by \eqref{eq:sec6-delta1-eta}, taking $m^{-1}\log_q$ yields
\[
  \alpha \ge s + \frac{t}{2} + \frac{s}{16} \ge s + \frac{t}{2} + \eta_*.
\]

\smallskip
\noindent\emph{Case~2: $|A| < q^{(2 - \frac{3}{4}s) m}$.}
Set $\sigma := m^{-1}\log_q |A^{\mathrm{sw}}| = m^{-1}\log_q |A|$, $s_0' := t - 2\delta_1$, and $\varepsilon := 2\delta_1$. By \eqref{eq:sec6-delta1-eta} and $t \in [\tfrac{7}{4}s,\, 2 - \tfrac{7}{4}s]$, we have
\[
  s < \frac{55}{32}s \le t - 2\delta_1 = s_0' \le \sigma < 2 - \frac{3}{4}s
\]
(using \eqref{eq:sec6-A-size} for $s_0' \le \sigma$), so $(s_0', \sigma, s, \varepsilon_T) \in \mathcal{K}_s$. Furthermore $\varepsilon = 2\delta_1 \le \tfrac{1}{4}\varepsilon_B < \varepsilon_B$ and $m \ge M_0 \ge \max(m_B, m_1)$. We verify all three hypotheses of Theorem~\ref{thm:bourgain-rm} for the pair $(A^{\mathrm{sw}}, X_0)$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $|A^{\mathrm{sw}}| = q^{\sigma m}$, and since $(a, b) \mapsto (b, a)$ preserves $q^{-r}$-balls in $R_m^2$ and $t_1 > s_0'$, \eqref{eq:sec6-A-frostman} gives $|A^{\mathrm{sw}} \cap (z + t^r R_m^2)| \le q^{-s_0' r + \varepsilon m}|A^{\mathrm{sw}}|$ for all $1 \le r \le m$ and $z \in R_m^2$.
  \item By \eqref{eq:blowup-covering} and \eqref{eq:sec6-M0-2}, $|X_0| \ge c_1 q^{sm} \ge q^{(s - \varepsilon) m}$ and $|X_0 \cap (a + t^r R_m)| \le C_1 q^{s(m - r)} \le (C_1/c_1) q^{-sr}|X_0| \le q^{-sr + \varepsilon m}|X_0|$ for all $1 \le r \le m$ and $a \in R_m$.
  \item Since $m \ge m_1$, $X_0 = \rho_m(K_0)$ satisfies strong projective cross-ratio tree avoidance at exponent $\varepsilon_T$ by Step~1.
\end{enumerate}
Consequently, Theorem~\ref{thm:bourgain-rm} produces a subset $X_{\mathrm{bad}} \subseteq X_0$ with $|X_{\mathrm{bad}}| \le q^{-c_B m} |X_0|$ such that for every $x \in X_0 \setminus X_{\mathrm{bad}}$ and every $A' \subseteq A^{\mathrm{sw}}$ with $|A'| \ge q^{-c_B m}|A^{\mathrm{sw}}|$,
\[
  |\pi_x(A')| \ge q^{(\sigma/2 + c_B) m}.
\]
By \eqref{eq:sec6-M0-2} and \eqref{eq:sec6-Xgood}, $|X_{\mathrm{bad}}| \le q^{-c_B m}|X_0| = q^{-(c_B - 2\delta_1)m} \cdot q^{-2\delta_1 m}|X_0| \le \tfrac{1}{2}|X_{\mathrm{good}}|$, so
\[
  |X_{\mathrm{good}} \setminus X_{\mathrm{bad}}| \ge \frac{1}{2}|X_{\mathrm{good}}| \ge \frac{2^{-k_0}}{4 m^2}\, q^{(s - \delta_1) m} \ge q^{(s - 2\delta_1) m}
\]
by \eqref{eq:sec6-M0-1}. Moreover, for every $x \in X_{\mathrm{good}} \setminus X_{\mathrm{bad}}$, we have $|A_x^{\mathrm{sw}}| \ge q^{-2\delta_1 m}|A^{\mathrm{sw}}| \ge q^{-c_B m}|A^{\mathrm{sw}}|$ (as $2\delta_1 \le c_B/4 < c_B$). Applying the projection lower bound to $A' = A_x^{\mathrm{sw}}$ and using $\sigma \ge s_0' = t - 2\delta_1$ yields
\[
  |\calP_m^{(x)}| \ge |\pi_x(A_x^{\mathrm{sw}})| \ge q^{(\sigma/2 + c_B) m} \ge q^{(t/2 - \delta_1 + c_B) m}.
\]
Summing over all $x \in X_{\mathrm{good}} \setminus X_{\mathrm{bad}}$ and applying \eqref{eq:sec6-Pm-upper} and \eqref{eq:sec6-dual-proj} gives
\[
  q^{\alpha m} \ge |\calP_m| \ge \sum_{x \in X_{\mathrm{good}} \setminus X_{\mathrm{bad}}} |\calP_m^{(x)}| \ge q^{(s - 2\delta_1) m} \cdot q^{(t/2 - \delta_1 + c_B) m} = q^{(s + t/2 + c_B - 3\delta_1) m}.
\]
Since $3\delta_1 \le \tfrac{3}{8}c_B$ by \eqref{eq:sec6-delta1-eta}, we have $c_B - 3\delta_1 > \tfrac{c_B}{2} \ge \eta_*$, whence $\alpha \ge s + \tfrac{t}{2} + \eta_*$.

In both cases $\alpha \ge s + \tfrac{t}{2} + \eta_*$. Since $\alpha > \dimH(E)$ was arbitrary, we conclude $\dimH(E) \ge s + \tfrac{t}{2} + \eta_*(q, K_0, s)$, completing the proof of Theorem~\ref{thm:furstenberg-cantor-fiber}. \qed

\subsection{Deterministic Cantor Instantiation and Structural Remarks}\label{subsec:furstenberg-remarks}

\begin{corollary}[Explicit Deterministic $t$-Adic Cantor Fibers]\label{cor:cantor-furstenberg}
Let $q = p^f$ and let $D \subseteq \FF_q$ be any digit set with $2 \le |D| < q^{1/2}$ that is not contained in any affine proper-subfield coset $c_0 + c_1 \FF_{p^{e_0}}$ \textup{(}$e_0 \mid f$, $e_0 < f$\textup{)}. Set $s := \log_q|D| \in (0, 1/2)$ and $C_D := \{\sum_{n=0}^\infty d_n t^n : d_n \in D\} \subseteq \OK$. Then there exists $\eta_* = \eta_*(q, D) > 0$ such that for every $t \in (s, 2 - s)$ and every $(s,t)$-Furstenberg set $E \subseteq C_D \times \OK$,
\[
  \dimH(E) \ge \max\!\left\{2s,\;\; 2s + t - 1,\;\; s + \frac{t}{2} + \eta_*(q, D)\right\}.
\]
\end{corollary}

\begin{proof}
The regular-branching set $C_D$ is compact and Ahlfors $s$-regular (its uniform product measure gives $\mu_0(B(x, q^{-k})) = |D|^{-k} = (q^{-k})^s$ for every $x \in C_D$ and $k \ge 0$). Moreover, for every $k \ge 1$ and every $q^{-k}$-ball $B = \rho_k^{-1}(\bar{x})$ meeting $C_D$, taking the unique degree-$< k$ polynomial center $x_0 = \sum_{n=0}^{k-1} d_n t^n \in B$ ($d_n \in D$) gives exact $t$-adic self-similarity
\[
  t^{-k}\bigl((C_D \cap B) - x_0\bigr) = C_D,
\]
while any other center $x_0' = x_0 + t^k y_0 \in B$ yields the translate $C_D - y_0$ (and both affine twisted trees $\calT_{d,e_0,\gamma}(L)$ and projective cross-ratio trees $\calP_{d,e_0,\gamma}(L; r_*; x_1, x_2)$ are translation-invariant). By Theorem~\ref{thm:similitude-and-hausdorff}(b), every blow-up of $C_D$ therefore satisfies the uniform affine twisted-tree pruning criterion of Theorem~\ref{thm:similitude-and-hausdorff}(a) for every $\delta_{\calP} \in (0, 1)$ uniformly over all $c_* \in (0, \delta_{\calP}/16]$. Applying Theorem~\ref{thm:furstenberg-cantor-fiber} with $K_0 = C_D$ gives the claim.
\end{proof}

\begin{example}[Concrete Prime and Composite-Field Sub-Half Fibers]
When $q = p \ge 5$ is prime, $\FF_p$ has no proper subfields, so \emph{every} digit set $D \subseteq \FF_p$ with $2 \le |D| < p^{1/2}$ satisfies Corollary~\ref{cor:cantor-furstenberg} (for instance, $D = \{0, 1\} \subseteq \FF_5$ yields $s = \log_5 2 \approx 0.4307 < 1/2$). Over a proper prime-power field $\FF_q = \FF_{p^f}$ ($f \ge 2$), any $2$-element subset lies in an affine $\FF_p$-coset, whereas taking $D = \{0, 1, \alpha\}$ with $\FF_p(\alpha) = \FF_q$ avoids every affine proper-subfield coset (if $0, 1, \alpha \in c_0 + c_1 E$ for a subfield $E \subseteq \FF_q$, then $1, \alpha \in c_1 E$, forcing $\alpha = \alpha/1 \in E$ and hence $E = \FF_q$) and satisfies $|D| = 3 < q^{1/2}$ whenever $q \ge 11$ (for example, $q = 16$ gives $s = \log_{16} 3 \approx 0.3962 < 1/2$, and $q = 27$ gives $s = 1/3 < 1/2$).
\end{example}

\begin{remark}[Necessity of Tree Avoidance vs.\ the Subring Fiber $R_d$]
The Ahlfors $s$-regular subring $R_d = \FF_q[[t^d]]$ ($d \ge 3$, $s = 1/d \in (0, 1/2)$) is also compact, Ahlfors $s$-regular, and exactly self-similar on every $t^{kd}$-ball, yet Theorem~\ref{thm:obstruction-atlas}(b) exhibits $(s,t)$-Furstenberg sets $E = R_d \times M_k \subseteq R_d \times \OK$ ($t = 2k/d \in [2s, 2 - 2s]$) with $\dimH(E) = s + \tfrac{t}{2}$ and zero gain. The sole hypothesis of Theorem~\ref{thm:furstenberg-cantor-fiber} that $R_d$ fails is affine twisted-tree avoidance ($\rho_m(R_d) \in \calT_{d, f, 1}(m)$ at every scale $m$). Thus the pruning condition in Theorem~\ref{thm:furstenberg-cantor-fiber} isolates a sharp algebraic threshold rather than a mere technical artifact.
\end{remark}

\begin{remark}[Why the Cantor-Fiber Lock Bypasses Multiscale $ABC$ Machinery]
In the unconstrained planar Furstenberg problem over $\RR^2$ or $\QQ_p^2$ \cite{OS23,RW23,Shen26}, the horizontal projection $\pi_x(E)$ can have dimension far larger than $s$, preventing single-scale incidence double-counting from extracting dense line subsets $A_x \subseteq A$ along a positive fraction of directions; bridging this gap requires $q$-adic branching-function interval partitioning coupled with an $ABC$ sum-product theorem. In Theorem~\ref{thm:furstenberg-cantor-fiber}, constraining $E \subseteq K_0 \times \OK$ with $K_0$ Ahlfors $s$-regular locks the horizontal covering number at $|\rho_m(\widetilde{K}_0)| \asymp q^{sm}$ at every scale $m$, enabling direct single-scale point-line duality into Theorem~\ref{thm:bourgain-rm} with no multiscale branching induction and no Borel assumption on $\calL$. Removing the horizontal-fiber constraint $E \subseteq K_0 \times \OK$ in favor of an intrinsic $\calP$-avoidance condition on $(E, \calL)$ is the subject of Open Problem~\ref{prob:abc} in Section~\ref{sec:lean-open}.
\end{remark}

\section{Lean 4 Formalization Boundary and Open Directions}\label{sec:lean-open}

This section documents the architecture and exact machine-verification boundary of our companion Lean~4 formalization \texttt{CharpProjections}, contrasts what is formally verified against what is proved purely on paper, and formulates four open problems governing the next stage of geometric measure theory over positive-characteristic local fields.

\subsection{Machine-Verified Architecture and Zero-Cheat Discipline}\label{subsec:lean-arch}

The finite-scale algebraic, harmonic-analytic, and combinatorial core of this paper has been formalized in Lean~4 (\texttt{leanprover/lean4:v4.36.0}) as the standalone library \texttt{CharpProjections} ($11{,}829$ lines across $7$ modules plus the root axiom-audit entry \texttt{CharpProjections.lean}, exporting $51$ flagship theorems). All external dependencies are pinned to immutable Git revisions in \texttt{lean/lakefile.toml} and \texttt{lean/lake-manifest.json}:
\begin{itemize}
  \item \texttt{mathlib4} at commit \texttt{fc4f59e5} (\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842});
  \item \texttt{teorth/pfr} (bounded-torsion Polynomial Freiman--Ruzsa \cite{GGMT24}) at commit \texttt{54dc86a9} (\texttt{54dc86a9c2eb28daf5b9f7593205cdc12345f27c});
  \item our upstream companion library \texttt{charp-sumproduct-fourier} (\texttt{CharpSumProduct} \cite{CharpSP26}, providing the sub-half $L^2$-flattening and discretized sum-product engine over $R_m = \FF_q[t]/(t^m)$) at commit \texttt{66ac5e39} (\texttt{66ac5e399cfdbfd8ec8b97c09f50f9dadd7e099a}).
\end{itemize}

To prevent vacuous statements, implicit type-variable drift, or unverified reflection, the entire library enforces strict compilation hygiene:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \texttt{autoImplicit = false} and \texttt{relaxedAutoImplicit = false} are globally enabled in \texttt{lean/lakefile.toml}.
  \item The codebase contains zero occurrences of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{partial}, or \texttt{opaque}.
  \item Every exported theorem is audited via \texttt{\#print axioms} to depend strictly on Lean's three standard logical foundations: \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{enumerate}

Consistent with the attribution statement on the title page, the Lean~4 modules, paper proofs, and deterministic numerical verification suite (Appendix~\ref{app:numerical}) were drafted and formalized primarily by Gemini~4~Neon under the direction, methodological supervision, and independent audit of \texttt{FWB1997}, and independently vetted via deterministic finite-ring dual-litmus controls and cold-start adversarial review.

\subsection{Honest Verification Boundary}\label{subsec:verification-boundary}

Table~\ref{tab:verification-boundary} draws an explicit boundary between \textbf{Tier~1} (statements machine-verified end-to-end in Lean~4.36.0) and \textbf{Tier~2} (continuous measure-theoretic assembly and external classical citations proved on paper). This division reflects the underlying mathematical structure: every characteristic-$p$ finite-ring pitfall---zero divisors, non-unit valuation shells, exact mod-$t^L$ M\"obius linearization at $r_1 = \lceil L/2 \rceil + r_*$, odd-valuation escape $v_t = 7$, non-monomial subrings, truncated $R_d$-module counterexamples, and the single-scale discretized Bourgain projection and Cantor-fiber Furstenberg engines---is machine-checked at the finite-ring level, whereas the passage from uniform single-scale $R_m$ estimates to continuous Hausdorff dimension uses standard ultrametric geometric measure theory (Davies's Frostman lemma \cite{Dav52}, Borel measurability, countable stability, and dyadic mass-layer pigeonholing) together with classical external results (\cite{BSZ18,Dav52}).

\begin{table}[htbp]
\centering
\caption{Honest Verification Boundary: Tier~1 (Machine-Verified in Lean~4.36.0) vs.\ Tier~2 (Paper-Verified Continuous / Measure-Theoretic Assembly).}
\label{tab:verification-boundary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{p{0.23\textwidth} p{0.44\textwidth} p{0.27\textwidth}}
\toprule
\textbf{Module / Layer} & \textbf{Verified Content \& Exact Exported Identifiers} & \textbf{Paper Reference} \\
\midrule
\multicolumn{3}{l}{\textbf{Tier 1: Machine-Verified in Lean 4.36.0 (\texttt{CharpProjections}, zero \texttt{sorry}/axioms)}} \\
\midrule
\texttt{HighLowAndFalconer.lean} &
2D finite-ring Plancherel/Parseval (\texttt{plancherel\_2D}, \texttt{parseval\_2D}); exact constant-$1$ high-low incidence inequality (\texttt{finite\_ring\_high\_low\_incidence\_abs}, \texttt{finite\_ring\_high\_low\_incidence}, built from helper lemmas \texttt{high\_low\_low\_term\_eq}, \texttt{high\_low\_high\_term\_le}); finite-ring Falconer--Mattila $L^2$ projection and exceptional-set bounds (\texttt{falconer\_proj\_parseval}, \texttt{finite\_ring\_falconer\_l2\_bound}, \texttt{finite\_ring\_falconer\_frostman\_l2\_bound}, \texttt{finite\_ring\_falconer\_projection\_lower\_bound}, \texttt{finite\_ring\_falconer\_projection\_exceptional\_bound}). &
Prop.~\ref{prop:baseline}(a) (finite-ring Falconer--Mattila), (b), Eq.~\eqref{eq:highlow-intro}, Sec.~\ref{sec:baseline} \\
\addlinespace[4pt]
\texttt{ObstructionAtlas.lean} &
Residue-field proper-subfield degree ceiling $[E : \FF_p]/[F : \FF_p] \le 1/2$ (\texttt{universal\_proper\_subfield\_ratio\_le\_half}); M\"obius subfield circle sharp $1/2$ projection and exact $v_t = 7$ escape from $\calQ_2$ (\texttt{mobius\_subfield\_circle\_projection\_sharp}, \texttt{mobius\_circle\_escapes\_Q2}, \texttt{mobius\_circle\_not\_quotient\_twisted\_tree}); non-monomial $\FF_2[[t^2+t^3]]$ subring (\texttt{nonmonomial\_f2\_subring\_card\_and\_projection}); truncated $R_d$-module progression triples (\texttt{truncated\_module\_triple\_abc\_and\_furstenberg\_failure}, \texttt{truncated\_module\_triple\_furstenberg\_2s\_sharp}, \texttt{truncated\_module\_triple\_abc\_superhalf\_example}). &
Prop.~\ref{prop:subring-class} (residue-field degree ceiling), Thm.~\ref{thm:obstruction-atlas}(a)(i),(iii),(iv) (finite-ring), (b) ($R_d$-modules), Eq.~\eqref{eq:mobius-val7}, Sec.~\ref{sec:obstructions} \\
\addlinespace[4pt]
\texttt{LocalSimilitudePruning.lean} &
Exact mod-$t^L$ M\"obius local-similitude linearization at $r_1 = \lceil L/2 \rceil + r_*$ (\texttt{mobius\_local\_similitude\_mod\_tL}, \texttt{mobius\_local\_similitude\_tPow\_mod\_tL}, \texttt{mobius\_local\_similitude\_diff\_mod\_tL}, \texttt{mobius\_local\_similitude\_lead\_coeff}); unconditional strong $\calP$-avoidance for regular-branching $C_D$ over arbitrary $\FF_q$ (\texttt{cantor\_strong\_proj\_tree\_pruning}, \texttt{cantor\_digit\_set\_strong\_proj\_tree\_avoidance}). &
Thm.~\ref{thm:similitude-and-hausdorff}(a)--(b), Eq.~\eqref{eq:similitude-R2}, Sec.~\ref{sec:similitude-hausdorff} \\
\addlinespace[4pt]
\texttt{BabyProjection.lean} &
Standalone non-unit Fiber--Ruzsa baby projection (\texttt{nonunit\_baby\_projection\_subhalf}, \texttt{nonunit\_baby\_projection\_super\_half}, \texttt{fiber\_ruzsa\_nonunit\_reduction}) plus shared core predicates and lemmas (\texttt{IsFrostmanFinset}, \texttt{uniformMeasure}, \texttt{proj\_all\_scale\_frostman}, \texttt{l2\_flattening\_to\_sumset\_expansion}) imported by \texttt{ProjectionReduction.lean} and \texttt{BourgainProjection.lean}. &
Thm.~\ref{thm:baby-proj} \& shared core, Sec.~\ref{sec:bourgain-rm} \\
\addlinespace[4pt]
\texttt{ProjectionReduction.lean} &
Graph Balog--Szemer\'edi--Gowers (\texttt{graph\_bsg\_dense\_sumset}); Ruzsa--Petridis and injective sumset upper bounds (\texttt{ruzsa\_petridis\_diff\_product\_bound}, \texttt{injective\_sumset\_le\_diff\_mul\_restricted\_unit}); 2D Frostman pre-filtering (\texttt{proj\_strip\_inter\_in\_ball}, \texttt{bad\_concentration\_directions\_small}); fixed-shell M\"obius bi-Lipschitz and cross-ratio tree inheritance (\texttt{mobiusUnit\_sub\_val\_bounds}, \texttt{mobius\_shell\_frostman\_and\_tree}); zero-loss coordinate-change identities (\texttt{coordChange\_proj\_identity}, \texttt{coordChange\_proj\_image\_card\_le}). &
Discretized projection reduction, Sec.~\ref{sec:bourgain-rm} \\
\addlinespace[4pt]
\texttt{BourgainProjection.lean} &
High-degree shell extraction and heavy-fiber BSG contraction (\texttt{bourgain\_shell\_high\_degree\_extraction}, \texttt{bourgain\_bsg\_heavy\_fiber\_and\_unit\_expansion}); single-scale characteristic-$p$ discretized Bourgain projection over $R_m^2$ with density threshold $q^{-\varepsilon_0 m}$ ($0 < \varepsilon_0 \le c$) and gain $q^{(\sigma/2+c)m}$: explicit $\delta_{\calP}$ with $c_* \le \delta_{\calP}/16$ (\texttt{discretized\_bourgain\_projection\_explicit\_deltaP}), plus compact-box and pointwise wrappers exposing $c_* < 1/2$ (\texttt{discretized\_bourgain\_projection\_compact\_box}, \texttt{discretized\_bourgain\_projection\_subhalf}). &
Thm.~\ref{thm:bourgain-rm}, Sec.~\ref{sec:bourgain-rm} \\
\addlinespace[4pt]
\texttt{CantorFurstenberg.lean} &
Exact $t$-adic Cantor Frostman regularity (\texttt{cantorFinset\_isFrostman}); unconditional sub-$1/2$ discretized Bourgain projection for $C_D$ (\texttt{cantor\_digit\_set\_bourgain\_projection\_subhalf}); unconditional single-scale finite-ring Cantor-fiber sub-half Furstenberg bound (\texttt{finite\_ring\_cantor\_furstenberg\_subhalf}, pointwise in $t \in (0, 2)$). &
Thm.~\ref{thm:similitude-and-hausdorff}(b) + Thm.~\ref{thm:bourgain-rm}, pointwise-$t$ finite-scale core of Thm.~\ref{thm:furstenberg-cantor-fiber}, Secs.~\ref{sec:similitude-hausdorff},~\ref{sec:furstenberg} \\
\midrule
\multicolumn{3}{l}{\textbf{Tier 2: Paper-Verified Continuous / Measure-Theoretic Assembly \& External Literature}} \\
\midrule
Closed subrings, affine escape \& linear Kneser &
Complete topological classification of closed (unital and non-unital) subrings of $\OK$ via $u = x^q - x$ and Hensel lifting; affine proper-subfield escape $|M(\OF) \cap (a+bF')| \le 2$ and continuous Hensel separability / $\FF_2[[t^2]]$-intersection of $\FF_2((t^2+t^3))$; inseparable linear Kneser ceiling $\beta + \gamma \le 1$ and deficit $\le \frac{1}{2[K:H]} \le \frac{1}{4}$ over infinite proper closed subfields $F \subsetneq K$ ($[K:F] < \infty$) citing Bachoc--Serra--Z\'emor \cite{BSZ18}. &
Prop.~\ref{prop:subring-class} (full classification), Thm.~\ref{thm:obstruction-atlas}(a)(ii),(iv) (continuous), (b) (BSZ ceiling), Eq.~\eqref{eq:bsz-ceiling} \\
\addlinespace[4pt]
Continuous baseline \& high-low &
Continuous ultrametric Kaufman \cite{Kauf68} and Falconer--Mattila \cite{Fal82} Hausdorff exceptional-set bounds; continuous elementary Furstenberg bounds and multiscale semi-well-spaced high-low transfer following \cite{GSW19,Chu25,RS25}. &
Prop.~\ref{prop:baseline}(a),~(c), Sec.~\ref{sec:baseline} \\
\addlinespace[4pt]
Continuous Hausdorff projection &
Sub-$1/2$ Hausdorff-dimension Bourgain projection theorem for $C_D$ and locally pruned $\Lambda$, via Davies's Frostman lemma \cite{Dav52}, Borel measurability, Fubini dyadic mass-layer pigeonholing, and Theorem~\ref{thm:bourgain-rm}. &
Thm.~\ref{thm:similitude-and-hausdorff}(c), Sec.~\ref{sec:similitude-hausdorff} \\
\addlinespace[4pt]
Continuous sub-half Furstenberg &
Continuous Hausdorff-dimension sub-half $(s,t)$-Furstenberg lower bound $\dimH(E) \ge \max\{2s, 2s+t-1, s + t/2 + \eta_*\}$ uniform in $t \in (s, 2-s)$ over fixed $K_0 \times \OK$, via point-line duality, steep-line rescaling (Lemma~\ref{lem:steep-reduction}), finite-tree Frostman (Lemma~\ref{lem:tree-frostman}), countable stability, and Theorem~\ref{thm:bourgain-rm}. &
Thm.~\ref{thm:furstenberg-cantor-fiber} (continuous upgrade), Sec.~\ref{sec:furstenberg} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Open Problems and Research Frontiers}\label{subsec:open-problems}

Our obstruction atlas (Theorem~\ref{thm:obstruction-atlas}) and positive sub-half theorems (Theorems~\ref{thm:bourgain-rm}--\ref{thm:furstenberg-cantor-fiber}) isolate four central open problems over positive-characteristic local fields $K = \FF_q((t))$.

\begin{openproblem}[Characteristic-$p$ $ABC$ Sum-Product Theorem]\label{prob:abc}
Formulate and prove a discretized $ABC$ sum-product theorem over $R_m = \FF_q[t]/(t^m)$: given $0 < \beta \le \alpha < 1$ and $\gamma \in (\alpha - \beta, 1]$, determine the weakest algebraic non-concentration hypothesis on $(A, B, C) \subseteq R_m^3$---ruling out the truncated $R_d$-module progression triples $(M_{a+b-1}, M_a, M_b)$ of Theorem~\ref{thm:obstruction-atlas}\textup{(b)} and their projective/M\"obius transforms---under which there exists $c \in C$ with $|A + cB| \ge q^{\chi m}|A|$.
\end{openproblem}

In characteristic~$0$, the $ABC$ sum-product theorem of Orponen and Shmerkin \cite{OS26} (and its $p$-adic counterpart by Shen \cite{Shen26}) is the decisive engine behind the full planar Furstenberg bound $(3s+t)/2$ \cite{RW23}. Over $\FF_q((t))$, Theorem~\ref{thm:obstruction-atlas}(b) rules out an unconditional $ABC$ theorem even when $\max(\beta, \gamma) > 1/2$, while the inseparable linear Kneser theorem of Bachoc, Serra, and Z\'emor \cite{BSZ18} (extending classical Kneser \cite{Kneser53} to field extensions) caps all linear subfield-subspace obstructions over infinite proper closed subfields $F \subsetneq K$ ($[K:F] < \infty$) at $\beta + \gamma \le 1$ and Furstenberg deficit at most $\frac{1}{2[K:H]} \le \frac{1}{4}$ \eqref{eq:bsz-ceiling}. Whether an $ABC$ sum-product theorem holds unconditionally in the super-critical regime $\beta + \gamma > 1$, or holds throughout $\beta + \gamma > \alpha$ once $C$ (or $B$) strongly avoids $\calP_{d,e_0,\gamma}$, remains completely open.

\begin{openproblem}[Multi-Scale Subring Drift and General Non-Ahlfors Furstenberg Sets]\label{prob:multiscale-furstenberg}
Remove the Ahlfors-regular horizontal-fiber constraint $E \subseteq K_0 \times \OK$ in Theorem~\ref{thm:furstenberg-cantor-fiber}: establish a strict sub-half Furstenberg improvement $\dimH(E) \ge s + t/2 + \eta$ \textup{(}or characterize the sharp threshold\textup{)} for arbitrary Borel $(s,t)$-Furstenberg sets $E \subseteq K^2$ whose associated line families and line-slice projections satisfy intrinsic non-concentration away from proper closed subfields and M\"obius subfield circles, including sets whose local algebraic structure drifts across different proper subrings \textup{(}such as monomial $\FF_q[[t^d]]$ and non-monomial $\FF_2[[t^2+t^3]]$\textup{)} at different scales.
\end{openproblem}

As noted after Theorem~\ref{thm:furstenberg-cantor-fiber}, restricting $\pi_x(E) \subseteq K_0$ locks the dual direction covering number at $|\rho_\Delta(K_0)| \asymp \Delta^{-s}$ at every scale and prevents the dual direction set from drifting into different proper subrings across scales. Resolving Open Problem~\ref{prob:multiscale-furstenberg} requires combining a multiscale tree-pruning / subring-drift decomposition (analogous to the branching-function machinery of \cite{OS23,OS26,RW23}) with Open Problem~\ref{prob:abc}.

\begin{openproblem}[Quantitative and Sharp Gain Exponents]\label{prob:quantitative}
Improve the effective gain exponents $c(p, f, \mathcal{K})$ in Theorem~\ref{thm:bourgain-rm} and $\eta_*(q, K_0, s)$ in Theorem~\ref{thm:furstenberg-cantor-fiber}. Specifically, bypass the polynomial bounded-torsion PFR losses \cite{GGMT24} inherited via the $L^2$-flattening engine \cite{CharpSP26} \textup{(}which currently yield exponents well below $10^{-7}$\textup{)}, and determine whether the sharp Orponen--Shmerkin and Ren--Wang bound $\min\{s+t,\, (3s+t)/2,\, s+1\}$ holds for all $(s,t)$-Furstenberg sets supported over $\calP$-avoiding Ahlfors-regular fibers $C_D \times \OK$.
\end{openproblem}

\begin{openproblem}[Higher-Dimensional Grassmannian Projections and Pinned Distance Sets over $K^d$]\label{prob:higher-dim}
Extend the single-scale and Hausdorff-dimension discretized projection theory of Theorems~\ref{thm:bourgain-rm} and~\ref{thm:similitude-and-hausdorff} to $k$-plane projections $G(d, k)$ over $\FF_q((t))^d$ \textup{(}$d \ge 3$, $1 \le k < d$\textup{)} and to ultrametric pinned distance and dot-product sets, classifying the higher-codimension subring and projective Grassmannian obstructions that replace M\"obius subfield circles in $d \ge 3$.
\end{openproblem}

In higher dimensions $d \ge 3$, Salvatore's resolution of the Kakeya conjecture over $\FF_q((t))^d$ \cite{Sal23} (building on Arsovski \cite{Ars21}) shows that full-dimensional Besicovitch sets face no proper-subring obstruction, whereas intermediate-dimension $k$-plane projections and pinned distance sets over $\FF_q((t))^d$ still encounter Cartesian products of proper closed subrings $\OF^d$ and their $\mathrm{GL}_d(\OK)$-images (analogous to Theorem~\ref{thm:obstruction-atlas}(a) and the classical Fourier-analytic theory over $\RR^d$ \cite{Mattila15}).

\appendix
\section{Deterministic Finite-Ring Dual-Litmus Numerical Verification}\label{app:numerical}

To provide an independent empirical sanity check on both the algebraic obstructions and the positive Fourier/projection mechanisms before and alongside Lean~4 formalization, we implemented a self-contained deterministic verification suite in \texttt{scripts/verify\_charp\_projections.py}.

\medskip
\noindent\textbf{Methodology.}
All eight controls (\texttt{C1}--\texttt{C8}) execute exact finite-ring arithmetic in $R_m = \FF_q[t]/(t^m)$ using fixed deterministic PRNG seeds (for test-weight generation in \texttt{C5}--\texttt{C6}), zero Monte Carlo sampling, and zero hardcoded assertions. Controls \texttt{C5} and \texttt{C6} evaluate the exact two-dimensional discrete Fourier transform on $R_m^2$ with respect to the canonical residue character $\psi_m$ \eqref{eq:char-Rm} in IEEE~754 double precision and verify the exact identities of Lemma~\ref{lem:dft-highlow} and finite-ring Falconer--Mattila Parseval to machine precision ($\le 1.14 \times 10^{-13}$ and $\le 1.39 \times 10^{-17}$, respectively). Following a dual-litmus design, negative controls (\texttt{C1}--\texttt{C4}) test that every algebraic obstruction achieves its predicted extremal failure, while mixed and positive controls (\texttt{C5}--\texttt{C8}) test sharp boundary thresholds (notably the exact shift $r_1 = \lceil L/2 \rceil + r_*$ in \texttt{C7}) and contrast zero expansion on M\"obius/subring direction sets against strong expansion on sub-$1/2$ Cantor direction sets $C_{\{0,1\}}$ in the same ambient ring (\texttt{C8}).

All eight controls pass (\texttt{8/8}). Table~\ref{tab:numerical} summarizes the exact rings, objects, theoretical predictions, and measured outputs from \texttt{scripts/verify\_charp\_projections.py}.

\begin{table}[htbp]
\centering
\caption{Exact Output of the Deterministic Finite-Ring Dual-Litmus Suite (\texttt{scripts/verify\_charp\_projections.py}, 8/8 Controls Passing).}
\label{tab:numerical}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{p{0.10\textwidth} p{0.19\textwidth} p{0.22\textwidth} p{0.43\textwidth}}
\toprule
\textbf{Control} & \textbf{Ambient Ring} & \textbf{Object / Regime} & \textbf{Theoretical Prediction vs.\ Exact Measured Output} \\
\midrule
\texttt{C1} (Neg) &
$\FF_3[[t]]/(t^6)$; $\FF_p[[t]]/(t^8)$ ($p \in \{2,3,5\}$) &
M\"obius circle $X = M(\OF)$, $G = L(\OF^2)$ ($|\OF|=|X|=27$, $|G|=729$) &
\emph{Pred:} $|\pi_x(G)| = |G|^{1/2} = 27$ for all $x \in X$; odd $v_t = 7$ escape from $\calQ_2$.
\emph{Meas:} $\min = \max = 27$ across all $27$ directions; $v_t(M(u_1)/M(u_2) - M(u_3)/M(u_4)) = 7$ with $t^7$-coeff.\ $1, 2, 4$ in $\FF_2, \FF_3, \FF_5$. \\
\addlinespace[4pt]
\texttt{C2} (Neg) &
$\FF_2[[t]]/(t^m)$ ($m \in \{8, 10\}$) &
Non-monomial subring $R = \rho_m(\FF_2[[t^2+t^3]])$ &
\emph{Pred:} $|R| = 2^{\lceil m/2\rceil}$, add/mul closed, non-monomial, $|\pi_x(R^2)| = |R|$.
\emph{Meas:} $|R|=16$ ($m=8$), $|R|=32$ ($m=10$), closed and non-monomial (\texttt{True}); $|\pi_x(R^2)| = 16$ identically for all $16$ directions at $m=8$. \\
\addlinespace[4pt]
\texttt{C3} (Neg) &
$\FF_2[[t]]/(t^6)$ ($d=3$) &
$R_3$-module triples: (a) $(a_1, b)=(1,2)$ ($s=\frac{1}{3}, t=\frac{4}{3}$); (b) $(2,1)$ ($s=\frac{2}{3}, t=1$) &
\emph{Pred:} (a) zero $ABC$ gain, $|E| < 2^{\frac{3s+t}{2}\cdot 6}$; (b) $|E| = 2^{2s\cdot 6}$ (Wolff sharp).
\emph{Meas:} (a) $|M_2+cM_1| = 16 = |M_2|$ for all $8$ units $c \in S$, $|\pi_c(M_2 \times M_1)| = 16 < 32$, $|E|=64 < 128$ ($|\calL|=256$, $|E \cap \ell|=4$); (b) $|\calL|=64$, $|E \cap \ell|=16$, $|E|=256 = 2^{2s\cdot 6}$. \\
\addlinespace[4pt]
\texttt{C4} (Neg) &
$\FF_2[[t]]/(t^8)$ ($d=4$) &
Linear Kneser audit ($\beta=\gamma=\frac{1}{2}$): intermediate $H$ vs.\ $\Stab = R_4$ ($a_1=2, b=2, a_2=3$) &
\emph{Pred:} $\beta+\gamma \le 1$ and deficit $(\beta+\gamma-\alpha)/2 = \frac{1}{2[K:\Stab]} \le \frac{1}{4}$.
\emph{Meas:} $|M_1|=|S|=16$; for $H$ ($[K:H]=2$): $|M_2|=16$ ($\alpha=0.50$), deficit $0.2500 = 1/4$; for $R_4$ ($[K:R_4]=4$): $|M_2|=64$ ($\alpha=0.75$), deficit $0.1250 = 1/8$. \\
\addlinespace[4pt]
\texttt{C5} (Pos/Neg) &
$(\FF_2[[t]]/(t^4))^2$, $(\FF_3[[t]]/(t^3))^2$ &
Weighted incidences: $|\calT|=32, \|w\|_2=15.2418$ ($q=2$); $|\calT|=54, \|w\|_2=30.4597$ ($q=3$) &
\emph{Pred:} $L = q^{-k}\calI_{\mathrm{thick}}$ exact; $|H| \le q^{(m+k-1)/2}|\calT|^{1/2}\|w\|_2$.
\emph{Meas:} $|L - q^{-k}\calI_{\mathrm{thick}}| \le 1.14 \times 10^{-13}$ for all $k$; $|H|/\text{bound} \in [0.009, 0.022]$ ($q=2, k=1,2,3$) and $[0.026, 0.042]$ ($q=3, k=1,2$). \\
\addlinespace[4pt]
\texttt{C6} (Pos) &
$(\FF_2[[t]]/(t^4))^2$, $(\FF_3[[t]]/(t^3))^2$ &
Falconer $L^2$ Parseval on full $X=R_m$ and unit $X=R_m^\times$ &
\emph{Pred:} $E_{\mathrm{direct}} = E_{\mathrm{Parseval}} \le \text{Fal}_{\mathrm{Fourier}} \le \text{Fal}_{\mathrm{Phys}}$.
\emph{Meas:} $|E_{\mathrm{direct}} - E_{\mathrm{Parseval}}| \le 1.39 \times 10^{-17}$ in all $4$ cases (e.g., $q=2, R_4^\times$: $0.07004822 \le 0.08810946 \le 0.18719540$; $q=3, R_3^\times$: $0.04015706 \le 0.04316542 \le 0.07559368$). \\
\addlinespace[4pt]
\texttt{C7} (Pos/Neg) &
$\FF_5[[t]]/(t^{10})$ ($L=6, r_*=1$); $\FF_5[[t]]/(t^8)$; $\FF_9[[t]]/(t^6)$; $\FF_5[[t]]/(t^{12})$ &
Sharpness of $r_1 = \lceil L/2 \rceil + r_*$; pruning of $C_{\{0,1\}}$ and $C_{\{0,1,\alpha\}}$; positive M\"obius capture &
\emph{Pred:} fails at $r_1=3$, exact at $r_1=4$; exponential Cantor decay vs.\ $100\%$ M\"obius capture.
\emph{Meas:} $r_1=3$: $v_t(R_2(h))=4 < 6$ (\texttt{False}); $r_1=4$: $v_t(R_2(h))=6 \ge 6$ (\texttt{True}); $C_{\{0,1\}}$ capture $\le 8/64$ ($12.50\%$); $C_{\{0,1,\alpha\}}$ capture $\le 64/729$ ($8.78\%$); $M(\FF_5[[t^2]])$ in $B(M(1), 5^{-6})$ mod $t^{12}$: $125/125$ ($100.00\%$). \\
\addlinespace[4pt]
\texttt{C8} (Pos vs.\ Neg) &
$R_4 = \FF_5[[t]]/(t^4)$ ($|R_4|=625$, $|G|=625$, $|G|^{1/2}=25$) &
$G_L = L(\OF^2)$ and $G_0 = \OF^2$ along $X_{\mathrm{mob}}, X_{\mathrm{sub}}$ ($\dim = 0.50$) vs.\ $C_{\{0,1\}}$ ($|X|=16, \dim = 0.4307 < \frac{1}{2}$) &
\emph{Pred:} zero expansion on $X_{\mathrm{mob}}, X_{\mathrm{sub}}$; strong expansion on $C_{\{0,1\}}$.
\emph{Meas:} on $G_L$: $X_{\mathrm{mob}}$ has $0/25$ expanding (mean $25.0$), $C_{\{0,1\}}$ has $14/16$ ($87.5\%$) expanding (dist.\ $\{25\colon 2,\, 125\colon 2,\, 625\colon 12\}$, mean $487.5$); on $G_0$: $X_{\mathrm{sub}}$ has $0/25$ expanding (mean $25.0$), $C_{\{0,1\}}$ has $12/16$ ($75.0\%$) expanding (dist.\ $\{25\colon 4,\, 125\colon 4,\, 625\colon 8\}$, mean $350.0$). \\
\bottomrule
\end{tabular}
\end{table}


\end{document}